\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem,tikz,fancyhdr}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdftitle={Strip packing with arbitrary rotations II. Approximation schemes at exact strip width}]{hyperref}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{17,48,70}
\definecolor{sea}{RGB}{0,112,112}
\definecolor{rust}{RGB}{176,78,33}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\slab}{H_{\mathrm{s}}}
\newcommand{\lph}{H_{\mathrm{LP}}}
\newcommand{\wcol}{w_{\mathrm{c}}}
\newcommand{\err}{\epsilon_{0}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\mathrm d}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\D}{D_\lambda}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\setlist[itemize]{label=$\bullet$}
\allowdisplaybreaks

\newcommand{\runningtitle}[1]{\fancyhead[L]{\small\color{ink}#1}}
\hypersetup{bookmarksnumbered=true,pdfsubject={Approximation algorithms for strip packing of rectangles at exact width}}
\begin{document}
\thispagestyle{plain}
{\noindent\color{sea}\sffamily\small RESEARCH MANUSCRIPT II \hfill 2 JANUARY 2027\par}
\vspace{6mm}
{\noindent\LARGE\bfseries\color{ink}Strip packing with arbitrary rotations\par}
\vspace{2mm}
{\noindent\large Approximation schemes at exact strip width\par}

{\noindent\large Klaus Jansen, University of Kiel}

\vspace{3mm}
\noindent\rule{\textwidth}{.5pt}
\begin{abstract}
Let $W$ be the strip width, $H$ the optimum height with arbitrary rotations, and $B$ and $D$ the largest short and long sides. We give a deterministic scheme of height $(1+\eps)H+g(1/\eps)B$ when $D\le W$. The width is exact. The bit complexity is polynomial in the input length and $1/\eps$, though the bound on $g$ is a tower of exponentials. The difficult case is $B\ll H\ll W$. We compare lists of vertical gaps, use a shear to make room for the ends of tilted rectangles, and combine layers across arbitrarily short overlaps. An entropy argument bounds the number of placements needed in a dynamic program. For $D>W$ we add $\sqrt{D^2-W^2}$ once. The geometric construction uses a finite list of configurations for all repetitions of a small-item packing. We give explicit rational placements, and separate the running time of the geometric search from the time limit used to obtain polynomial dependence on accuracy.
\end{abstract}

\section{Introduction}\label{intro}
A strip of width $W>0$ has a fixed floor and no upper boundary. We must pack $n\ge1$ closed rectangles of side lengths $a_i\ge b_i>0$ in $[0,W]\times[0,Y]$ for the least possible height $Y$. Rectangles may touch along their boundaries provided their interiors are disjoint. Each rectangle can be translated and rotated independently by any real angle. We write
\[
  H=\OPT,\qquad A=\sum_i a_i b_i,\qquad B=\max_i b_i,\qquad D=\max_i a_i,
  \qquad Z=\sqrt{\max\{0,D^2-W^2\}} .
\]
The two maxima may come from different items. A disk of diameter $b_i$ fits inside rectangle $i$, so $B\le W$ is necessary. It is sufficient because all long sides can be placed vertically in a stack. On feasible instances,
\[
           \max\{B,A/W,Z\}\le H\le nD .
\]
The bound $Z$ follows by projecting an edge of length $D$ onto the axes. Compactness gives a minimum since centers and unit directions in the stack's bounding box form a bounded set and feasibility is closed. When $D\le W$, a horizontal stack improves the upper bound to $nB$.

\para{The question}
In an instance with $D\le W$, can we charge the additive error to $B$ even if $D/B$ is arbitrarily large? The most revealing test has $B/H\to0$ and $H/W\to0$ simultaneously. For fixed accuracy a term proportional to $W$ may exceed the optimum by an unbounded factor, whereas any fixed multiple of $B$ is negligible. The freedom to tilt a long rectangle matters precisely in this range.

\subsection{Results and computational model}
Lengths are positive binary rationals. Let $L$ be their total encoding length including the item list and $W$, with $n\le L$. All time bounds count bit operations. Accuracy is an integer $t\ge1$, with $\eps=1/t$. Given any rational $0<\eps\le1$, we can read it, compute $t=\lceil1/\eps\rceil$, and use $1/t\le\eps$. We charge the additional cost of reading and converting this parameter. An output placement gives a rational center and a rational unit vector along the long edge of each rectangle. The perpendicular vector is then rational too. The optimum permits real data throughout.

An asymptotic polynomial-time approximation scheme (APTAS) at scale $B$ has height at most $(1+1/t)H+g(t)B$ and runs in polynomial time for each fixed $t$. We use AFPTAS when a single polynomial in $L,t$ bounds the time, allowing an arbitrary computable accuracy-dependent additive coefficient, as in the asymptotic convention of~\cite{dks}. We distinguish this from a requirement that $g$ itself be polynomial.

\begin{theorem}[Short sides]\label{main}
If $D\le W$, there is a deterministic algorithm returning a packing at width $W$ with rational placements and height at most
\[
                       (1+1/t)H+g(t)B
\]
in time polynomial in $L$ and $t$. The function $g$ is computable and independent of $n$, $H/W$, and all aspect ratios. A variant has $g(t)\le E_{\lceil Ct\rceil}(t+2)$ for an absolute constant $C$, where $E_0(x)=x$ and $E_{j+1}(x)=2^{E_j(x)}$.
\end{theorem}

\begin{theorem}[Arbitrary lengths]\label{overwidththm}
For every $B\le W$, a deterministic algorithm with the same output format and polynomial bit complexity in $L,t$ attains height at most
\[
                       (1+1/t)H+Z+g_+(t)B
\]
for a computable function $g_+$. The quantitative variant satisfies $g_+(t)\le E_{\lceil Ct\rceil}(t+2)$ after increasing $C$ if needed. In particular the extra term vanishes continuously as $D$ decreases to $W$.
\end{theorem}

\para{Quantitative bounds}
The time limit gives computable coefficients. Proposition~\ref{growth} obtains the displayed tower bounds by changing the order of the parameter choices. These bounds are theoretical. Since $Z/H$ need not tend to zero when $H/B$ grows, Theorem~\ref{overwidththm} states the extra term explicitly. Corollary~\ref{simultaneous} gives one polynomial-time algorithm attaining $H+Z+O(H/\log^*(H/B))$ as $H/B$ grows. Here $\log^*$ counts binary logarithms down to one. Theorem~\ref{one} gives a different tradeoff, height $(1+\eps)H+D$ in $f(1/\eps)L^{O(1)}$ time with an absolute exponent. For fixed $t$ and very thin items, Theorem~\ref{main} improves this additive scale whenever $g(t)B<D$.

\para{Relation to the lower bounds}
The companion paper~\cite{comp} proves that one is the smallest possible uniform coefficient of $Z$ under $\mathrm P\ne\mathrm{NP}$ and gives lower bounds on $g(t)$ by a reduction from bin packing. Using the approximation hardness reported by Jansen, Ohnesorge and Pirotton~\cite[Theorem 2]{jop}, that reduction requires
\[
  \limsup_{t\to\infty}\frac{g(t)}{\sqrt{\ln t/\ln\ln t}}\ge1/174
       \qquad\text{unless }\mathrm P=\mathrm{NP}.
\]
It also transfers their Theorem 1 to an integrality gap of at least $(1/2-o(1))B\sqrt{\ln n/\ln\ln n}$ for the fractional cover by arbitrary strip subpackings. This is a different LP from the assignment LP used here. Both comparisons use the respective preprint statements. The algorithms and proofs in this paper are independent of them and of the companion paper.

\subsection{Previous work and comparison of the models}
With prescribed orientations, every rectangle has a designated horizontal side and neither side can change direction. Let $H_{\rm fix}$ be the optimum for this specification when feasible. Write $H_{90}$ for the optimum when either side may be horizontal. Thus $H\le H_{90}\le H_{\rm fix}$. The meaning of the optimum in an approximation bound changes with the permission to rotate.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.225\linewidth}p{.345\linewidth}p{.365\linewidth}@{}}
\toprule
Angles & Height guarantee & Time and source\\
\midrule
Prescribed & $(1+\eps)H_{\rm fix}+O(W/\eps^2)$
 & Fully polynomial, Kenyon and R\'emila~\cite{kr}\\
Quarter turns & $(1+\eps)H_{90}+O(W/\eps^2)$
 & Fully polynomial, Jansen and van Stee~\cite{jv}\\
Either discrete model & $(1+\eps)H_{\rm model}+W$
 & Polynomial for fixed $\eps$, Jansen and Solis-Oba~\cite{js}\\
Prescribed or quarter turns & $(3/2+\eps)H_{\rm model}$ &
Absolute ratio, Jansen and Pirotton~\cite{jp} (preprint)\\
Arbitrary & $(1+\eps)H+g(t)B$
 & Fully polynomial, Theorem~\ref{main} of this manuscript\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small All rows apply when $D\le W$. The symbol $H_{\rm model}$ denotes the optimum for the selected discrete model. Heights for a unit strip are multiplied by $W$ to restore the original units.\par}

\para{Prescribed orientations}
Kenyon and R\'emila~\cite{kr} use a linear relaxation related to fractional bin packing. With fixed orientations one may rescale the two axes separately. The first row can therefore use the maximum prescribed height in place of $W$. Putting all long sides horizontally makes this height $B$, but the benchmark is then the optimum for that prescription. Rescaling a tilted rectangle in one axis generally produces a parallelogram.

\para{Quarter turns}
Jansen and van Stee~\cite[Theorem 1]{jv} allow both orientations when all sides are at most one in a unit strip. Their AFPTAS runs in time polynomial in $n$ and $1/\eps$. Jansen and Solis-Oba~\cite{js} use one-dimensional resource augmentation in an auxiliary problem to obtain the additive one in normalized units for both discrete models. Their strip schemes are APTASs.

\para{Absolute ratios}
For prescribed orientations Steinberg~\cite{stein} obtained a polynomial-time factor of two, and Harren, Jansen, Pr\"adel and van Stee~\cite{hjps} obtained $5/3+\eps$ in polynomial time for fixed $\eps$. Jansen and Rau~\cite{jr} obtain $5/4+\eps$ with or without quarter turns in pseudo-polynomial time, allowing dependence on the numerical strip width.

\para{The absolute bound of Jansen and Pirotton}
In their Hexagon preprint, Jansen and Pirotton~\cite[Theorems 1 and 2]{jp} give a deterministic absolute $(3/2+\eps)$-approximation with no additive term. It covers prescribed orientations, rotations by $90^\circ$ and mixed instances in which the permission is specified separately for each rectangle. For binary rational data their second algorithm reports infeasibility or returns allowed orientations and rational positions in $2^{t^{O(1)}}L^{O(1)}$ bit operations, with $t=\lceil1/\eps\rceil$. Here $L$ includes the orientation rules. The ratio matches the $3/2$ hardness threshold up to $\eps$ unless $\mathrm P=\mathrm{NP}$.

The guarantee uses the optimum under the given orientation rules. Even with quarter turns allowed for every item, $H_{90}/H$ can approach two while $H/B$ tends to infinity (Theorem 2 of~\cite{comp}). This explains why approximating $H_{90}$ alone cannot yield Theorem~\ref{main}. Conversely, when $H$ is comparable to $B$, the additive term in Theorem~\ref{main} can exceed the entire optimum.

\para{Continuous rotations}
For freely rotated polygons in a strip, Peralta, Andretta and Oliveira~\cite{pao} use separating lines and nonlinear optimization. Cherri, Cherri and Soler~\cite{ccs} give a mixed-integer quadratically constrained formulation. Both report computational experiments. In square knapsack with freely rotated convex polygons, Merino and Wiese~\cite[Section 3]{mw} attain at least the original optimal weight in time $n^{(\log(n)/\delta)^{O(1)}}$ if both sides may grow by a factor $1+\delta$. Here the width must stay exact. Miyazawa et al.~\cite{circle} obtain an APTAS for circle strip packing. In our setting a rectangle can have large diameter even when its area tends to zero.

\para{Exact feasibility and rational placements}
Abrahamsen, Miltzow and Seiferth~\cite{ams} prove $\exists\mathbb R$-completeness for several geometric packing problems, including convex polygons with at most seven corners in a square under rigid motions. This result concerns a broader class of pieces and gives no such classification for rectangles in a rectangular box. Here the benchmark allows arbitrary real placements. Section~\ref{convert} explains how a small increase in height permits rational output while the width remains exact.

\subsection{How the geometric and algorithmic arguments fit together}
One difficulty occurs at very small heights. If an almost horizontal rectangle is turned through a small angle $\theta$, the horizontal span of its long side decreases by order $\theta^2$. For a rectangle just wider than half the strip, that difference can decide whether two copies fit side by side. Discarding all small angles would lose precisely this information.

A second difficulty occurs at short overlaps. Moving the end of one projected interval can bring into contact two long edges of very different slopes. Section~\ref{space} estimates how much usable space those contacts can remove. Section~\ref{routing} then arranges bands that interact in very short intervals. The proof uses a common order of layers but allows an independent order of the contents of compatible layers. These two statements have different roles. The first protects clearance and the second avoids enumerating an order of the original items.

The table below gives the information passed between the proofs. A feasibility witness is used only to establish that the search contains a good answer.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.255\linewidth}p{.32\linewidth}p{.35\linewidth}@{}}
\toprule
Construction & Information obtained & Use in the next step\\
\midrule
Gap comparison, Lemmas~\ref{marked}--\ref{prices} & An inequality valid for every admissible price function & Apply it to the dual prices found after the geometric search\\
Band combination, Lemma~\ref{combine} & Few pieces with local control of all occupied heights & Restore order across time blocks and round to whole positions\\
Search, Section~\ref{simpledp} & A realizable arrangement with prescribed demand totals & Recover whole wide items and the receiving boxes\\
Configurations, Lemma~\ref{rateslemma} & Fractional service for repetitions and recovery in each actual box & Bound the total area missed by the small-item assignment\\
\bottomrule
\end{tabular}
\end{center}
For the basic approximation guarantee the choices of constants need only terminate. Appendix~\ref{quantitative} imposes an additional order on these choices to control the number of successive exponentiations.

\clearpage
\subsection{Proof overview}\label{overview}
\subsubsection{Why two running-time bounds are needed}\label{overview:time}
Suppose first that every long side fits horizontally. To understand why the error in Theorem~\ref{main} is measured in units of $B$, it helps to work backwards from the last step. Once almost all the area is in place, we can put the remaining rectangles on shelves above the packing. If their total area is $V$, we pay at most
\[
                             2V/W+B .
\]
Indeed, put items wider than $W/2$ on separate shelves. Each costs less than twice its area divided by $W$. For the rest, fill shelves in decreasing order of height. Each closed shelf occupies at least half the width and its area pays for the height of the next shelf at the same rate. Only the first shelf costs an additional $B$. We must therefore keep the total area put aside small and collect it in \emph{one} final list.

\para{The geometric problem}
Write $Y$ for the output height. The main construction, before imposing any time limit, aims at
\begin{center}
\setlength{\fboxsep}{9pt}
\colorbox{sea!7}{\begin{minipage}{.92\linewidth}
\centering
$Y\le (1+1/t)H+C(t)B$\qquad and\qquad
$\mathrm{time}\le F(t)L^c$.\par\smallskip
\raggedright\small
Here $F$ and $C$ are computable functions. The exponent $c$ is one integer that works for every accuracy and every instance.
\end{minipage}}
\end{center}
Why insist on a common exponent? Imagine that we stop the complete construction after $L^{c+2}$ bit operations, counting even the time spent choosing its parameters. If it finishes, we have the first bound. If it is still running, then
\[
                  L^{c+2}<F(t)L^c
                  \quad\Longrightarrow\quad L^2<F(t).
\]
Now a horizontal stack takes height at most $nB\le LB<\sqrt{F(t)}B$. Thus the larger of the geometric coefficient $C(t)$ and $\lceil\sqrt{F(t)}\rceil$ suffices for $g(t)$, taking $F$ to be an integer upper bound. We never need to evaluate $F(t)$ to start the timer. If the time bound were $L^{c(t)}$, exhausting a fixed polynomial budget would tell us nothing comparable about $L$.

\para{Why the additive scale matters}
Imagine that $D=W$ and $B=W/n$ while $H$ is of order $W/\sqrt n$. For fixed $t$, an additive term proportional to $W$ can dominate $H$. The relative cost $g(t)B/H$ is of order $g(t)/\sqrt n$ and tends to zero. A construction that spends one shelf of height $B$ per item could lose this advantage.

\para{Where the difficulty lies}
Normalize the strip width to one. For heights bounded below by a positive accuracy-dependent threshold, we can either describe one bounded box or build the packing from repeated horizontal slabs. Appendices~\ref{app}--\ref{bounded} prove the required results. It remains to handle a box of arbitrarily small height when $B$ is even smaller. If $B$ is comparable to the height, the shelf estimate already suffices with a larger coefficient of $B$.

\para{The role of the optimum}
For this flat case we use the unknown optimal packing to prove that a short description of a suitable arrangement exists. We call such an arrangement a witness. The algorithm builds lists from the input dimensions and searches them. It never needs the angles, contacts or vertical order of the optimum.

\clearpage
\subsubsection{Why a very flat box requires special care}\label{overview:flat}
Put ${\err}=1/(10^5t)$. Among geometrically spaced trial heights there is one with $H\le h\le(1+{\err})H$. Draw this trial as a square by using $(x,y)$ for the physical point $(x,hy)$. A normalized area of $v$ represents physical area $hv$. We use $O_{\err}$ for bounds whose constants may depend on ${\err}$.

\para{A motivating example}
Consider $2r$ identical rectangles, where $r\ge100$. For a small positive sine $z\le1/20$ and its cosine $c=\sqrt{1-z^2}$, take
\[
                  a=\tfrac12+z^2/10,\qquad b=2z/r.
\]
Horizontally each rectangle crosses the middle of the strip, so the stack has height $2rb=4z$. A vertical copy alone needs height $a>4z$. But $ac+bz<1/2$, since $c\le1-z^2/2$ and $2/r\le1/50$. We can put a tilted stack of $r$ rectangles in each half of the width. The height is at most $az+rb/c<2.6z$ by \eqref{tilt}. Thus an $O(z^2)$ change in horizontal span changes the height by a constant factor. Theorem 2 of~\cite{comp} sharpens the example to a limiting factor of two.

\para{Replacing a rectangle by a band}
Use a length cutoff $s>0$ depending only on accuracy. A rectangle of length at least $s$ must be close to horizontal because its vertical span is at most $h$. Between the inner ends of the projections of its two short edges, the vertical section has constant length. We call this part a band. Its upper and lower boundaries are affine lines. Clipping the ends costs $O_{\err}(h^2)$ in horizontal span. To restore a rigid rectangle, we need clearance at that same scale.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[sea!13] (0,0)--(8,1.2)--(7.82,2.4)--(-.18,1.2)--cycle;
\fill[rust!40] (0,0)--(-.18,1.2)--(0,1.227)--cycle;
\fill[rust!40] (7.82,1.173)--(8,1.2)--(7.82,2.4)--cycle;
\draw[ink,thick] (0,0)--(8,1.2)--(7.82,2.4)--(-.18,1.2)--cycle;
\draw[sea,thick] (0,0)--(0,1.227) (7.82,1.173)--(7.82,2.4);
\draw[sea,dashed] (0,-.32)--(0,0) (7.82,-.32)--(7.82,1.173);
\draw[sea,<->] (0,-.29)--(7.82,-.29) node[midway,fill=white,inner sep=2pt]{full vertical sections};
\draw[ink,<->] (3.4,.51)--(3.4,1.737) node[midway,right]{constant thickness};
\draw[rust,->,thick] (9.13,1.95)--(7.916,1.69);
\draw[rust,->,thick] (-1.38,.54)--(-.094,.84);
\node[rust,anchor=west] at (9.1,1.96){clipped end};
\node[rust,anchor=east] at (-1.35,.54){clipped end};
\end{tikzpicture}
\end{center}
\noindent{\small The two orange tips lie outside the band. The tilt is exaggerated to make the endpoints visible.\par}

\para{Making room for the ends}
If the middle line in the square has slope $m$, the horizontal component of a physical unit direction is
\[
              (1+h^2m^2)^{-1/2}=1-h^2m^2/2+O_{\err}(h^4).
\]
Discarding a small-area interval of absolute slopes lets us choose a common shear and a small vertical expansion that increase every retained squared slope by a positive amount depending only on ${\err}$. The display shows why the new horizontal span is shorter by the required order. Section~\ref{newslots} chooses a rational span between the old band length and the new required length. Only the auxiliary bands undergo the affine map. Each actual rectangle is placed by a rigid motion.

\para{Locating the bands}
A uniform horizontal grid can lose a contact at a wall. Move both endpoints of a band left by the same amount, preserving the order of horizontally disjoint projections. Candidate positions come from grids at several distances from fixed endpoints and sums of allowed lengths. A longest path in the horizontal precedence constraints gives the leftmost admissible starts. Paths have bounded length because every retained band spans a fixed distance $a_0>0$. Section~\ref{fastx} obtains at most $M\le C_{\err}(1+\log n)^{C_{\err}}$ projection and label pairs. Even so, a positive overlap can be arbitrarily short.

\clearpage
\subsubsection{Combining bands across a short overlap}\label{overview:join}
Order overlapping bands from bottom to top. This gives an acyclic order by the interval property proved in Section~\ref{time}. Give the bands increasing times on a clock that advances by thickness and by increases in the heights of middle lines at fixed vertical test lines. These increases telescope. Two well-separated common test lines bound differences of affine coefficients in terms of elapsed time. Extra weighted lines control the small horizontal movements.

\para{Values on a short overlap}
Suppose each retained projection occurs in each of a fixed number of equal subintervals of a time block. For two such projections, compare a first occurrence of one with a slightly later occurrence of the other, then reverse their roles. Their early lines have close values wherever they overlap. The same holds for late lines. Dividing by the overlap length to compare slopes could magnify the error without bound.

\para{Where slopes can be compared}
Connect projections whose overlap has length at least a fixed $\delta\ll a_0$. Within a connected component we can safely extrapolate the lines. The components run from left to right. Only neighbors can overlap, over a distance below $\delta$. The available height in each component is approximated by an affine function $f$. Sweep from the end of lower capacity to the other end, assigning each interval to free horizontal layers until the interval ends. Layers up to $\min f$ persist throughout the component. The extra layers fill a triangle. Trim its thinnest levels and move the rest toward the lower-capacity end so they stay clear of both neighboring components.

\para{Sharing a height}
Rescale one narrow overlap to $[0,1]$. A left row covers a prefix ending at $R$ and a right row covers a suffix starting at $S$. They can share a height if $R\le S$. For example, two lists of respective masses $2$ and $1.5$ have only $3$ units of height between them. Pad the lists with empty rows and sort by reach. In this example half a unit must serve both sides.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
Rank interval & Left & Right & Path after pairing\\
\midrule
$[0,1]$ & empty & $S=0$ & $C$ on the right\\
$[1,1.5]$ & $R=0.35$ & $S=0.65$ & $B$ on both sides\\
$[1.5,3]$ & $R=1$ & empty & $A$ on the left\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\begin{tikzpicture}[x=.92cm,y=.75cm,font=\small]
\fill[sea!17] (0,0) rectangle (5.3,1.5);
\fill[ink!17] (0,1.5) rectangle (5.3,2);
\fill[rust!13] (0,2)--(5.3,2)--(5.3,3)--cycle;
\draw[ink,thick] (0,0)--(5.3,0)--(5.3,3)--(0,2)--cycle;
\draw[ink] (0,1.5)--(5.3,1.5) (0,2)--(5.3,2);
\node at (2.65,.75){$A$};
\node at (2.65,1.75){$B$};
\node[rust] at (4.1,2.38){$+1$};
\fill[rust!13] (7,0)--(12.3,0)--(7,1.5)--cycle;
\fill[ink!17] (7,1.5)--(12.3,0)--(12.3,.5)--(7,2)--cycle;
\fill[sea!17] (7,2)--(12.3,.5)--(12.3,1.5)--(7,3)--cycle;
\draw[ink,thick] (7,0)--(12.3,0)--(12.3,1.5)--(7,3)--cycle;
\draw[ink] (7,1.5)--(12.3,0) (7,2)--(12.3,.5);
\node at (9.65,1.75){$C$};
\node at (9.65,1){$B$};
\node[rust] at (8.3,.51){$+1.5$};
\foreach \y in {0,1.5,2,3}{
\draw[ink!65,dashed] (5.3,\y)--(7,\y);
\node[fill=white,inner sep=1pt] at (6.15,\y){\small $\y$};}
\draw[sea,very thick] (5.3,1.75)--(5.895,1.75) (6.405,1.75)--(7,1.75);
\node at (2.65,-.35){First region};
\node at (9.65,-.35){Second region};
\end{tikzpicture}
\end{center}
\noindent{\small The paths are now ordered $A,B,C$ from bottom to top. The two green strokes in the enlarged overlap use the same height because $0.35<0.65$. Orange shows the extra triangular capacity.\par}

\para{Several consecutive overlaps}
Sorting and rounding reaches outward in small groups preserves compatibility at a small cost in height. The pairings agree on each row's mass. Decompose the resulting flow into paths and group them by the components visited and the reach groups used. Use a common order of these groups at every component. Joining corresponding endpoints by straight segments preserves that order by linear interpolation. Within one group all pairs of rows facing each other have compatible reaches, so their internal order can vary between components. Splitting the triangular layers in proportion to the available bases restores their retained mass. Lemma~\ref{combine} justifies the rounding and the common order.

\clearpage
\subsubsection{How the geometric search becomes small}\label{overview:search}
We still have to justify the assumption about repeated occurrences in a time block. We select a useful scale in the witness. The algorithm never computes the witness clock.

\para{A color for each projection}
A band of normalized thickness $b$ colors an interval of length $b/2$ centered at its time. These intervals are disjoint. Give unused time a separate color. There are at most $M+1$ colors, so the entropy of the color at a uniformly random time is at most $\log_2(M+1)$. If a color has less than half its parent proportion in a fixed-size child, subdivision reduces entropy by at least a constant times the parent proportion, after weighting by the parent length. These decreases telescope.

\para{What survives at a good scale}
Section~\ref{regtime} combines this bound with disjoint ranges of intermediate thickness. At one scale the total cost of deleting intermediate bands and poorly represented colors is small. We retain the large bands separately. For the thin bands we check that each required subinterval still contains an occurrence after deleting boundary crossings and intermediate bands. This check is needed because an occurrence could have come entirely from a deleted band.

\para{Counting the remaining positions}
There are $O_{\err}(1+\log M)$ trial scales. The ratio of successive scales is bounded by a polynomial in $1+\log n$ for fixed accuracy. A thickness cutoff $p$ below the last scale therefore satisfies
\[
               \log(1/p)=O_{\err}\big((1+\log\log(2n))^2\big).
\]
Round the combined pieces to positions for individual wide rectangles, stacks of thin wide rectangles, or boxes for shorter ones. Each position has height at least $p$ and span at least $a_0$. Their number $N_*$ is $O_{\err}(1/p)$ by area.

\para{A binary tree on time}
Build a tree over clock ticks. At each join divide the ticks on either side into dyadic parts. We keep finer parts close to the join, where the vertical margin is smallest.
\begin{center}
\begin{tikzpicture}[x=.22cm,y=.75cm]
\foreach \a/\b/\k in {0/1/15,1/2/30,2/3/15,3/4/30,4/6/15,6/8/30,8/12/15,12/16/30,16/24/15,24/32/30}{
\filldraw[draw=ink,fill=sea!\k] (\a,0) rectangle (\b,.8);
\filldraw[draw=ink,fill=rust!\k] (-\b,0) rectangle (-\a,.8);}
\foreach \x in {0,4,8,16,24,32}{
\draw[ink] (\x,0)--(\x,-.10) node[below,font=\footnotesize]{$\x$};}
\foreach \x in {4,8,16,24,32}{
\draw[ink] (-\x,0)--(-\x,-.10) node[below,font=\footnotesize]{$\x$};}
\draw[ink,very thick] (0,-.17)--(0,1.15)node[above,font=\small]{join};
\node[font=\small,ink] at (-18,1.24){Earlier block};
\node[font=\small,ink] at (18,1.24){Later block};
\end{tikzpicture}
\end{center}
\noindent{\small Distances in ticks from a join. In this illustration the four closest ticks on each side are singletons and groups of eight suffice farther away. Section~\ref{simpledp} gives the precise rule.\par}

\smallskip
Group projections in each part by their endpoints on a fixed coarse grid. Each class shares an interior point. Store its extreme horizontal endpoints, maximum top-line values at zero and one, and minimum bottom-line values there. Interpolating the two maxima gives an upper bound on every top line. The analogous lower bound on the other side certifies separation. Near a join the parts are small enough that the interpolation error is less than the vertical separation inserted using the clock.

\para{Why the fourth power appears}
Write $b_n=1+\log\log(2n)$, with binary logarithms. A node stores $O_{\err}(1+\log N_*)=O_{\err}(b_n^2)$ numbers including its totals. Each has at most $\exp(O_{\err}(b_n^2))$ choices. Multiplying the numbers of choices adds their logarithms, giving $O_{\err}(b_n^4)$ for the logarithm of the state count. The resulting time is
\[
             F_{\err}\exp\!\big(C_{\err}(1+\log\log(2n))^4\big)L^c .
\]
For fixed $C_{\err}$ the exponent inside the exponential is eventually less than $\ln n$. The finite initial range goes into a computable factor. This is how we obtain the absolute polynomial degree required at the start of the overview.

\clearpage
\subsubsection{Filling the gaps and adding the losses}\label{overview:fill}
A short rectangle can still be large relative to the small height of the strip. Two arrangements can have the same free area but admit different collections of these rectangles. We need a comparison that survives moving the wide rectangles.

\para{From gaps to prices}
Section~\ref{space} forms two lists of vertical gap heights $v$. The first encloses the space used by small items in the original packing. The second gives safe positions for the output boxes. We compare the sums of $(v-u)_+=\max\{v-u,0\}$ for every threshold $u\ge0$. A bounded-variation interpolation then transfers the estimate, with a small width allowance, to any nondecreasing function $P$ satisfying
\[
               0\le P(v)\le v,\qquad P(v+w)\ge P(v)+P(w).
\]
Section~\ref{fill} obtains such a price from the dual of an assignment linear program. Repeating two packings to nearly equal lengths and placing them side by side explains the second inequality. The algorithm solves the linear program directly. It never needs to evaluate $P$.

\para{Recovering whole rectangles}
For the thinnest wide items, sort both items and positions by decreasing length. The eligible positions form nested prefixes. If $U_i$ is the total eligible capacity and $b_i'$ the normalized thickness, then $Y_0=0$ and $Y_i=\min\{Y_{i-1}+b_i',U_i\}$ maximize served thickness on every prefix. For $m$ items with lengths $a_1\ge\cdots\ge a_m$, set $a_{m+1}=0$. The served area in normalized units is
\[
        \sum_{i=1}^{m} a_i(Y_i-Y_{i-1})
        =\sum_{i=1}^{m}(a_i-a_{i+1})Y_i.
\]
Every coefficient on the right is nonnegative, so maximizing all prefixes maximizes area. Charge each split or partly served item to a distinct position endpoint.

For the shorter rectangles, sort the assigned fractions of each resource by decreasing demand. Cut the list into unit masses of fractional items. An integral maximum-weight matching between items and unit slots preserves at least the fractional weight. In each list discard the item matched to its first slot, if any. Every later matched demand fits into the preceding full unit of fractional load because of the decreasing order. Section~\ref{whole} also restores whole gap levels before adding them, since superadditivity permits merging levels but gives no guarantee for splitting one.

\para{The final height}
For $D\le W$, in units with $W=1$, the flat construction reaches height $(1+60{\err})h$ and leaves area at most $(3+20+150){\err}h=173{\err}h$. Applying the shelf estimate once gives
\[
       (1+60{\err})h+346{\err}h+B\le(1+406{\err})(1+{\err})H+B\le(1+500{\err})H+B .
\]
The other height ranges and the time limit determine the final coefficient of $B$.

\para{Long sides exceeding the width}
In the original units a common tilt pays $Z$ once for a discarded list of bounded lengths relative to $W$. For very long items we use the additive $D$ construction and absorb $D-Z=W^2/(D+Z)$ into the relative error. 

\para{Roadmap}
Section~\ref{algorithm} describes the algorithm. Sections~\ref{scales}--\ref{endaf} prove Theorem~\ref{main}. Section~\ref{overwidth} proves Theorem~\ref{overwidththm}. Section~\ref{conclusion} gives open questions. Appendices~\ref{app}--\ref{bounded} supply the box constructions, Appendix~\ref{extension} handles unbounded lengths and Appendix~\ref{quantitative} bounds the additive functions.

\clearpage
\begingroup
\small
\renewcommand{\contentsname}{Contents}
\tableofcontents
\smallskip
\noindent\textbf{\color{ink}Proof overview}\enspace
\hyperref[overview:time]{Time bound}\enspace$\cdot$\enspace
\hyperref[overview:flat]{Flat boxes}\enspace$\cdot$\enspace
\hyperref[overview:join]{Overlaps}\enspace$\cdot$\enspace
\hyperref[overview:search]{Search}\enspace$\cdot$\enspace
\hyperref[overview:fill]{Recovery}\par
\medskip
\noindent\textbf{\color{ink}Notation for the main proof}\par\smallskip
\noindent\begin{tabular}{@{}ll@{}}
$W,H,A$ & width, optimum height with arbitrary rotations, total area\\
$B,D,Z$ & largest short side, largest long side, $\sqrt{\max(0,D^2-W^2)}$\\
$L,t,{\err}$ & input bit length, integer accuracy, internal error $1/(10^5t)$\\
$h,s,u$ & trial height, wide-item lower length, small-item upper length\\
${\wcol},p$ & column width and relative thickness cutoff in a flat trial
\end{tabular}
\endgroup

\clearpage
\section{The algorithm in execution order}\label{algorithm}

The input is the list of sides, the width and $t$. For a feasible input the output is a position and a direction for every original item. We describe the finite searches first. Their proofs later construct a \emph{witness}, meaning a feasible choice in one of these searches derived from an optimum. The algorithm has no access to the witness.

\subsection{Preparation and the three height ranges}

\para{Step 1. Normalize and prepare a feasible answer}
Report infeasibility if $B>W$. Divide every length and both coordinates by $W$ and reuse $A,B,D,H,Z$ for the normalized values. Start with a stack, horizontal if $D\le1$ and upright otherwise. Also try the shelf packing of Section~\ref{scales} for $D\le1$ and the construction of Lemma~\ref{tiltdiscard} otherwise. In a shelf packing the items in a row share a baseline and the next baseline is higher by the largest height in the row.

\para{Step 2. Limit the running time}
Use $\eps=1/t$ and ${\err}=\eps/10^5$. The remaining geometric search, including the computation of all parameter lists, has a bound $F(t)L^c$ for an absolute integer $c$. The analysis in Sections~\ref{endaf} and~\ref{overwidth} supplies such a bound. Start a simulation with a budget of $L^{c+2}$ bit operations. Use a completed verified answer or the fallback of Step 10. Only the exponent enters the timer. The algorithm never computes $F(t)$ to decide how long to run.

\para{Step 3. Generate candidates for the height ranges}
If $D>4/\eps$, run the construction of Theorem~\ref{one} at accuracy $\eps/4$ and go to Step 10. In the remaining case compute the small threshold $h_0$, the relative thickness threshold $q_{\err}$ and the large threshold $H_0$ of Sections~\ref{scales} and~\ref{overwidth}. The order of parameter choices ensures all three depend only on $t$ and the choice of branch. Run all applicable searches below. The intervals in the first column state where the proof guarantees success.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.225\linewidth}p{.275\linewidth}p{.435\linewidth}@{}}
\toprule
Optimum range & Candidate & How it is constructed\\
\midrule
$H\ge H_0$ & Repeated slabs & Enumerate configurations and round their multiplicities (Appendices~\ref{app}--\ref{lpsec}).\\
$h_0/2\le H\le H_0$ & One bounded box & Try geometrically spaced heights, starting below $h_0/2$, and test the lists of containers (Appendix~\ref{bounded}).\\
$H<h_0/2$ & Flat boxes & Try $h=B(1+{\err})^j$ for $j\ge0$ up to the stack bound. Use Steps 5--9.\\
\bottomrule
\end{tabular}
\end{center}

\para{Step 4. Run the two configuration searches}
A configuration describes a bounded list of positions and containers in a box, with capacities for classes of items. A position holds a single rectangle. A container can hold a list of parallel rectangles. At large heights additional vertical lanes continue through repeated copies. The algorithm sorts item dimensions, groups them as in Appendix~\ref{pattern}, generates bounded lists of types and tests geometric feasibility by real algebraic decision and sampling. The number of variables in each such test is bounded in terms of accuracy. Individual input items are handled in a rational linear program (LP), outside the geometric test. It chooses the configuration amounts and assigns demand. After rounding, build the selected patterns, match items to positions, fill the containers, lanes and remaining area, and collect unused items. When using one bounded box the number of large positions is bounded in advance and their actual dimensions can be tested directly. Appendices~\ref{lpsec} and~\ref{bounded} give the two recovery procedures.

\subsection{The search in a flat box}
\para{Step 5. Filter trials and round dimensions}
Skip trials with $h>h_0$, $A>h$, or $D^2>1+h^2$. If $B/h>q_{\err}$ the elementary answer in Step 1 is sufficient on the successful height trial. For the other trials measure height in units of $h$. Set aside items of normalized area less than $2{\err}/n$. Enumerate the intervals $(u,s)$ of Section~\ref{scales}, putting aside the items with $u<a_i<s$. Items with $a_i\ge s$ are called wide, and those with $a_i\le u$ are called small. Try each prescribed interval to exclude in the absolute value of the normalized slope. No input item has a known slope.

\para{Step 6. Form the finite lists}
A slot has a horizontal interval, an affine middle line and a constant vertical thickness on that interval. Compute the upper bound $M$ on projection and label pairs using the count in Section~\ref{fastx}. It is valid uniformly in the yet unknown thickness cutoff $p$. Compute $p$ from \eqref{vchoice} and then form the actual labels. There are three kinds of slots.
\begin{enumerate}[label=(\roman*)]
\item For wide items of normalized thickness $b_i/h>p$, round the thickness up geometrically and group lengths by rank within each level. A slot serves one item with the indicated label.
\item For the other wide items, use length limits obtained by grouping the decreasing list in units of thickness. A slot serves a stack up to a total thickness in multiples of $p$.
\item A slot for a small-item box has a geometrically rounded level and a width determined by that level. We call it auxiliary.
\end{enumerate}
For each allowed slope bin compute the interval lengths of Section~\ref{newslots}. Generate candidate endpoints by summing boundedly many lengths from a wall, fixed endpoint or grid proposal, including the allowed translations of Lemma~\ref{combine}. Combine these data with the finite lines and time indices of Section~\ref{simpledp}. Filter the resulting single slots against the walls, floor, ceiling, and slope bounds.

\para{Step 7. Build the dynamic program}
A time index, called a tick, specifies an order for comparing slots where horizontal intervals overlap. Form a binary tree on consecutive ticks. At a leaf choose an empty tick or one permitted slot. At each node store the three types of integer totals from Section~\ref{whole} and the number of slots of type (ii). For each of two partitions of the ticks and each class of similar horizontal intervals, store the extreme endpoints and extreme top and bottom line values at $x=0,1$. For a join compare the upper bounds from the earlier child with the lower bounds from the later child on every common interval of positive length. Reject a crossing. Otherwise add totals, take extrema and retain one pair of child pointers for each distinct record. Section~\ref{simpledp} proves why these data suffice even when an overlap is very short.

\para{Step 8. Recover the wide items}
Try one reconstruction for each attainable root demand vector. Follow pointers down the tree. Choose available items of largest area within each individual label, up to its multiplicity. For the stack slots, concatenate their capacities by decreasing length limit. In decreasing order of item length, assign thickness up to each item's eligible prefix, deleting split or partially served items. Use the actual slot lines to recover rational unit directions. Section~\ref{whole} proves the prefix rule and Section~\ref{endaf} gives a numerical example.

\para{Step 9. Fill the boxes}
Compute the physical dimensions of each box from its recorded level. At each width build the configurations of Section~\ref{rates}. Solve the rational LP of Section~\ref{fill} to maximize packed area. Sort fractional assignments within each resource by decreasing demand. Subdivide them into units of fractional item count and find a maximum-weight bipartite matching. Remove at most one matched item per resource before reconstruction. All unplaced items from this trial go into one common list and are packed together on top.

\para{Step 10. Check and return}
Check that every input index occurs exactly once and that all direction vectors are unit vectors. Use the four vertices for strip containment. For each pair test separation along a normal to a side of either rectangle, allowing equality. These tests are exact on rational data. Keep the lowest verified answer. On timeout use the horizontal stack for $D\le1$, the common tilt of Section~\ref{overwidth} for $1<D\le4/\eps$, and the upright packing specified there for larger $D$. Scale the centers back by the original width.

\para{What is used only in the proof}
The original gaps, the order before rounding, the frequencies used in the entropy argument, and the paths coupling two sets of layers are never guessed item by item. Their role is to show that at least one root entry has enough capacity. The records contain only the quantities used for recovery. In particular Step 9 uses its own assignment and can put an item into a different gap.

\section{Scales and accounting}\label{scales}
In Sections~\ref{scales}--\ref{endaf} we prove Theorem~\ref{main}. Assume $D\le W$. The purpose of varying the height scale is to keep every length grid independent of $W/H$.

From here on divide both coordinates and all lengths by $W$, so the strip has width one. Use the same letters for the normalized data. Take ${\err}=1/\lceil10^5/\eps\rceil$. Throughout, statements requiring constants to be sufficiently small use uniform estimates on the specified ranges. We use $C_{\err}$ for effective constants depending only on accuracy, allowing increases between uses. In particular they may depend on previously chosen length cutoffs and grids, taking maxima over finitely many branches. All exponents on the input length in the final bound will be absolute.

\para{A single shelf packing}
For any discarded list of area $V$ put the long sides horizontally. Stack those of width above $1/2$ individually. Their height is at most twice their area. On the others, next fit decreasing height (NFDH)~\cite{cgjt} uses at most twice their area plus $B$ by \eqref{shelf}. The total is at most $2V+B$. All losses in a flat trial are charged to this one list.

\para{Flat trials}
Try $h=B(1+{\err})^j$ for nonnegative integers $j$ through the first height at least $nB$. If $H$ is sufficiently small, one trial has $H\le h\le(1+{\err})H$ and $h\le h_0$, where $h_0>0$ is fixed below. Use coordinates $(x,y)$ for the physical point $(x,hy)$ in this trial. Normalized area means physical area divided by $h$. Set aside the items of normalized area less than $2{\err}/n$. Assume $A\le h$ or skip the trial.

Choose a size gap $(u,s)$ with total normalized area at most ${\err}$. Start with $s=1$, choose $u<s/2$ as specified next, and use $u$ as the next $s$. More than $1/{\err}$ disjoint open intervals suffice by area. Test them all. Items with $a_i\ge s$ are wide, those with $a_i\le u$ are small. Set the gap items aside.
\begin{enumerate}
\item At a fixed $s$ choose $\xi$ by Lemma~\ref{prices}, then $k,{\wcol}$ by Lemma~\ref{marked}. The constants in the filling procedure of Section~\ref{fill} depend on ${\err}$ alone. Choose $u$ satisfying that procedure and $u\le {\err}{\wcol}/10$. No choice here uses the input size.
\item Choose the angular gap, tolerances and upper bound $q_{\err}$ on the relative thickness in Section~\ref{newslots}. Require $h$ sufficiently small for the stated trigonometric estimates and the box inclusions in Section~\ref{whole}.
\item Take $h_0>0$ and $q_{\err}>0$ small enough for all finitely many branches. No smallness condition here depends on $n$, on the minimum side or on the later entropy cutoff $p$. For $H<h_0/2$ use the promised flat trial if $B/h\le q_{\err}$. Otherwise $H<B/q_{\err}$, so the full horizontal shelf bound gives at most $H+(1+1/q_{\err})B$.
\end{enumerate}

\para{Ordinary and large heights}
For $H\ge h_0/2$ use the appendix. Lemma~\ref{ordinary} in the appendix and $D\le1$ give height at most $(1+2{\err})H$ once $H\ge H_0=\max(1,G(1/{\err})/{\err})$. On $h_0/2\le H\le H_0$ use Proposition~\ref{shortbox} with $\eta<\min({\err},h_0/4)$. The following modification handles even $B\le\eta$. Start the height guesses in that proof at $\eta$ regardless of $B$ and perform its single-box construction. The test on maximum thickness in that proof supplied the lower bound on $H$, which is already available here. For its final list use the preceding shelf estimate with $B$. This gives $(1+40\eta)H+B$ and time of the form $F({\err})L^{O(1)}$. Branches with failed tests may be skipped. Use the best feasible construction among all height ranges, including the trivial stack.

\section{Space between the wide rectangles}\label{space}
Here $h$ denotes the trial height before any stretch. Use normalized coordinates $(x,y)$ for physical points $(x,hy)$. A wide rectangle has length at least $s$ and short side $hb$. Its band is the region between the lines extending its two long edges. The horizontal projection has length at least $s/2$, the slopes in the normalized coordinates have absolute value at most $2/s$, and the full band is present except for horizontal intervals of length at most $2h^2b/s$ at its ends. We choose all horizontal meshes independently of $h$ and require $h$ sufficiently small after choosing them.

Divide the square into columns of width ${\wcol}$ and group $k$ successive columns into a window, using $1/{\wcol}$ a multiple of $k$. Take $(k+6){\wcol}<s/100$. We shall make $k$ large and then ${\wcol}$ small, at fixed $s$. Require $2h^2/s<{\wcol}/10$. For a column form two lists of gaps on its middle vertical line.
\begin{itemize}
\item The first list uses only wide rectangles with full band on the whole closed column.
\item The second list uses the extended bands of \emph{every} wide rectangle touching the column, including contacts at an end.
\end{itemize}
In each case gaps are the complementary intervals of positive length inside $[0,1]$. Write $\mathcal A,\mathcal B$ for the respective lists over all columns, counting occurrences with multiplicity. We use $v$ for a gap height. A wall counts as a line of slope zero. The first list gives upper bounds on what the small items could use. The second list will give positions available to the algorithm.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x in {0,7.2}{
 \begin{scope}[xshift=\x cm]
 \draw[ink!60] (0,0) rectangle (5.8,3.8);
 \fill[ink!18] (0,.28)--(5.8,1.02)--(5.8,1.30)--(0,.56)--cycle;
 \fill[ink!18] (0,2.77)--(5.8,3.21)--(5.8,3.55)--(0,3.11)--cycle;
 \draw[sea,thick] (0,.56)--(5.8,1.30) (0,2.77)--(5.8,3.21);
 \draw[ink!60,dashed] (2.9,0)--(2.9,3.8);
 \end{scope}
}
\fill[sea!13] (0,.56)--(5.8,1.30)--(5.8,3.21)--(0,2.77)--cycle;
\draw[ink!60,dashed] (2.9,0)--(2.9,3.8);
\draw[sea,thick,<->] (2.9,.93)--(2.9,2.99) node[midway,right]{$v$};
\draw[rust,line width=3pt] (0,1.27)--(1.63,1.43);
\node at (2.9,-.35){Upper list $\mathcal A$};
\begin{scope}[xshift=7.2cm]
\fill[sea!24] (0,1.55)--(5.8,2.12)--(5.8,3.04)--(0,2.47)--cycle;
\draw[sea,very thick] (0,1.55)--(5.8,2.12)--(5.8,3.04)--(0,2.47)--cycle;
\draw[rust,dashed,thick] (0,1.27)--(5.8,1.84);
\draw[rust,line width=3pt] (0,1.27)--(1.63,1.43);
\node at (2.9,-.35){Lower list $\mathcal B$};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent The red band reaches only partway across the column. The upper estimate ignores it. The lower estimate extends it across the column and reserves the green parallelogram in one of the resulting gaps. A second, smaller gap remains below the extension. The proof compares sums over the two lists, so it requires no pairing of individual gaps.

\subsection{Comparing all thresholds}
For any prescribed $\xi>0$, the parameters can ensure
\begin{equation}\label{threshold}
 0\le {\wcol}\sum_{\mathcal A}(v-t)_+-{\wcol}\sum_{\mathcal B}(v-t)_+\le \xi
 \qquad\text{for every }t\ge0 .
\end{equation}
We establish this simultaneously with a control on the slopes of nearby edges.

\para{Two ordered families}
In one window take the two anchors at distance $2{\wcol}$ beyond its left and right ends. Every wide rectangle touching the window has a full band extending from at least one of these anchors outwards by $s/10$. Assign it to one such anchor, calling the families left and right. An anchor outside the square can simply have no members. At the anchor the band's two edges are consecutive in the vertical order, breaking ties by the order inside the common outward strip. Their slopes in this order have total variation at most $V=50/s$. Indeed, if the ordinates at the anchor and the further line are $u_i$ and $u'_i$ in nondecreasing order, each slope is $\pm10(u_i-u'_i)/s$. Sum the successive absolute differences using that both ordinate lists have range at most one. Include both walls in each family. For all columns in the window, any left member whose projection reaches a column center has a full band up to within ${\wcol}/10$ of its right end. The corresponding right members have the reverse property.

\para{Motion of a union}
At a fixed $t$ enlarge bands vertically by $t/2$ in both directions. Include the walls enlarged in the same way, extending them out to infinity on their exterior sides. For one family and any fixed subset of its bands, the free length on moving from the anchor to a column midpoint changes by at most $(k+4){\wcol} V$. Here and in using the walls one may truncate everything at $-4,5$ for $0\le t\le1$. For $t>1$ all excesses vanish. To verify the bound, the intervals at the anchor have ordered left and right ends, even after enlargement. They move by translations $d_i$ with total variation at most $(k+4){\wcol} V$. For the lower bound on covered length partition the old union into consecutive pieces owned by successive intervals, giving ties to the earlier interval. On translating them, only downward jumps can lose length. More explicitly, collapse the old gaps by including them as extra pieces translated with the preceding piece. The image of the resulting full segment covers a segment between its new extremes except for gaps of total length at most the sum of positive jumps. Subtract the original gap lengths and use that the two outside translations are zero. For the upper bound, each old connected component has its image in its old span expanded by the range of translations within that component, up to a common translation. Sum these ranges, using consecutive disjoint index lists. This proves both inequalities.

\para{Adding the partial bands}
An excess sum at a column is its free length after enlargement. Extra coverage from adding the partial bands is bounded by the sum of the extra coverages for the two families separately, ignoring the other family. At the anchor the left lists of full members decrease with the column number. The list touching column $j$ is contained in the full list at $j-2$, since the clipped end has length less than ${\wcol}/10$. Before the window use the entire family. Therefore the sum of the extra coverages for that family at the anchor telescopes to at most two. The right family gives the reverse telescoping bound. Motion costs at most $4(k+4){\wcol}V$ per column. Averaging over the columns proves \eqref{threshold} with upper bound $4/k+4(k+4){\wcol}V$.

\subsection{When different slopes matter}\label{bad}
Fix a large number $L_0$, independently of $k,{\wcol},h$. At a column midpoint $x$ use all extended edges of rectangles touching that column and both walls. For each pair with
\[
  r={\wcol}|m_i-m_j|>0,\qquad |y_i(x)-y_j(x)|\le L_0r ,
\]
mark the interval of radius $2L_0r$ about each of these two ordinates. Here $y_i$ denotes the line of an edge, not its middle line.
\begin{lemma}\label{marked}
For any fixed $s,L_0,\xi>0$, first choosing $k$ sufficiently large and then ${\wcol}$ sufficiently small makes the average marked length at most $\xi$. The same choices can ensure \eqref{threshold}.
\end{lemma}
\begin{proof}
We give details because a sum over all pairs would give a bound depending on $n$. In either ordered family let $u_i$ denote the anchor ordinate, let $v_i$ be the cumulative variation of slopes up to $i$, and put
\[
 d_0=(k+4){\wcol},\qquad U_i=u_i+2d_0 v_i .
\]
The map taking $U_i$ to the ordinate at any midpoint is 1-Lipschitz. For a pair under consideration with scale $r$, call an endpoint regular if for every member $a$ of its own family
\[
 |v_a-v_i|\le A(|U_a-U_i|+r).
\]
Here $A$ is a large constant chosen before $k,{\wcol}$. For such an endpoint, if $2d_0A\le1/2$, then
\begin{equation}\label{reg}
 |m_a-m_i|\le |v_a-v_i|\le 2A(|u_a-u_i|+r).
\end{equation}

The marks of pairs with any irregular endpoint have total union length $O_{L_0}(V/A)$ per column. Indeed take a violating $a$ and an interval about $U_i$ of radius $|v_a-v_i|/A$, containing $U_a$ and of radius greater than $r$. From these finitely many intervals in each family select disjoint ones by decreasing radius, skipping any meeting a previously selected one. The sum of selected radii is at most $V/A$, by monotonicity of $v$ in $U$. Equal $U$ implies equal $v$. Each skipped center is within twice a selected radius of its center. By the Lipschitz bound and the pair test, marks of both endpoints are covered by intervals about the selected images with radii at most $(2+3L_0)$ times their respective radii. This proves the assertion. A regular pair in one family is impossible for sufficiently small ${\wcol}$, since
$|u_i-u_j|\le(L_0+k+4)r$ and \eqref{reg} would imply
$1\le 2A{\wcol}(L_0+k+5)$.

It remains to consider regular contacts between the families. Use $u,v$ now for the left and right anchor ordinates of such a contact, and $a,b$ for their slopes. Associate to it an interval of radius $r={\wcol}|a-b|$ about $u+v$. We prove that two contacts $E,F$ with intersecting associated intervals can occur only a bounded number of columns apart, independently of $k$. Write $R_*=\max(r_E,r_F)$, $\Delta u=u_F-u_E$ and $\Delta v=v_F-v_E$. Then $|\Delta u+\Delta v|\le 2R_*$. By \eqref{reg}, at any point in the window, the difference between the two left edge values differs from $\Delta u$ by at most $2Ad_0(|\Delta u|+R_*)$. The analogous statement holds on the right. Require $2Ad_0<1/100$.

Suppose first that the columns are the same or at most five apart. At the earlier midpoint both contacts have discrepancies at most $(L_0+5)R_*$. Put $\theta=2Ad_0<1/100$ and $S=|\Delta u|+|\Delta v|$. Subtract the discrepancies and account for the two changes relative to the anchors. This gives
\[
 |\Delta u-\Delta v|\le 2(L_0+5)R_*+\theta(S+2R_*).
\]
Since $S=\max\{|\Delta u+\Delta v|,|\Delta u-\Delta v|\}$ and the sum term is at most $2R_*$, either $S\le 2R_*$ or
$(1-\theta)S\le[2(L_0+5)+2\theta]R_*$. In either case
$|\Delta u|+|\Delta v|\le C_0R_*$, for example $C_0=100(L_0+10)$. For columns farther apart take $E$ earlier. If that bound fails, $\Delta u,\Delta v$ have opposite signs and both magnitudes exceed $(C_0/2-2)R_*$. At the point two column widths after $E$ the left edge of $F$ and the right edge of $E$ are ordered according to the sign of $\Delta u$, by the contact estimate for $E$ with error $(L_0+2)R_*$. Two column widths before $F$ the sign of their difference is that of $\Delta v$, by the contact estimate for $F$. Both comparisons concern the \emph{same} two edges, the left-family edge of $F$ and the right-family edge of $E$. Each touching point is at most ${\wcol}/2$ from its own column midpoint, and clipping removes less than ${\wcol}/10$ at the relevant end. Moving $2{\wcol}$ toward the respective anchor therefore reaches the full band. Between $x_E+2{\wcol}$ and $x_F-2{\wcol}$ both full bands are present. The sign tests are strict since for either $z=\Delta u$ or $z=\Delta v$ we have $\theta(|z|+R_*)+(L_0+2)R_*<|z|$. A reversal of order contradicts disjointness. Walls cannot reverse order with such a band either. Hence in all cases
\[
 |\Delta u|+|\Delta v|\le C_0R_* .
\]
It follows from \eqref{reg} that
$|r_E-r_F|\le 2{\wcol}A(C_0+2)R_*$. Make this at most $R_*/2$. At the column of $F$, the discrepancy between the two lines of $E$ is at most $(L_0+2C_0+2)R_*$. At its own column it is at most $L_0 R_*$. Its slope difference is $r_E/{\wcol}\ge R_* /(2{\wcol})$. Thus the column distance is at most $C_4=4(L_0+C_0+2)$. These constants are independent of $k$.

For each column cover both marks of every regular contact by one interval of radius $3L_0r$ centered at the left line value. Select disjoint intervals greedily in decreasing radius as above, paying a factor three for the union. Fix a point of the associated intervals and a column. Among the selected contacts in that column whose associated intervals contain the point, let $R$ be the largest scale. All other scales are at least $R/2$. The mark centers are within $(2C_0+2)R$ of the largest one's center, and two selected centers are at least $3L_0 R$ apart by disjointness. Across columns the pairwise distance bound is $C_4$. The multiplicity at this point is consequently at most
\[
 \Pi=\left(1+\left\lfloor\frac{4C_0+4}{3L_0}\right\rfloor\right)
     (1+\lceil C_4\rceil).
\]
All associated intervals lie in $[-1,3]$ for small ${\wcol}$. Their total length $\sum 2r$ is at most $4\Pi$ by integration. A selected mark interval after the greedy enlargement has length $18L_0r$, so the regular contribution over the window is at most $36L_0\Pi$. The two irregular families together contribute at most $4(2+3L_0)V/A$ per column. Hence the average is bounded by
\[
             \frac{36L_0\Pi}{k}+\frac{4(2+3L_0)V}{A}.
\]
Choose $A$, then $k$, then ${\wcol}$ as claimed.
\end{proof}
\subsection{Inner and outer parallelograms}
Apply Lemma~\ref{marked} with $L_0=100/{\err}$. If a gap of $\mathcal A$ between two lines of slopes $m,m'$ has ${\wcol}|m-m'|>{\err}v$, its whole middle interval is marked. Otherwise the gap over the column lies in the parallelogram of slope $m$ on its lower edge and height $(1+{\err})v$. The actual normalized area of the gap is ${\wcol}v$, by linearity. Thus the loss from the discarded gaps is at most $\xi$.

For $\mathcal B$ use a gap with lower edge $y_0$ of slope $m$ and upper endpoint $y_0(x)+v$ at the midpoint $x$. Try the band
\[
  [y_0(z)+{\err}v,\ y_0(z)+(1-{\err})v]
\]
at all abscissae $z$ of the column. Require it to be above every band below the gap at the midpoint, and below every band above it, including walls. If this fails for a blocking edge $y_i$, then $r={\wcol}|m_i-m|>{\err}v$. At the midpoint $|y_i(x)-y_0(x)|\le v+r$, so the whole gap is marked. This discards at most $\xi$ area. The remaining parallelograms are mutually disjoint in their interiors, since between any two in a column there is a band which both respect. They avoid all actual wide rectangles. Drop also heights $v<{\err}/(n+1)$, losing at most ${\err}$ area by the count of gaps per column. For each survivor round $v$ down to a level $w$ on the geometric grid of ratio $1+{\err}$ starting at ${\err}/(n+1)$. Reserve a parallelogram of height $(1-3{\err})w$ with the same middle line. There is slack for rounding its slope at the midpoint. The grid has $O_{\err}(\log(2n))$ levels.

\para{The small items}
Their long sides are at most $u$, which will be chosen much smaller than ${\wcol}$. Their total normalized area meeting the vertical column boundaries is at most $2\sqrt2 u/{\wcol}$, by enclosing the items in strips about the boundaries. All others lie individually in gaps of $\mathcal A$, since the bands used for that list extend over the whole column. Ignore the discarded gaps. In physical coordinates the outer parallelogram of a good gap is contained in an oriented box of transversal width at most $h(1+{\err})v$ and longitudinal length at most $(1+{\err}){\wcol}$. Indeed use the direction $(1,hm)$, projecting both generating segments, and take $h$ sufficiently small compared with ${\wcol},s,{\err}$.

\subsection{Transferring prices from the first list to the second}
The comparison \eqref{threshold} must work for all nonnegative prices on the small items up to their areas. In this subsection let $P(t)$ denote any nondecreasing superadditive function on $[0,\infty)$ with $0\le P(t)\le t$. No continuity is assumed.

\begin{lemma}\label{prices}
For $\xi$ sufficiently small as a function of ${\err}$, the two complete lists satisfy
\[
  {\wcol}\sum_{\mathcal A}P((1+{\err})v)
       \le {\wcol}\sum_{\mathcal B}P((1+{\err})^3 v)+6{\err} .
\]
\end{lemma}
\begin{proof}
Set $z_j=(1+{\err})^j$ for all integer $j$, $q_j=P(z_j)/z_j$, and $r_j=\sup_{i\le j}q_i$. If $(1+{\err})^{-K_0}\le {\err}$, superadditivity using $\lfloor z_j/z_i\rfloor$ copies shows that $q_j\ge r_{j-K_0}-{\err}$. Define
\[
 Q_j=\max(q_j,r_{j-K_0}).
\]
It lies between $q_j$ and $q_j+{\err}$ and $0\le r_j-Q_j\le r_j-r_{j-K_0}$. Hence $\sum_j|Q_j-Q_{j-1}|\le1+2K_0$ by telescoping the monotone sequence $r_j$.

Interpolate the points $(z_j,z_jQ_j)$ linearly to obtain $F$, setting $F(0)=0$. Its slope on $[z_j,z_{j+1}]$ is
$Q_{j+1}+(Q_{j+1}-Q_j)/{\err}$. Thus its limiting slope at zero and the sum of absolute slope changes are bounded together by $C_{\err}=2+(1+2/{\err})(1+2K_0)$. Consequently $F(x)$ is a linear combination of $x$ and $(x-z_j)_+$ with absolute coefficient sum at most $C_{\err}$. Indeed take the limiting slope and the successive slope changes. The series converges absolutely on bounded intervals and has the prescribed slopes and value at zero. Also
\[
 P(x/(1+{\err}))\le F(x)\le P((1+{\err})x)+{\err} x ,
\]
by monotonicity at both neighboring samples. Apply \eqref{threshold} to $F((1+{\err})^2 v)$ with the indicated coefficient bound and use ${\wcol}\sum_{\mathcal B}v\le1$. Taking $C_{\err}(1+{\err})^2\xi\le {\err}$ proves the assertion.
\end{proof}

\section{Positions for the flat trial}\label{newslots}
Use the original coordinates scaled to a square as in Section~\ref{space}, writing $hb$ for a wide item's physical short side. A \emph{slot} is a parallelogram with vertical ends and affine middle line on its horizontal projection. Its height is the length of its vertical section, also called its mass. It may be used for a stack of rectangles. A slot for a small-item box is called auxiliary. In the successful trial all wide thicknesses $b$ are at least ${\err}/n$ after the area cutoff. It suffices to consider
\[
                         B/h\le q_{\err}
\]
for a sufficiently small rational $q_{\err}$. Throughout the flat argument let $P_n$ be the smallest power of two at least $2+\lceil\log_2(2n)\rceil$. A polylogarithmic number means at most $C_{\err} P_n^{C_{\err}}$. We allow $C_{\err}$ to increase. These are bounds on list sizes. A single rational entry can have many more bits.

\subsection{Creating room for horizontal intervals}
Use the two gap lists of Section~\ref{space} and the coordinates of the unit square. Write $b$ for a wide normalized short side and $m$ for the middle-line slope. Thus the original horizontal core has length
\[
 a(1+h^2m^2)^{-1/2}-h^2 b|m|(1+h^2m^2)^{-1/2}.
\]
We first work just with full bands on these cores and the reserved auxiliary parallelograms. They are disjoint. Choose an angular gap $(\nu',\nu)$ for $|m|$ losing at most ${\err}$ normalized area, with $\nu'$ as small as necessary relative to ${\err}\nu$. This uses the descending gap rule, starting above $2/s$ and trying a bounded number of intervals, with open intervals for the rule and either endpoint assigned to the corresponding surviving side. Apply the same map to all lines and bands,
\[
                 (x,y)\mapsto (x,(1+40{\err})y+\chi x),
                 \qquad \chi={\err}\min(\nu,1)/10,\quad \nu'<\chi/10 .
\]
For every remaining wide object the new slope $m^*=(1+40{\err})m+\chi$ satisfies $(m^*)^2-m^2\ge c_{\err}>0$ uniformly. This follows separately for $|m|\le\nu'$ and $|m|\ge\nu$. In particular the transformed model need not handle a direction arbitrarily close to zero. The map acts on the bands only. Actual rectangles are placed later by rigid motions.

Partition the slopes into a constant number of sufficiently small bins. For each bin use a rational $D_*$ strictly between $\max m^2/2$ and $\min (m^*)^2/2$ on the allowed part of that bin. Choose a uniform margin $c'_{\err}>0$ on both sides, allowing subsequent changes of at most $\theta_{\err}>0$ in $m^*$. A slot for a length $\ell\le a$ then has horizontal length
\begin{equation}\label{fastlength}
                     L_*=\ell(1-h^2D_*) .
\end{equation}
By taking $h_0,q_{\err}$ small this is at most the core length when $\ell=a$, and by monotonicity also when $\ell\le a$. Conversely any length at most $\ell$ and normalized thickness at most $(1+{\err})q_{\err}$ fits horizontally in this slot at every allowed final slope, with room at least $c''_{\err} h^2$. Both assertions follow from
$(1+h^2m^2)^{-1/2}=1-h^2m^2/2+O_{\err}(h^4)$, the bound $\ell\ge s$, and the extra end term at most $C_{\err} q_{\err} h^2$. A band of height $(1+2{\err})\bar b$ suffices for thickness $\bar b$ when $h$ is small. A list totaling $\bar b$ also fits by stacking its full bands with this slope inside the slot. Thus slots can serve several items.

\subsection{Labels chosen before moving the positions}\label{labels}
Fix for the moment any rational $p\le {\err}$. Section~\ref{regtime} specifies a value depending on $n$. We give a bound uniform in this choice. We distinguish two sorts of wide items.
\begin{enumerate}
\item For $b>p$ round $b$ upwards to $\bar b$ on the geometric grid starting at ${\err}/n$ with ratio $1+{\err}$. Within one level sort lengths in decreasing order. With $J=\lceil100/({\err}s)\rceil$, for a list of $m\le J$ items keep separate labels with the exact lengths. Otherwise make groups of size $\lceil m/J\rceil$ except possibly the last. Drop the first group of demand. Label each subsequent group by its largest length, and give these items distinct positions of their predecessors in the preceding group. This works since every predecessor has at least that length. The sum of the dropped thicknesses is at most $(2/J)(1+{\err})/s\le {\err}$ since the total wide thickness is at most $1/s$. The label includes the level and group index. Give each used position height $(1+2{\err})\bar b$.
\item For $b\le p$, sort all these items by decreasing length and divide their demand, in thickness units, into consecutive parts of mass ${\err}$ except possibly the last. An item can straddle a boundary. Label an original position by the minimum length in the first part it meets in positive mass. Give the position its original thickness $b$ as capacity and height $(1+2{\err})b$. These are divisible capacities. All demands except the first part have a fractional assignment to them. Send mass at rank $x>{\err}$ to old rank $x-{\err}$. The receiving length label is at least the sending length. There are at most $1+1/({\err}s)$ different length labels here.
\end{enumerate}
All the labels and demands are computed from the input. Preceding positions and the assignment of the second kind explain the witness only. Use \eqref{fastlength} for each slot, centered on the old core. Its old angular bin determines $D_*$. The slope after the shear has a fixed positive tolerance, so taking a slightly larger closed interval of permitted slopes than the image of the bin, with rational endpoints, is possible. The new band fits since $(1+2{\err})(1+{\err})<1+40{\err}$. When an old position is lost to the angular gap, delete its assigned demand, or fractions thereof. This costs normalized area at most $(1+{\err}){\err}$ since assigned lengths only decrease. Positions which are not needed can be erased.

Use the auxiliary projections of Section~\ref{space} with height $K_a w$, where $K_a=(1+40{\err})(1-3{\err})$. Keep their middle lines as transformed by the shear. The slots are disjoint, of span at least $a_0={\wcol}/2$, and the sum of their heights is at most $2/a_0$ by area. They have slopes bounded by a fixed constant. Require a fixed tolerance for the auxiliary slopes too, for example use the interval $[-10/s,10/s]$. The number of slots is at most $C_{\err}(n+1)$, as there are at most $n+1$ auxiliary positions in any column. The number of possible slot lengths and labels, treating all auxiliary positions as having a single label, is $O_{\err}(1+\log(2n))$, independently of $p$.

\subsection{Two elementary observations about time}\label{time}
For disjoint bands orient every pair with intersecting open projections from bottom to top. This relation has a topological ordering. Indeed a shortest directed cycle cannot have a chord. For a cycle of length at least four the two neighbors of the interval ending first intersect just before that end. A triangle shares an interior abscissa and is transitively ordered.

In this order use a clock with the following rule. Take a power of two $N$ bounding the number of bands. At an object of height $b_i$ advance by $b_i+1/N$ plus the weighted sum of midpoint increases at anchors in its projection interior. At an anchor use the increase since its preceding occurrence or from zero if it is new, taking the bottom of the box as zero. Round the advance upwards to a multiple of $1/N$ and use the halfway time $t_i$. For a box of height at most two and projections of length at least $a_0$ the sum of advances is bounded by $2/a_0+2+2\sum_u w_u$, where $w_u$ are the anchor weights. This follows by telescoping. For any two different objects
\begin{equation}\label{clock}
       |t_i-t_j|\ge (b_i+b_j)/2+1/N .
\end{equation}
At a common anchor $u$ the difference in middle values is at most $2|t_i-t_j|/w_u$, since the advances after the first time through the second advance sum to at most twice the difference of the times. Two unit-weight common anchors separated by $a_0/20$ therefore bound the difference of the middle lines in coefficient norm by $C_{\err}|t_i-t_j|$ by affine interpolation. A fixed grid of mesh at most $a_0/100$ supplies such anchors whenever the overlap has length at least $a_0/4$.
\subsection{Polylogarithmic lists of horizontal positions}\label{fastx}
The following rounding is useful because a uniform mesh could create contacts at a wall. It moves the two endpoints of a projection together to the left, preserving each span exactly.

Let $l_i,r_i$ be the original slot ends. Give a movable slot index $j=1+\lfloor 8l_i/a_0\rfloor$. There are at most $J=2+\lceil8/a_0\rceil$ indices. Let $P_j$ consist of zero and all fixed auxiliary endpoints, plus all sums of such a starting value and at most $j$ possible slot lengths. Do not remove values exceeding one. Set $d_i=\operatorname{dist}(l_i,P_j)$ and $\tau=c_{\err}^*/(n+1)^3$ for a sufficiently small constant. Choose decreasing positive numbers $\delta_j<1/100$ with polylogarithmic reciprocals. The following construction will choose them in increasing order of $j$, making each sufficiently small after its predecessor.

Give $i$ a proposed lower bound on its new left endpoint with left displacement between $\delta_j(d_i+\tau)$ and $3\delta_j(d_i+\tau)$. This requires only polylogarithmically many possibilities. Indeed use the nearest point of $P_j$, dyadic scales from $\tau$ through $4$ bracketing $d_i+\tau$, and a grid about the point of mesh at most $\delta_j$ times the lower scale divided by four, extending to four times the upper scale in both directions. Negative proposals are permitted. Impose also the left wall, all fixed coordinates, and every horizontal precedence $r_i\le l_k$ of originally disjoint projections. Take the smallest feasible coordinates by longest paths. No original coordinate increases, and no fixed one moves. Each path uses at most $1/a_0+2$ edges. Thus all final coordinates lie in explicitly enumerable polylogarithmic lists. This is only an existence argument for these lists.

For a movable slot the actual left displacement $D_i$ satisfies
\[
             \tfrac12\delta_j d_i\le D_i\le3\delta_j(d_i+\tau).
\]
For the lower bound follow a tight path back to a source. The displacement equals the sum of original nonnegative gaps on this path plus the source displacement. If the gaps sum to at least $d_i/2$ we are done. Otherwise a wall or a fixed source is impossible, since transporting it by the path lengths gives a point of $P_j$ within $d_i/2$ for $d_i>0$. A free source of index $j'$ has distance at least $d_i/2$ from $P_{j'}$ by the same transport, since at each step the index increases by at least one. Its proposal gives the bound.

\para{The cost of extension on the left}
Keep the affine lines initially unchanged. Choose $\delta_1$ small enough that movement along any of the bounded slopes costs less than ${\err}/10$ vertically. For any new common section outside the old common projection, suppose the later original start belongs to $i$ of index $j$. If both extend left of their old starts, still use the later one. The distance to the old common projection is at most $D_i$. Write $w_0$ for the length of the original overlap. If $w_0<a_0/4$, the other interval, say $k$, ends at $r_k=l_i+w_0$ and has a strictly earlier start index if movable. For a fixed $k$, $d_i\le w_0$. Otherwise $d_i\le w_0+d_k$ by transporting the nearest point by its length. New overlap implies $w_0\ge D_k-D_i$. Thus with $\delta_0=1/10$ and $\delta_j\le\delta_{j-1}/1000$, whenever $d_i\ge\tau$,
\begin{equation}\label{overlap}
                  w_0\ge c_j d_i,\qquad c_j=a_0\delta_{j-1}/100 .
\end{equation}
Indeed either $w_0\ge d_i/2$ or $D_k\ge \delta_{j-1}d_i/4$. The case $w_0\ge a_0/4$ is automatic. A fixed later start requires no extension.

Use the original vertical order and a clock as in Section~\ref{time} on the positions before moving them. Include fixed anchors at spacing at most $a_0/100$. Additionally, for each $j$ and every dyadic distance scale $d$ from $\tau/2$ to $2$ (used when $\tau\le d_i$ and $d\le d_i<2d$), use grids around the members of $P_j$ of radius $4d$ and mesh at most $c_jd/20$ (and at least $c_jd/40$), restricted to the square. For any overlap in \eqref{overlap} two such interior anchors separated by $c_jd_i/10$ are available just to the right of $l_i$. There are polylogarithmically many anchors $M_j$ at this index over all scales. Add their midpoint increments to the clock with weight $1/(J(1+M_j))$ per anchor. Keep the fixed coarse anchors at weight one. Thus its total length is bounded by $T_{\err}$, independent of $n$. Round advances as in Section~\ref{time}, using band heights and $N=O_{\err}(n+1)$, a power of two bounding the number of slots. Use middle times $t_i$. For the two slots just compared,
\[
 |m_i-m_k|\le C J(1+M_j)|t_i-t_k|/(c_jd_i)
\]
by interpolation at the two anchors. The bound $M_j$ is fixed \emph{before} choosing $\delta_j$. Take $\delta_j$ small enough that the last bound times $6\delta_jd_i$ is at most $\rho |t_i-t_k|/10$ for $\rho={\err}/T_{\err}$. All reciprocals remain polylogarithmic by the constant number of steps. For $d_i<\tau$ the same conclusion follows from bounded slopes, the choice of $\tau$ and the minimum clock spacing. Thus adding $\rho t_i$ to each line preserves the full vertical order with margin at least $\rho |t_i-t_k|/2$. All bands are in a box of height $1+50{\err}$ after a common upward shift ${\err}$, decreasing $c_{\err}^*$ if needed. No clock entries have to be enumerated beyond the tick times.

The resulting possible projections and their labels form a polylogarithmic list. All grids are generated from rational input, bin endpoints, fixed parameters and indices. They need no real coordinates of the comparison packing. For clarity on uniformity in $p$, upper-bound the count of lengths by the sum of the two label bounds in Section~\ref{labels} times the number of bins, plus one. Bound $|P_j|$ by the count of all expressions of length at most $j$ from this many lengths and the fixed endpoints. This bounds the number of weighted anchors before choosing $\delta_j$ by a constant times $|P_j|(1+\log(1/\tau))/c_j$. Hence one can take inverse powers of two for $\delta_j$ with polylogarithmic reciprocals using bounds independent of $p$. As the number of indices is fixed, the resulting polynomial in $P_n$ is effective. We will use such upper bounds throughout.

\section{Combining bands across narrow overlaps}\label{routing}
This is the principal geometric step. Throughout this section all heights and slopes refer to the normalized flat coordinates. A band has a horizontal interval $I$ and between its vertical ends it occupies
\[
              F(x)-b/2\le y\le F(x)+b/2 ,
\]
where $F$ is affine and $b>0$. We call $b$ its mass. It can carry a label. At first we may split mass, keeping the original label and horizontal length on every piece. We return to whole items in Section~\ref{whole}.

\subsection{The local statement}
Fix $0<a<1$, $C\ge1$ and a desired error $0<\eta<1/10$. All horizontal intervals are contained in $[0,1]$ and have length at least $a$. In particular the coefficient norm bounds the value of an affine function throughout a projection.

\para{The endpoint convention}
Cut the horizontal axis at all projection endpoints. On each open cell, define the load as the sum of the masses of the bands covering the cell. At a breakpoint we use the limit from the relevant side. We never add the two limits. In a sweep, release an ending band before inserting a starting band. For instance, superpose a lower band of height $1/2$ across $[0,1]$ and an upper band of height $1/2$ on each of $[0,1/2]$ and $[1/2,1]$. Both one-sided loads at $1/2$ are one. Summing all closed projections there would give $3/2$. Only the one-sided bounds are required, since any intersection of two interiors persists on an open interval.

\para{Hypotheses}
 A block has a time interval of length $v$. Each band has a distinct time in it. The family has the following properties.
\begin{enumerate}
\item Where open projections overlap, the bands are disjoint and ordered from bottom to top in increasing time. By continuity the same weak inequalities hold on the closure of a positive overlap.
\item For two bands with the same projection, the difference between their middle lines in the norm $\|mx+c\|_*=|m|+|c|$ is at most $C$ times the time difference.
\item The mass of a band is at most $\beta v$. Divide time into $1/\beta$ equal subintervals, where $1/\beta$ is an integer. Every projection present occurs in every subinterval.
\end{enumerate}
The third condition is obtained by deletion in Section~\ref{regtime}. No assumption is made about a minimum nonzero overlap length.

\begin{lemma}[Combining a block]\label{combine}
For sufficiently small fixed $\beta>0$ the block can be replaced by interior-disjoint bands with the following properties. Let $M$ be the number of different pairs of projection and label, and let $K$ depend only on $a,C,\eta$.
\begin{enumerate}
\item Total lost mass is at most $\eta v$. Loss is by deletion only for each pair. The total number of pieces over all pairs is at most $K(1+M)^{6}$. Each piece keeps the projection or translates it by $\delta$ to the left or right, for a single fixed rational $\delta>0$ chosen in the proof. Slopes differ by at most $Kv$ from the original slopes of the contributing bands.
\item At every abscissa in the interior of a new projection there was an old covering band, apart from finitely many endpoints. At such an abscissa, all new occupied ordinates lie between the lowest and highest old occupied ordinates there, with an allowance of $\eta v$ on either side.
\end{enumerate}
All constants are effective. The statement is existential. The search later uses only its conclusions.
\end{lemma}

The reason to control the occupied ordinates separately at each abscissa is that different time blocks need not appear in disjoint horizontal strips. We give the proof in several steps.

\subsection{An affine lower and upper line for each region}
For each projection $I$ take one of its middle lines in the first time subinterval and one in the last, writing them as $L_I,U_I$. They differ in norm by at most $Cv$. At any interior point of $I$, all the bands of $I$ are between these lines up to $(2C+2)\beta v$ on either side. Indeed only earlier bands in the first subinterval and later bands in the last subinterval need the Lipschitz estimate. If the projections $I,J$ have positive overlap, then throughout that overlap
\begin{equation}\label{early}
 |L_I-L_J|,\ |U_I-U_J|\le 2C\beta v.
\end{equation}
For example, compare the chosen first band of $I$ with a band of $J$ in the second subinterval and then use the Lipschitz estimate within $J$. Interchange $I,J$ for the other direction. At the top use the penultimate subinterval.

Join projections whose intersection has length at least $\delta$, with $0<\delta<a/10$. Equivalently shrink both ends of all intervals by $\delta/2$ and join intersecting closed intervals. Each component has an interval as its original union, called its domain $D_j=[l_j,r_j]$, indexed from left to right. There are at most $2/a$ components. Only consecutive domains can overlap and the length of their overlap is less than $\delta$. Indeed the shrunken component unions are disjoint intervals of lengths at least $a-\delta$. A shortest path inside a component has at most $4/a+4$ vertices, as the shrunken intervals in alternating positions are pairwise disjoint.

On an edge, extrapolating \eqref{early} from length $\delta$ gives a bound $10C\beta v/\delta$ on the coefficient difference. In each component choose one representative projection and use its two lines $L_j,U_j$. With $A=10^4(1+C)(1+1/a)^2$ and $\lambda=A\beta/\delta$ we have the following estimates for $\lambda<1/100$.
\begin{itemize}
\item The lower and upper lines of every member differ in norm from the respective representatives by at most $\lambda v/10$. Every member's middle line is within $(C+1)v$ in norm of $L_j$.
\item At each covered abscissa of $D_j$, $L_j$ and $U_j$ are within $\lambda v$ of old occupied points. The component bands are contained between $L_j-\lambda v$ and $U_j+\lambda v$.
\item On the positive overlap of neighboring domains the two lower lines agree to within $\lambda v$, and so do the two upper lines. At every such point the sum of the masses of covering bands of both components is at most
\[
                 f_j(x):=U_j(x)-L_j(x)+4\lambda v .
\]
The same bound holds on every open cell of one component, with the corresponding one-sided inequalities at its endpoints.
\end{itemize}
To see the last assertion, fix a cell in a positive overlap and choose a covering interval from each component. Their common projection has positive length. Apply \eqref{early} to them and the representative estimates on both sides. The discrepancy for either pair of representative lines is at most $(2C\beta+\lambda/5)v\le\lambda v$. Relative to the lines of component $j$, the occupied sections of both components therefore lie between $L_j-2\lambda v$ and $U_j+2\lambda v$. They have pairwise disjoint interiors on the cell. Adding their lengths proves the bound, which extends separately to either endpoint by continuity of the two envelope lines. For a single component the same argument needs just its own envelope.

The function $f_j$ is affine, nonnegative, at most $(C+1)v$ and has slope at most $Cv$ in absolute value. These properties also hold when the component consists of one projection.

\subsection{Two kinds of layers}
Replace equal projection-label pairs in one component by their total masses. Sweep $D_j$ from its end of smaller capacity $f_j$ to its end of larger capacity, choosing either direction for a tie. Use a vertical layer coordinate $z\in[0,f_j(x)]$. At an interval start assign free portions of total length equal to its mass, in order from zero. Keep them unchanged until the interval ends. At a tie release ending portions first. The capacity bound and its monotonicity prove feasibility. In detail, suppose that just after the releases at $x$ the occupied length is $z$ and the new intervals have total mass $b$. On the cell immediately ahead the load is $z+b$. Taking its limit at $x$ gives $z+b\le f_j(x)$. Thus the available length is at least $b$, and monotonicity keeps the assignment feasible until the next event.

For a component with $m$ pairs, the sweep uses at most $2m+4$ elementary layer intervals. In fact one allocation can introduce at most the current capacity endpoint and one new interior division. Include also the two extreme capacities. At each layer height the resulting row consists of disjoint open intervals in $x$, possibly with gaps, and carries at most $1/a$ labels counting repetitions. Put
\[
        p_j=\min_{D_j} f_j,\qquad d_j=\max_{D_j}f_j-p_j .
\]
Call the layer range $[0,p_j]$ persistent. Keep even its empty rows. The other layers, with coordinate $t=z-p_j>0$, occupy a triangle whose height grows from zero to $d_j$.

In the triangle discard the part $0<t\le 3(C+1)\delta v$. Translate the rest horizontally by $\delta$ toward the smaller end and lower the layer coordinate $t$ by $3(C+1)\delta v$. Every surviving interval is now at least $\delta$ from both ends of $D_j$. Indeed, before the move it was more than $3\delta$ from the smaller end by the growth bound $Cv$. The available capacity differential decreases by at most $C\delta v$. Thus the moved layers still fit in the original triangle. If $d_j=0$ this step is empty. The total mass loss over the block is at most
\begin{equation}\label{triangleloss}
                 6(C+1)\delta v/a^2 .
\end{equation}
The moved layers cannot meet another component. The triangles will be distributed among different gaps between persistent layers at the end of the proof.

\subsection{Coupling the persistent layers at one overlap}\label{couple}
Consider a positive overlap $[l_{j+1},r_j]$ of two consecutive domains. We will prescribe positions at $r_j$ for the left component and at $l_{j+1}$ for the right component. Write
\[
                  b_0=\max(f_j(r_j),f_{j+1}(l_{j+1})).
\]
Every persistent row on the left has a reach $R$, the last right endpoint clipped from below at $l_{j+1}$, using this lower endpoint for an empty row. A right row has a reach $S$, the first left endpoint clipped from above at $r_j$, using $r_j$ for an empty row. For any interior point $x$ of the overlap, except for endpoints, the left row covers it exactly when $R>x$, and the right row covers it exactly when $S<x$. This uses the minimum projection length $a>\delta$. Consequently, with measures in the two layer coordinates,
\[
      |\{R>x\}|+|\{S<x\}|\le b_0+C\delta v .
\]
This estimate concerns the old horizontal layer assignment and follows from the joint load estimate. It is valid before moving any layers in the plane.

Fix a small $\zeta>0$. Sort each side by increasing reach. Cut each sorted list into portions of mass $\zeta v$ except possibly the last, allowing splits. Round the left reaches up to the largest reach in their portion and right reaches down to the smallest. For any threshold this costs at most $\zeta v$ on either side, since only a portion straddling that threshold can add to the measured set. Give each list total length
\[
                   b_*=b_0+(C\delta+2\zeta)v
\]
by padding with empty rows of the corresponding empty reach. Sort both lists again by their rounded reaches. Pair equal rank coordinates. Then the rounded left reach never exceeds the rounded right reach except possibly on a null set. Indeed, refine the two rank partitions by all their endpoints. If a positive-length rank interval carried rounded values $\widehat R>\widehat S$, choose $x$ strictly between these two values and different from all projection endpoints. The suffix $\{\widehat R>x\}$ and the prefix $\{\widehat S<x\}$ would overlap on that entire rank interval. Together they cover the rank range $[0,b_*]$, so the sum of their lengths would exceed $b_*$. This contradicts the rounded threshold bound. The case $\widehat R=\widehat S$ permits a boundary contact. Subdivide at the finitely many rank boundaries. Whenever a left and right portion are paired, \emph{every} row in the corresponding two reach groups is horizontally disjoint across the overlap. This last assertion follows from the directions of rounding. It is essential for keeping the number of different vertical separations bounded.

At an end facing no positive overlap, just use its own capacity as list length, with one group of real rows and empty padding. The two list lengths at a component, denoted $b_{j,L},b_{j,R}$, satisfy
\begin{equation}\label{padding}
  0\le b_{j,X}-f_j(x_X)\le (4\lambda+4C\delta+2\zeta)v,
  \qquad x_L=l_j,\quad x_R=r_j .
\end{equation}
Use the agreement of lower and upper lines on the overlap and the bound on capacity slopes.

\subsection{One ordering valid at every overlap}
Pairings at two ends of the same region need not use the same order. We now construct one order. Refine the persistent rows at each component by the two reach groups, one at each end. Each resulting portion retains its entire list of labeled intervals. Couple independently at each overlap according to the rank matching, including any empty padding. This is feasible because the mass available in each reach group is exactly its marginal in the matching. For instance, within each paired group take the product coupling of the conditional distributions of rows. A real row retains its identity at both ends of a component. An empty padding portion belongs only to its own end.

For a precise construction, use a layered flow directed from left to right. At a component, a real row carries its full mass from the left to the right end. At an overlap transmit the prescribed coupling between rows. A match with padding terminates or starts the real flow there. Padding paired with padding can be ignored. Source and sink arcs represent these starts and ends, including the two external ends. Conservation at real rows follows from the marginals, and no cycle is possible. Decompose the flow into paths by repeatedly subtracting the smallest positive flow on a source-to-sink path. Every path runs through consecutive components. It specifies a row in each of them, including when that row is empty of intervals.

The code of a path is its range of components and the two reach group indices in each visited component. Combine paths of the same code, adding their masses. There is a bound $P$ on the number of codes depending only on $a,C,\zeta$, since there are at most $2/a$ components and at most $2+(C+1)/\zeta$ real groups per end. In particular $P$ is independent of $\delta,\beta$ and the number of original intervals. List the codes in any fixed total order.

At a common overlap assign one vertical segment per code present on at least one of its two sides, with length equal to its mass, in the chosen order. A code continuing across the overlap uses the same segment on both sides. A terminating or starting code uses the segment only on its own side. Write $c$ for the mass paired from real to real rows, $s'$ for padding to real, $d'$ for real to padding and $z'$ for padding to padding. Conservation gives left real mass $c+d'$ and right real mass $c+s'$. Since continuing paths use the same segment, the union of segments has length
\[
        (c+d')+(c+s')-c=c+d'+s'=b_*-z'\le b_* .
\]
This count is unchanged by aggregating paths of the same code. A code is either present on both sides of this cut or has a specified start or end there. At a boundary with no positive overlap, end all paths on its left and start new ones on its right. At an outer or unpaired end use all codes present there, again in their order. Leave unused space at the top. Insert an extra spacing of $\sigma v$ between consecutive codes, using the same spacings on the two sides at a common overlap. Measure all these positions relative to $L_j$ at the corresponding end of the component. We specify $\sigma$ below.

Within a component, each code present has the same mass at its two ends and all these codes appear in the same relative order. Join corresponding endpoints by straight segments. This creates parallel-sided bands of constant vertical thickness, one per code, although different codes can have different slopes. They cannot cross by linear interpolation. Within a code, stack its individual path portions in any fixed order in this component, parallel to its lower boundary. A portion of height $z$ carries its row by restricting that band to the intervals of the row. The ordering inside a code need not agree across components, since its two facing reach groups were rounded to be wholly compatible.

\para{Checking contacts throughout the overlap}
The total height used relative to $L_j$ at either end is bounded by the list length plus $P\sigma v$. Require $P\sigma\le\eta/10$ and the excess in \eqref{padding} at most $\eta v/4$. The relative slopes of the boundaries of code segments are then at most $K_1v$ with $K_1=10(C+2)/a$, by interpolation over length at least $a$. At any point in the overlap, two different codes prescribed on opposite sides in their common order lose at most $(\lambda+2K_1\delta)v$ of their endpoint separation. This uses \eqref{early} in the form of the agreement of the two lower lines and the movement of the two relative boundaries over at most $\delta$. Choose
\[
                  \sigma=2\lambda+4K_1\delta.
\]
The remaining separation between different codes is at least
$\sigma v-(\lambda+2K_1\delta)v=\sigma v/2$. For the same code the reach comparison already gives disjoint open projections. No moved triangular layer reaches the overlap.

\para{Using the gaps}
Define the padded ceiling $C_j$ by affine interpolation of the two values
\[
 C_j(x_X)=L_j(x_X)+b_{j,X}+P\sigma v,\qquad X\in\{L,R\}.
\]
Between $L_j$ and $C_j$ the region occupied by the codes has total vertical length $p_j$ at each endpoint, counting even the portions carrying empty rows. Thus at the larger end $x_+$ the gaps between and outside these codes have combined length at least
\[
 C_j(x_+)-L_j(x_+)-p_j
 \ \ge\ f_j(x_+)-p_j=d_j .
\]
If $d_j=0$, there is nothing to insert. Otherwise, in successive gaps take vertical segments of lengths $d'_i$ up to the available lengths, stopping at $\sum_i d'_i=d_j$. Omit zero lengths. Join each segment to a point of the same gap at the smaller end. The gap, defined by affine inequalities, is convex, so the resulting triangle stays inside it. If there are no persistent codes the whole region is one gap.

In triangle $i$ place a copy of the trimmed and translated triangular layers, multiplying their layer coordinate by $d'_i/d_j$ and adding the lower line of the triangle. Each original retained piece of thickness $b$ contributes $b\,d'_i/d_j$ in copy $i$. The sum is exactly $b$, separately for every projection and label. The copies preserve horizontal supports, so none enters a neighboring overlap. Both endpoints of the lower line have values relative to $L_j$ between zero and $(C+2)v$. The length of the domain is at least $a$, so its relative slope is bounded by $K_1v$.

\para{The affine formula for a triangular layer}
For example, measure $x$ from the smaller end in a domain of length $L$. A triangular layer $t\le z\le t+b$ with $t+b\le d_j x/L$ on its interval is placed in a triangle with affine lower line $G$ and base $d'>0$ by the rule
\[
              G(x)+\frac{d'}{d_j}t\le y\le
              G(x)+\frac{d'}{d_j}(t+b).
\]
The upper bound is at most $G(x)+d'x/L$. Both offsets from $G$ are constant in $x$, so adjacent layers stay disjoint and the thickness is constant. The same formula works if the smaller end is on the right, with $x$ measured toward the left.

\para{Piece count and constants}
Over the whole block there are at most $2M+O_a(1)$ elementary rows. Splitting at reach boundaries adds only a bounded number per component per end. The flow has at most $O_{a,C,\zeta}((1+M)^2)$ arcs, so the path decomposition uses at most that many pieces of paths. Each carries at most $1/a$ intervals per component. There are at most $P+1$ triangular copies per component. This proves even a quadratic bound on the number of output pieces up to a parameter factor. The weaker sixth power in the lemma allows redundant subdivisions. To make the constants explicit, put $J=\lceil2/a\rceil$, $U=4+\lceil(C+1)/\zeta\rceil$, and take
\[
 P=(J+1)^2 U^{2J},\qquad K=\lceil 100+P+K_1+J+U+C\rceil^{10}.
\]
Indeed $J$ bounds the number of components and $U$ bounds the groups at either end. After all reach cuts each component has at most $2M+4+2U$ real row portions. A coupling uses at most the square of this count plus padding, and the number of paths is at most the number of arcs, counting source and sink arcs. These bounds, and the $P+1$ possible triangular copies, are covered by this $K$.

Choose first $\zeta<\eta/100$, then the bound $P$. Choose rational $\delta$ small enough for \eqref{triangleloss} to be at most $\eta v$, for $4C\delta<\eta/20$ and for $4PK_1\delta<\eta/20$. Finally choose $\beta$ an inverse power of two sufficiently small for $4\lambda<\eta/20$ and $2P\lambda<\eta/20$. This gives the two required bounds on spacings and padding. Every new piece lies within its component domain and between $L_j$ and $L_j+f_j+(\eta/4+\eta/10)v$ by interpolation. At a nonendpoint $x$ of a new piece there is an old covering projection in the component, whose first and last chosen bands give occupied points within $\lambda v$ of $L_j(x),U_j(x)$. Thus the largest excess over the old upper ordinate is at most $(5\lambda+\eta/4+\eta/10)v<\eta v$, and the deficit below the old lower ordinate is at most $\lambda v$. The norm bounds on $L_j$ relative to the old middle lines and the bounds on the new relative slopes give the slope estimate, increasing $K$ if necessary. This proves Lemma~\ref{combine}. \hfill$\square$

\subsection{Checking the example in the introduction}\label{match_example}
Return to the matching in Section~\ref{overview:join} on page~\pageref{overview:join}. We check the capacity inequality in the idealized case of limiting endpoint data. Suppress the small safety margins and hold the facing capacities fixed at three over the magnified overlap.

The left reaches are $0.35$ on mass $0.5$ and $1$ on mass $1.5$. The right reaches are $0$ on mass $1$ and $0.65$ on mass $0.5$. At each interior point except an endpoint, the joint load is
\[
  |\{R>x\}|+|\{S<x\}|=
  \begin{cases}
     2+1=3,&0<x<0.35,\\
     1.5+1=2.5,&0.35<x<0.65,\\
     1.5+1.5=3,&0.65<x<1.
  \end{cases}
\]
Thus three units suffice. Pad the left list at the beginning by one and the right list at the end by $1.5$. Equal ranks pair the half unit on which $R=0.35$ with the half unit on which $S=0.65$. This is precisely the shared path $B$ in the diagram.

The rank order used to find the pairing is $C,B,A$. We are free to place the paths in the common vertical order $A,B,C$. Path $A$ uses $1.5$ units only in the first component and path $C$ uses one unit only in the second. The half unit of $B$ therefore occupies heights $[1.5,2]$ at both facing ends, while its two occupied horizontal portions remain disjoint. The increasing capacity from $2$ to $3$ leaves a triangle of base one above $B$ on the left. The decreasing capacity from $3$ to $1.5$ leaves a triangle of base $1.5$ below it on the right. Only the layers moved away from the contact enter these triangles.

\section{Finding a useful time scale}\label{regtime}
To see the point of recurrence, imagine that a projection occurs only at the beginning of a block. Its first line can still be compared with its neighbors, but its last line carries little information about the end of the block. The test below locates a time scale at which the total thickness affected by this problem is small.

We apply Lemma~\ref{combine} simultaneously in many blocks. We must justify its recurrence assumption and the later rounding to whole items. In this section $M\le C_{\err} P_n^{C_{\err}}$ denotes a common upper bound on the number of projection-label pairs in Section~\ref{fastx}, valid for any $p$.

Start a fresh order and clock on the moved bands, using only the fixed unit-weight anchors of Section~\ref{time}. Pad the clock to a fixed power of two $T$. Thus $[t_i-b_i/4,t_i+b_i/4]$ are disjoint intervals within the clock for the band heights $b_i$. Fix $a=a_0$ and use the same-projection Lipschitz bound of that clock as $C$, for example $C=500(1+1/a_0)$. Use $\eta={\err}/(100T)$ in Lemma~\ref{combine}, fixing $K,\beta,\delta$. Choose an inverse power of two $v_0>0$ small enough that $Kv_0$ is less than one quarter of each slope tolerance. Write $Q=K(1+M)^6$, rounded up. This bounds the number of pieces per combined block.

For the entropy test let $\beta_0=\beta/8$.
Choose a fixed power of two $R\ge24/(a_0 {\err})$, and a power of two $D_n$ with
\[
             D_n\ge \max(100/\beta_0, 1000 T Q/{\err}, 100R).
\]
Use the next such power so $D_n$ remains polylogarithmic. Choose $m$ of order $O_{\err}(1+\log P_n)$ as specified below. Use the $m$ successive block lengths
\begin{equation}\label{vchoice}
      v_j=v_0(4RD_n)^{1-j},\quad 1\le j\le m,
       \qquad p=v_m/(10 D_n).
\end{equation}
Decrease $v_0$ also to make $p\le {\err}$. This completes the choice deferred in Section~\ref{labels}. In particular
\begin{equation}\label{subsize}
             \log(1/p)=O_{\err}\big((1+\log P_n)^2\big).
\end{equation}
The logarithm in estimates of running time may be taken to base two.

\para{Entropy estimate}
Color the clock by the projection of each band on its disjoint interval of length $b_i/2$ and by a dummy color elsewhere. The colors number at most $M+1$. For a partition into equal blocks define its conditional entropy as the weighted average of $-\sum_z q_z\log_2 q_z$ of their color proportions, weighted by the fraction of clock length. Zero terms are zero. This number lies between zero and $\log_2(M+1)$ and decreases under refinement by concavity. We detail the amount of decrease needed.

In a block $I$ of length $v$, subdivide into $1/\beta_0$ equal children. Call a positive color proportion $q_z$ deficient if the proportion $q_{z,d}$ in some child $d$ is less than $q_z/2$. Its contribution to the entropy decrease on that block is
\[
     \beta_0\sum_d q_{z,d}\log_2(q_{z,d}/q_z)
       =\frac{q_z\beta_0}{\ln 2}
          \sum_d (x_d\ln x_d-x_d+1),\qquad x_d=q_{z,d}/q_z .
\]
Here the denominator is the natural logarithm of two. All summands are nonnegative and for $0\le x_d\le1/2$ the summand exceeds $1/10$. Thus the total length occupied in the clock by deficient colors, counting deficiency locally in each block, is at most $10T/\beta_0$ times the entropy drop. Each subdivision is refined by the next block partition. Therefore the sum of all $m$ drops is at most $\log_2(M+1)$.

\para{Deleting bands}
At a scale $v$ mark for deletion all bands of mass in $[v/D_n,Rv]$. These ranges are disjoint over the $m$ choices. Their total mass summed over choices is at most $2/a_0$. Consequently one choice has the sum of $4/\beta_0$ times its marked mass and twice its deficient-color length at most
\[
             \frac{8/(a_0\beta_0)+20T\log_2(M+1)/\beta_0}{m}.
\]
Choose $m$ by dividing this numerator by ${\err}$ and rounding up, using $\lceil\log_2(M+1)\rceil$ for the logarithm. This uses the promised order of growth. Keep the bands above $Rv$ as individual positions. Call them large in this paragraph only. Delete the marked bands. The remaining small bands have mass below $v/D_n$.

Exclude every block meeting the closed charging interval of a large band. A block completely inside that interval contains no small center. Only the two end blocks and possible endpoint contacts matter. Small bands centered in any one block have total mass at most $3v$ by their disjoint charging intervals. There are at most $2/(a_0 Rv)$ large bands. Hence this deletion costs at most $24/(a_0 R)\le {\err}$ for sufficiently large fixed $R$. Large bands themselves stay in place. Delete small bands whose charging intervals meet block boundaries. This costs at most $2T/D_n$ since at most two meet any boundary.

For the following test, prevent contamination from other blocks by using only the second through penultimate children, indexed from one. For each nonexcluded block delete all remaining bands of a projection if the color was deficient there, or if some such interior child has none of this color's remaining charge. The first loss is at most twice the deficient-color length. In the second case, for a nondeficient color of proportion $q_z$, at least $q_z\beta_0 v/2$ of charge in that child must have been supplied by marked bands. Indeed a small charging interval meeting a block boundary cannot reach an interior child, and no large charge is present. A small charging interval reaching an interior child has center inside that block. Thus deleting at most $2q_zv$ in mass costs at most $4/\beta_0$ times the removed charge of that color in the block. The charges used for distinct block-color pairs are disjoint. Since marked charging length is half the marked mass, the original marking and this secondary deletion cost at most $(1+2/\beta_0)$ times marked mass, within the allowance $4/\beta_0$. All deletions combined so far cost at most $3{\err}$.

We check the recurrence hypothesis of Lemma~\ref{combine}. Each required subinterval of length $\beta v$ has an interior child of length $\beta_0 v$ with distance at least $\beta_0v$ from either endpoint of the required interval. Positive surviving charge there gives a center in the required subinterval because the charging radius is below $v/(4D_n)$. Deleting whole colors cannot spoil another color. This establishes recurrence.

\para{Restoring global order}
Apply Lemma~\ref{combine} in every nonexcluded block of the chosen scale. Its mass loss is at most $\eta T\le {\err}$. A block containing a large center was excluded. Order the blocks by time, keeping the large positions in their own blocks. Translate the output of block number $j$, counted from zero, upwards by $(2j+1)\eta v$. For any two different blocks and any common abscissa off the finite set of endpoints, the old bands of the earlier block were all below those of the later one. The second assertion of Lemma~\ref{combine} proves disjointness after translation. Boundary contacts follow by continuity, or directly because any interior intersection persists on an open set. The extra height is at most $2\eta T$. The number of combined pieces is at most $TQ/v$ in addition to the individual large bands. Their abscissae are still from polylogarithmic lists, using zero or a signed $\delta$ as extra displacement.

No branch of the algorithm searches for an entropy-minimizing clock or measures a real-valued color distribution. This argument guarantees existence of a short list of pieces with the stated properties. The cap $TQ/v_m$ works at every possible chosen scale.

\section{From pieces to whole assignments}\label{whole}
We reduce the combined block description to a finite list of three kinds of slots. Keep every slot's projection from the preceding proof, including its possible translation. Its wide label and angular bin, if present, still prescribe its exact horizontal length. A piece does not contain two different labels or projections. Angular bins are part of the labels in the geometric construction.

\para{Individual wide items}
For the items $b>p$ of Section~\ref{labels}, within each piece of height $z$ of a given label, make $\lfloor z/((1+2{\err})\bar b)\rfloor$ slots, each of height $(1+2{\err})\bar b$, parallel to that piece. Keep the uncombined individual positions of these labels as they are. Per combined piece the height loss is below $v/D_n$, since the original bands which were combined all satisfied this bound. Hence the total loss is at most $TQ/D_n\le {\err}$. The old witness used at most the available number in each label, and after rounding down a subset can be used. Actual dimensions in a label fit by Section~\ref{newslots}. Each slot has height at least $p$.

\para{Divisible wide capacities}
For $b\le p$, use the length label of each piece with capacity
\[
                      u'=p\left\lfloor\frac{z}{(1+2{\err})p}\right\rfloor
\]
and band height $(1+2{\err})u'$. Delete zero capacities. All original bands of this kind had height below $v/D_n$ by \eqref{vchoice}. The lost capacity is at most $pTQ/v\le {\err}$. Each such slot can take any list of wide items of thickness $b\le p$ whose length is at most its label, provided their thicknesses sum to at most $u'$. Its horizontal length still comes from \eqref{fastlength}. The width test applies separately to the members of the stack, even if it would fail for a single rigid rectangle of thickness $u'$.

For these items an explicit prefix calculation gives the best fractional area. Order the items by decreasing length $a_i$, breaking ties arbitrarily. Order the positions by decreasing length limit $\ell_j$. Concatenate their capacities $u'_j$ in this order on one line. The part eligible for item $i$ is exactly the initial interval of length
\[
                  U_i=\sum_{j:\,\ell_j\ge a_i} u'_j .
\]
Let $b_i$ here denote normalized thickness. Starting at $Y_0=0$ put
\[
             Y_i=\min\{Y_{i-1}+b_i,\ U_i\} .
\]
Assign the thickness segment $(Y_{i-1},Y_i]$ to item $i$, treating the positions as left-open and right-closed as well. This is feasible because $U_i$ is nondecreasing. By induction $Y_i$ is the greatest possible thickness served from the first $i$ items. Indeed any such thickness is bounded by the optimum for the preceding prefix plus $b_i$, and by $U_i$. For a list of $m$ items put $a_{m+1}=0$. The total area served is
\[
          \sum_{i=1}^{m} a_i(Y_i-Y_{i-1})
          =\sum_{i=1}^{m}(a_i-a_{i+1})Y_i.
\]
The coefficients on the right are nonnegative, so the construction also maximizes fractional area. Its value depends only on the aggregate capacity at each length limit. In particular it is at least the value retained from the initial rank shift in Section~\ref{labels} after all deletions and capacity roundings.

Drop any item with positive service that was served only in part or that uses two or more positions. A partially served item ends at $Y_i=U_i$, the right endpoint of a position, and a split item crosses such an endpoint. Since the assigned segments are disjoint, at most one dropped item can be charged to each position. This loses at most $p$ of normalized area per position. Impose on the search a bound $TQ/v_m$ on the number of these positions. Its total rounding loss is at most ${\err}$. This is why the cutoff $p$ is chosen below all selected time scales.

\para{Auxiliary positions}
An original auxiliary position of level $w$ had height $K_a w$. The retained positions may have been split by the geometric proof. Within each original projection collect the new auxiliary pieces of one block and restore the old auxiliary heights without splitting. Use one piece after another. If the next height does not fit, reject that height and close the piece. Where an erasure in the combining step only removed fractional mass, use the whole pre-combination list of small heights for this projection in this block. Stop after the last piece and reject any remaining demand. All these heights are less than $v/D_n$. The total loss is at most the fractional loss plus one maximum height per piece. Indeed whenever demand remains after the last piece, each piece had unused space less than the rejected height. If demand ran out earlier only the individual rejections can have been lost. The additional loss is therefore at most $TQ/D_n\le {\err}$. Uncombined positions remain individual.

For each resulting position sum its restored levels to obtain $w_{\rm sum}$, including the case of one uncombined level. If this sum is below $p$, erase it, losing at most $pTQ/v\le {\err}$ in levels because every uncombined large band has $K_a w>Rv$. Otherwise round down to a level $w'$ on the geometric grid starting at $p$ with ratio $1+{\err}$. Use band height $K_a w'$. The received reference width is $W_j=h(1+{\err})^5 w'$, so
\begin{equation}\label{mergew}
           W_j/h\ge(1+{\err})^4\sum w\ge(1+{\err})^3\sum v_{\rm gap},
\end{equation}
where $v_{\rm gap}$ denotes the corresponding original gap heights in Section~\ref{space}. Thus the reassignment of the small rectangles may use superadditivity. It is important that only whole old levels enter this inequality.

Every auxiliary band can hold a rectangular box with transverse width and longitudinal length
\begin{equation}\label{receive}
                         S_j=(1+{\err})W_j,\qquad (1-{\err}){\wcol} .
\end{equation}
For a permitted slope $m$ the physical normal distance between its sides is $hK_a w'/\sqrt{1+h^2m^2}$, strictly larger than $(1+{\err})^6h w'$ for sufficiently small $h$. The longitudinal ends cost at most twice the physical thickness. Use $h\ll {\err}{\wcol}$, the fixed slope bound, and $w'\le 2$, which follows from the ceiling. Approximate the parallel direction by a rational unit direction with error at most a sufficiently small fixed multiple of ${\err}h w'$ and center the box. The fixed slack makes this legal. All boxes in a level are interchangeable, including when their abscissae differ.

\para{Search records and losses}
For geometry we need at most $N_*=\lceil 10/(a_0 p)\rceil$ slots by area, since each has height at least $p$, span at least $a_0$ and all fit in height below two. There are $O_{\err}(1+\log(1/p))$ demand records. For each of the first kind we count copies per size group, ignoring the angular bin. For the second kind we sum the capacities in units of $p$ per length label. For the third kind we count copies per rounded auxiliary level. Record also the number of slots of the second kind. The bounds for the first kind follow from $b>p$. There are at most $1+1/({\err}s)$ records for the second kind. The third kind has the displayed logarithm by geometric rounding. Every record is a nonnegative integer bounded by $O_{\err}(N_*^2)$. There are only polynomially many different individual placement descriptions in $N_*$ and $P_n$ for fixed accuracy before choosing a middle line. The list of second-kind capacities need not be used as separate coordinates of the totals.

In total, the wide items of the successful flat trial lose at most $20{\err}$ normalized area after the initial size and area cutoffs. The two grouping losses are at most ${\err}$ each, the angular loss at most $2{\err}$, the block exclusions and combining loss at most $4{\err}$ in mass, and the two capacity roundings and prefix rounding at most $3{\err}$ together. A lost unit of wide capacity costs at most one unit of area since lengths are at most one. For individual wide labels lost to the angular deletion use the comparison with predecessor area. In the reconstruction, choosing the largest-area members of each label up to the number of positions does at least as well as truncating its surviving witness subset. Auxiliary levels lost during exclusions, combination and restoration sum to at most $8{\err}$, since $K_a\ge1$. The earlier gap deletions are accounted for separately.

\para{Order of the choices}
The following diagram distinguishes an upper bound on the number of labels from their actual values. A bound on the number of projections is enough to choose the time scales. The lengths and the labels themselves can be computed afterwards.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={align=center,font=\small},
box/.style={fill=sea!7,draw=sea!78,rounded corners=2pt,text width=4.05cm,minimum height=1.05cm},
arr/.style={-{Stealth[length=2mm]},thick,draw=ink}]
\node[box] (a) at (0,0) {Accuracy, size cutoffs,\\ geometric tolerances};
\node[box] (b) at (5.0,0) {Bounds on lists and\\anchors uniform in $p$};
\node[box] (c) at (10.0,0) {Upper bound $M$ on\\projection-label pairs};
\node[box] (d) at (10.0,-1.55) {Block bounds $Q,D_n,m$\\ and scales $v_j$};
\node[box] (e1) at (5.0,-1.55) {$p=v_m/(10D_n)$\\ and actual labels};
\node[box] (f) at (0,-1.55) {Finite placements,\\table and assignment};
\foreach \x/\y in {a/b,b/c,c/d,d/e1,e1/f} \draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}

\section{Searching for the reduced packing}\label{simpledp}
The reduced list size permits a direct dynamic program. Write
\[
                  b_n=1+\log_2 P_n .
\]
By \eqref{subsize}, $\log N_*=O_{\err}(b_n^2)$. Even a search with cost exponential in a fixed power of $\log N_*$ is affordable.

\subsection{Finite lists of lines}
Enumerate the projections from Section~\ref{fastx} together with the extra translations $0,\pm\delta$ from Lemma~\ref{combine}. All widths are exact. Include every label, height and angular choice allowed by Section~\ref{whole} with that projection. Angular labels determine a closed rational slope interval for the final line. The witness has room for a further small change in slope by the choice of $v_0$. Write the middle line as $mx+c$.

Use once more the order and clock of Section~\ref{time} on the reduced witness, with the fixed coarse anchors, and $N$ the next power of two above $N_*$. Take the fixed bound on clock length to be $T$ as before, and use ticks of length $\tau=1/(2N)$. Add ${\err}+\rho t_i$ to each line, with $\rho={\err}/T$. Each overlapping pair in time order now has vertical separation at least $\rho|t_i-t_j|$. Round both coefficients on a rational mesh at most $\rho\tau/100$, also smaller than a quarter of the slope tolerances. The witness then satisfies the following properties.
\begin{enumerate}
\item It fits with ceiling $1+60{\err}$. Every slot has a line in a list of size $O_{\err}(N^2)$, since both coefficients are bounded by constants.
\item Every positive projection overlap in time order has band separation at least $\rho|t_i-t_j|/2$ throughout its closure. Center times are distinct.
\item If two projections overlap by at least $a_0/4$, their middle lines differ in coefficient norm by at most $C_1|t_i-t_j|$ by the anchor estimate, including the translation and rounding. Also $b_i+b_j\le2|t_i-t_j|$ by \eqref{clock}. Thus the same coefficient estimate with a larger $C_1$ holds for the top lines and for the bottom lines.
\end{enumerate}
The clock rule is only used for existence. The dynamic program uses the tick indices as freely chosen labels. The bit lengths of the lists are polynomial in $L$ for fixed accuracy, with absolute polynomial degree. In particular no angle, slope or ordinate search has size proportional to $1/h$.

\subsection{Block records}
Group the projections by their two endpoints on a fixed mesh smaller than $a_0/100$. Within one class any two intervals overlap in length at least $a_0/2$ and all have a common interior point. Build a full binary tree on the ticks, padding by empty ticks to a power of two. At a node partition its ticks in two ways, once from each end. Use maximal dyadic subnodes $U$ satisfying
\[
    |U|=1\qquad\text{or}\qquad
    |U|\le\alpha(1+\operatorname{dist}(U,\text{chosen end})),
\]
where lengths count ticks, distance counts the number of intervening ticks in the node before $U$ from that end, and $\alpha>0$ is a small fixed rational. There are $O_\alpha(1+\log N)$ parts at either end. Indeed at each length only $O(1+1/\alpha)$ parents fail near that end. A part at a parent node is a union of parts at its children measured from the same end. The distance from the parent end never decreases compared with the distance from that end of the child. More explicitly, each admissible child part is itself admissible at the parent. Since dyadic nodes are nested or disjoint, it lies inside a unique maximal parent part. Thus the parent can form its extrema by scanning entire child parts. No value inside a part ever has to be recovered from its extrema.

The diagram in Section~\ref{overview:search} on page~\pageref{overview:search} uses $\alpha=1/2$ for clarity. For example, the part starting at distance $16$ with length $8$ satisfies $8\le(1+16)/2$, but its parent of length $16$ fails. We choose a smaller $\alpha$ below to control the interpolation error.

For each part and geometric class store an empty flag or the following exact numbers.
\begin{enumerate}
\item The minimum left endpoint and maximum right endpoint. Their interval is exactly the union for this class.
\item The maxima of the top lines at zero and one and the minima of the bottom lines at zero and one. Linear interpolation of a pair of maxima is an upper bound on every top line on $[0,1]$. The analogous lower bound holds for the bottom lines.
\end{enumerate}
Store the integer demand records of Section~\ref{whole} for the whole node. At leaves choose an empty tick or one permitted placement. Check the walls, slope interval, floor and ceiling directly, using the two ends of the projection. A parent record is computed from its two child records by additions and extrema.

\para{Induction invariant}
Each retained record has a reconstruction with the stored totals and extrema, fitting between floor and ceiling, with every pair of overlapping projections in vertical time order. The empty leaf and the checked single placement establish this for leaves. At a join the induction hypothesis already handles pairs within a child. Only pairs in opposite children remain. In the converse direction we prove that the rounded witness induces an attainable record at every node. The argument below verifies both induction steps.

\para{Testing a join}
Use the two partitions facing the common cut. For each pair of parts on opposite sides and each nonempty pair of classes, intersect the two recorded projection unions. If the intersection has positive length, compare the earlier interpolated upper bound with the later interpolated lower bound at both ends of this intersection. Require the upper bound to be no higher. Otherwise there is no test. To check soundness, consider a specific pair with positive overlap. Its overlap lies inside the tested intersection. If $U$ is the interpolated upper line and $V$ the lower line, the affine difference $V-U$ is nonnegative at the two test points and therefore everywhere between them. The earlier real top is at most $U$ and the later real bottom at least $V$. Point contacts need no test. This proves soundness for every pair across the cut, and induction gives soundness at the root.

For the converse let $d$ be the smallest time difference between ticks of the two parts. Write $\tau$ for the tick length. If the two near ends have $a$ and $b$ intervening ticks to the cut, then $d=(a+b+1)\tau$. By the part rule the first diameter is at most $\alpha(1+a)\tau\le\alpha d$ for a nonsingleton and zero for a singleton. The same holds for the second using $b$. At an interior abscissa of the intersection there are two actual covering bands, separated by at least $\rho d/2$ in the witness. The other members in each class and part differ from the corresponding covering band in top or bottom lines by at most $C_1\alpha d$ at zero and one. Thus the loss from the interpolated bounds is at most $2C_1\alpha d$. Choose $\alpha\le\rho/(10C_1)$. The remaining separation is at least $\rho d/2-2C_1\alpha d\ge3\rho d/10$. The endpoint tests follow by continuity. Thus the witness passes every test.

\para{Why one reconstruction suffices}
By induction the records of both witness children are present, although their stored reconstructions may be different. The tests query just the two recorded intervals and the two pairs of extreme values. The union interval of each class stays exact because all its projections share a common interior point. Thus substituting a reconstruction with the same record gives the same answer to the tests and the same parent extrema. Demands add and the cap on the number of divisible positions is also recorded. This proves that pruning to one back pointer per record preserves the witness at every level. Try each attainable root demand vector, using its recovered geometry, and keep the best completed packing. Counts of individual slots beyond the available demand can simply be forbidden. For the prefix procedure in Section~\ref{whole} capacities can be split among positions differently after substitution. The prefix values depend only on their totals at each length limit, and the cap still pays for the same worst-case rounding loss. For the small items we use all boxes of each recorded width, independently of their locations, as shown next.

\para{Cost}
There are $O_{\err}(1+\log N)$ entries per node record, including the totals. Each entry has at most $(N P_n)^{O_{\err}(1)}$ possibilities. For extrema the values come from individual placements and need not be rounded again. Hence the total table construction time, including pairwise joins and all root reconstructions, is bounded by
\begin{equation}\label{lowcost}
               F_{\err}\exp(C_{\err} b_n^4)L^{c}
\end{equation}
for an absolute $c$, before the assignment costs, which have the same form. In fact $\log(NP_n)=O_{\err}(b_n^2)$. The rational indices, comparisons and fixed sums of projection lengths have bit sizes bounded by an accuracy-dependent multiple of a fixed polynomial in $L$. Sorting and rational LPs with a parameter factor in the number of rows or columns contribute only an absolute polynomial degree in $L$.

\para{Placing real items}
In an individual slot or a slot taking several wide items, orient them parallel to the physical slope $hm$ of its line. Each uses normalized band height $b\sqrt{1+h^2m^2}\le(1+{\err}/2)b$. Keep the horizontal centers at the common midpoint and place consecutive subbands of height $(1+2{\err})b$ inside the available slot. They have vertical ends, so containment follows from the width and band inequalities. To use rational centers and rational unit directions, keep the same centers and approximate the directions by the rational circle parametrization. The width slack from \eqref{fastlength} is at least a constant times $h^2$, and the normal slack at each item is at least a constant times ${\err} h b$. To see this explicitly, let $\Delta_x,\Delta_\perp$ be lower bounds on the clearances on each side in the horizontal and normal directions, respectively. If the unit vector changes by at most $\delta$, each vertex moves by at most $(a+hb)\delta/2$, by writing its offset as the sum of the two half-side vectors. Thus $\delta<\min(\Delta_x,\Delta_\perp)/(1+a+hb)$ suffices. The common horizontal midpoint and the subband center evaluated there are rational. Bisection in the circle parameter requires only polynomially many bits. The auxiliary positions use \eqref{receive}.

\section{Filling the receiving boxes}\label{fill}
We return to physical coordinates with strip width one. The small items have $a_i\le u$, area $A_i=a_i b_i$, and total area at most $h$. We describe an LP that can use \emph{all} the positions found by a path. This avoids keeping the identity of an item that used a particular gap in the original packing.

\subsection{Finite lists of configurations at one width}\label{rates}
The price argument will compare a packing in a gap with arbitrary repetitions of a pattern. The algorithm has to generate its list before the pattern, its length or its repetitions are known. A total-height bound for one packing would leave this quantifier unresolved. We give the precise assertion here and prove it using the slab construction in Appendices~\ref{app}--\ref{lpsec}.

A configuration costs a certain length along the box, which we call time, and supplies amounts of several resources. A resource specifies eligible items and a demand for each eligible item. Assigning a fraction of an item consumes that fraction of its demand. A fractional assignment uses nonnegative real counts of configurations. The sum of fractions of an item is at most one and each resource consumption is at most its supply. An integral item assignment sends each accepted item in full to one resource. The configuration counts may still be fractional.

\begin{lemma}[One list for all repetitions]\label{rateslemma}
Fix ${\err}$, a finite set of rational item dimensions $a_i\le u$, a rational reference width $W_*>0$ and $S=(1+{\err})W_*$. A list for width $S$ can be computed in $F({\err})L^{O(1)}$ bit operations, including the reference width in the input size. The numbers of configurations and resources are at most a computable $C_{\err}$ independent of the width, the item list and the multiplicities. One and the same list satisfies both properties below.
\begin{enumerate}
\item Every finite pattern of the given items, allowing repetitions, packed in width $W_*$ and time $T_*>0$ admits a fractional assignment of time at most $(1+5{\err})T_*$ with missing area at most $20{\err} W_*T_*$.
\item An integral item assignment with fractional configuration counts of time $T_*$ can be realized in width $S$ and time at most $T_*+C_{\err} S$, apart from items of area at most
\[
                   5{\err} S T_*+C_{\err}(S^2+u S).
\]
For rational counts and an explicit item list the construction takes $F({\err})$ times a fixed polynomial in their total bit size and the input size.
\end{enumerate}
Every eligible item has area at most $uS$. Even a fractional assignment of time $T_*$ accepts area at most $3S T_*$. We may enlarge $C_{\err}$ throughout.
\end{lemma}
\begin{proof}
\textbf{Constructing the list.}
Normalize both dimensions by $S$. Use the construction of Appendix~\ref{app} with internal precision $\eta\le {\err}/1000$, taking the reciprocal of the next integer if necessary. Precompute all branches with lower bounds $p_{\min}>0$ on their thick cutoffs and $d_{\min}>0$ on their lane cutoffs. Round every dimension at least $\min(p_{\min},d_{\min})/2$ upwards on a geometric grid of ratio $1+{\err}/2$ starting there. Leave smaller dimensions unchanged. Ignore items whose rounded short side exceeds one. Any pattern packable in $W_*$ remains packable after rounding in normalized width one and time $(1+{\err})T_*/S$, by uniform dilation and concentric containment. Its rounded physical area increases by at most $2{\err}W_*T_*$ since $(1+{\err}/2)^2\le1+2{\err}$. The number of grid levels needed for a very long item can depend on its bit length, but its rounded length is only a numerical demand.

Use all branches together with disjoint resources for different branches. Thick labels can now be the exact rounded pairs, since both dimensions lie in a fixed bounded range of the geometric grid. Long lane widths are exact rounded widths for the same reason. Use no group shifts. This only changes the precomputed bound on the pattern count in \eqref{largeN}. More explicitly, choose the accuracy, local data for each $M$, then a bound for the thick labels by counting grid levels between $p$ and $2M$ and for wide lane widths between $d$ and $2$. These counts are independent of the starting point of the geometric grid. Use those bounds to choose $N$ in \eqref{largeN} and finish all the branches before fixing the common starting point. Thin labels are unchanged. Test actual dimensions at thick positions. Use their exact area in $V_c$.

Use the capacities of Section~\ref{lpsec} of the appendix and time $U$ per copy in its units. Add a resource for tiny items in each branch, with area supply $(U-V_c)_+$ per configuration. Eligibility and consumption always use the rounded item. Rescale times by $S$ and areas by $S^2$. The full nominal area dominates all non-tiny demands in area units, and $V_c\le2U$. This gives the stated total area bound. The inscribed disk or the eligibility tests give $b_i\le S$ for every accepted item.

\para{Comparing with a repeated pattern}
Fix the pattern once. Let $D'$ be its largest normalized rounded dimension and put $H_m=m(1+{\err})T_*/S$. Stack $m$ identical copies of the dilated pattern. In the proof of Lemma~\ref{witness} replace the optimum by this particular packing. Every cut and gap argument there uses a feasible packing, its height bound and the area bound. The two rank shifts are unnecessary because we kept exact rounded thick dimensions and lane widths. Use the slab argument even when $D'$ is small, retaining its absolute end terms before converting them to multiples of the maximum length. In particular there are at most two end slabs, at most $2\mathcal P$ extra threshold marks, and the long-item ends are already charged by \eqref{largeN}.

Let $m_c$ be the resulting counts and $A_0,A_{\rm tiny}$ the normalized non-tiny and tiny areas, with the size-gap rejections counted in $A_0$. With $R_{\err}=O_{\err}(1+D')$ independent of $m$, equations \eqref{heightw}--\eqref{wastew} give
\begin{align*}
 \sum_c m_c U &\le(1+4\eta)H_m+R_{\err},\\
 A_0-P_{\rm in}&\le25\eta H_m+R_{\err},\qquad
 \sum_c m_c V_c\le A_0+10\eta H_m+R_{\err} .
\end{align*}
The slabs cover the height, hence $\sum_c m_c U\ge A_0+A_{\rm tiny}$. The extra resource supplies at least
\[
 \sum_c m_c(U-V_c)_+\ge\sum_c m_c(U-V_c)
     \ge A_{\rm tiny}-10\eta H_m-R_{\err} .
\]
Thus at most $35\eta H_m+2R_{\err}$ area in all is missed.

For each occurrence in the fixed original pattern average its $m$ assignments. Divide the configuration counts by $m$ as well, extending by zeros to all branches. This gives a fractional assignment for one pattern. The fraction coordinates are bounded by one and every configuration costs positive time. Hence the averaged vectors are bounded in a fixed finite dimension and have a convergent subsequence. Its limit satisfies all capacity inequalities because they are closed. In physical units the time and missed area in this limit are bounded by
\[
 (1+4\eta)(1+{\err})T_*\le(1+5{\err})T_*,
 \qquad 35\eta(1+{\err})^2 W_* T_*\le20{\err} W_*T_* .
\]
A missed original fraction costs at most its rounded area. This limit serves only as a witness to the first assertion.

\para{Realizing an integral assignment}
Inside each branch round every positive count up and group equal configurations consecutively. In normalized units the resulting total time $T'$ satisfies $T'\le T_*/S+C_{\err}$ because the sum of the costs of one copy of each configuration is bounded. Apply the reconstruction in Appendix~\ref{lpsec} separately within each branch. The thin and reserve losses in \eqref{recovery}, retaining the absolute lane ends, sum to at most $2\eta T'+C_{\err}(1+D')$, now taking $D'$ for the assigned list and zero for the empty list. Each copy has at least $(U-V_c)_+$ free area for tiny items. Rounding up counts only increases their supply. Applying Lemma~\ref{grid} loses at most $\eta$ per copy, at most $\eta T'$ altogether since $U\ge1$. There is no factor equal to the number of branches on the term proportional to time, since $T'$ is the sum of their times. In particular,
\[
 S^2\big(3\eta T'+C_{\err}(1+D')\big)
 \le 5{\err}ST_*+C'_{\err}(S^2+uS),
\]
using $D'\le(1+{\err})u/S$. Replace rounded items by the original smaller ones. Counting the finite lists and using the binary block implementation of Appendix~\ref{lpsec} proves the bit bound. Neither the repeated pattern nor the limit is needed by this algorithm.
\end{proof}

\subsection{The assignment LP and its dual}
For each receiving box $j$ of a returned root solution use its width $S_j=(1+{\err})W_j$ from \eqref{receive}, where $W_j$ is its reference width. Give it a budget $t_0=(1-2{\err}){\wcol}$. Use its finite configuration list, with time cost $T_{jc}$ and resource supplies $h_{jcr}$. The indices $i,j,r$ in the following LP run only over eligible assignments, of demands $u_{ijr}$. The objective is to maximize the placed original area.
\begin{align*}
 \max\quad &\sum_{i,j,r} A_i y_{ijr}\\
 \sum_{j,r} y_{ijr}&\le1 &&(i),\\
 \sum_i u_{ijr}y_{ijr}&\le\sum_c h_{jcr}x_{jc} &&(j,r),\\
 \sum_c T_{jc} x_{jc}&\le t_0 &&(j),\qquad x,y\ge0 .
\end{align*}
The dual has nonnegative variables $Y_i,Q_{jr},{\pi}_j$ for these three kinds of rows. Its constraints and objective are
\[
 Y_i+u_{ijr}Q_{jr}\ge A_i,\qquad
 T_{jc} {\pi}_j\ge\sum_r h_{jcr}Q_{jr},\qquad
 \min\ \sum_i Y_i+t_0\sum_j {\pi}_j .
\]
The next step links this particular LP to the information about gaps proved in Section~\ref{space}. The variable $Y_i$ can be interpreted as the part of the area of item $i$ already paid for individually. The remaining positive part has to be paid for by a resource.

Let $p_i=(A_i-Y_i)_+$. Define $P(z)$ as the supremum of total price divided by $h t$ over all packings with repetitions in physical width $hz$ and arbitrary time $t>0$. Include the empty packing. Side by side placement gives superadditivity, since for two finite patterns one can repeat them to fill a common long time with unused end lengths less than the two individual times. Taking limits gives the claim for the suprema. Also $P$ is nondecreasing and $0\le P(z)\le z$ by area. For any receiving box the first assertion of Lemma~\ref{rateslemma} and the dual constraints imply
\begin{equation}\label{rent}
 hP(W_j/h)\le (1+5{\err}){\pi}_j+20{\err}W_j.
\end{equation}
To check this, fix a pattern of duration $t$ in width $W_j$, treating each repeated occurrence as a separate index $i$. Use the assignment guaranteed by Section~\ref{rates}, writing $\widehat y_{ir}$ for these fractions and $\widehat x_c$ for its configuration amounts. Since $p_i\le u_{ijr}Q_{jr}$ on every eligible pair, we obtain
\begin{align*}
 \sum_{i,r}p_i\widehat y_{ir}
 &\le\sum_r Q_{jr}\sum_i u_{ijr}\widehat y_{ir}\\
 &\le\sum_c \widehat x_c \sum_r h_{jcr}Q_{jr}
 \le {\pi}_j\sum_c T_{jc}\widehat x_c
 \le (1+5{\err})t{\pi}_j .
\end{align*}
The second inequality uses the capacity bound. The third uses the dual constraint for a configuration. The missing price is at most the missing area $20{\err}W_jt$ because $p_i\le A_i$. Add this error, divide by $t$ and take the supremum. This proves \eqref{rent} without computing $P$.

Take the root solution promised by Section~\ref{simpledp}. In the original small packing, the boundary strips and the discarded upper gaps lose at most $(2\sqrt2 u/{\wcol}+\xi)h$. The oriented enclosures give
\[
 \sum_i p_i\le (2\sqrt2 u/{\wcol}+\xi)h+
    (1+{\err})h{\wcol}\sum_{\mathcal A}P((1+{\err})v).
\]
Use Lemma~\ref{prices}, then discard the unusable gaps of $\mathcal B$ of total normalized area at most $\xi+{\err}$. For the remaining gaps use \eqref{mergew} and superadditivity on every combined position. The total lost level mass is at most $8{\err}$ beyond the gap deletions. Since $P(z)\le z$, losing these terms in the scaled sum costs at most $8{\err}{\wcol}(1+{\err})^4$. The returned root record has the same counts at every rounded auxiliary level. Thus, for $\xi\le {\err}$ and $u\le {\err}{\wcol}/10$,
\[
 \sum_i p_i\le 35{\err}h+(1+{\err})h{\wcol}\sum_j P(W_j/h).
\]
For \emph{every} output geometry $\sum_j {\wcol} S_j\le 2h$ by disjointness and the area of its auxiliary bands, since $(1+60{\err})(1+{\err})^6/K_a<2$. To substitute \eqref{rent}, first write $\sum_i A_i\le\sum_i Y_i+\sum_i p_i$. The coefficient of $\sum_j {\pi}_j$ after substitution is $(1+{\err})(1+5{\err}){\wcol}\le (1+12{\err})t_0$ since $t_0=(1-2{\err}){\wcol}$. The additional area error is $20{\err}(1+{\err}){\wcol}\sum_j W_j=20{\err}{\wcol}\sum_j S_j\le40{\err}h$. Rounding the sum of the error bounds up to $85{\err}h$ gives
\[
 \sum_i A_i\le\sum_i Y_i + (1+12{\err})t_0\sum_j {\pi}_j+85{\err}h .
\]
The optimum dual value is at most $\sum_i A_i\le h$ by taking $Y_i=A_i$. Linear programming duality now bounds the unassigned area by $97{\err}h$.

\subsection{Whole items and packing}
Here a basic solution alone might split many items in boxes of very different widths. Instead, for each resource $(j,r)$, sort its positive fractions in nonincreasing order of demand $u_{ijr}$. Cut this list into unit slots in units of \emph{fraction}, splitting a fraction at a boundary. The last slot may be short. Join items to their incident slots. The fractions give a bipartite fractional matching of weight equal to the LP objective, with edge weight $A_i$. A maximum weight integral matching has at least this weight by bipartite matching integrality. Delete the item, if any, in the first slot of each list. Each item matched to a later slot has demand at most the total fractional demand of the preceding full slot. Therefore all resource capacities are respected. This loses at most $C_{\err} u S_j$ area per box.

Use the second assertion of Lemma~\ref{rateslemma}. Make $h$ small enough for $C_{\err}\max_j S_j\le {\err}{\wcol}$, and make $u$ small enough for $C_{\err} u\le {\err}{\wcol}$, increasing $C_{\err}$ first to cover all the preceding local constants. With $C_{\err}$ enlarged to include both matching and reconstruction, the loss beyond the LP is at most
\[
  \sum_j S_j\bigl(5{\err} t_0+C_{\err} S_j+C_{\err} u\bigr)
   \le 7{\err}\sum_j {\wcol} S_j\le 14{\err}h.
\]
Together with $97{\err}h$ this is at most $111{\err}h$, within the reserved $150{\err}h$. The time per box is at most $(1-{\err}){\wcol}$, as required. All these conditions on $h$ use just $S_j\le3h$. They are imposed only after choosing ${\wcol}$ and all the fixed lists. Rotate the resulting packings into the rational boxes of \eqref{receive}.

\section{Height and uniform polynomial time}\label{endaf}
Choose the promised trial and the labels and counts guaranteed by the preceding analysis. No computation uses the optimum. The algorithm tries the rational parameter lists and the possible root records of the time tree. For each, the recovered geometric slots suffice for the count, matching and LP constructions. At the end directly check the wall and pair inequalities on the rational output. Keep the lowest feasible solution, including the direct stack and shelf solutions among the candidates.

For a successful flat trial, the initial area cutoff and size gap cost at most $3{\err}h$. The additional wide and small losses are bounded by $20{\err}h$ and $150{\err}h$ respectively. All set-aside items have long sides at most one. A single use of the shelf bound gives total height at most
\[
       (1+60{\err})h+346{\err}h+B\le(1+500{\err})H+B.
\]
The other branches in Section~\ref{scales} give the geometric guarantee
\begin{equation}\label{precut}
     (1+\eps)H+C(t) B,\qquad C(t)=1+1/q_{\err} .
\end{equation}
All constants can be increased to cover any finite set of initial parameter choices. Multiplying both coordinates by the old width restores the original units.

\para{From the table to a packing}
At the root the invariant of Section~\ref{simpledp} provides a legal collection of slots. Recovery of wide area depends only on the integer totals and the upper bound on the number of cuts in the prefix construction. The small-item LP uses only the counts of boxes at each width. Consequently keeping one reconstruction for a demand vector is sufficient even when another packing with those totals would give different lines. A packing that fails the final verification is never returned.

\para{Counting the states explicitly}
For $b_n=1+\log_2 P_n$ the logarithm of the number of values in one field is $O_{\err}(b_n^2)$, because $\log N=O_{\err}(b_n^2)$. The number of fields is also $O_{\err}(b_n^2)$. Multiplying the numbers of choices adds their logarithms, giving $O_{\err}(b_n^4)$ for the logarithm of the number of records. Pairwise joins double that logarithm. The tree itself has $O_{\err}(N)$ nodes. These observations give \eqref{lowcost}, with all constants in the exponent independent of the bit lengths of the input rationals.

\para{The time exponent}
For a constant $C_{\err}$, $C_{\err}(1+\log P_n)^4-\ln(2n)$ has a computable finite upper bound depending on ${\err}$ alone. For instance compare the fourth power with the exponential series in $\ln\ln(2n)$ beyond an effective threshold, then bound the remaining compact interval. Thus \eqref{lowcost} has the form $F(t)L^c$ for an absolute integer $c$. The exponent is also absolute in computing the finite menus, including the real feasibility tests of the appendix, and in the matching and rational linear programming. Parameter generation, integer bit lengths and loop overhead can be incorporated by increasing $F$ and $c$. Every parameter computation depending solely on $t$ is a terminating uniform computation, so its time is bounded by a computable function of $t$.

\para{The cutoff}
Simulate the complete construction, starting with parameter generation, for at most $L^{c+2}$ bit operations. On timeout return the horizontal stack of height at most $nB$. A timeout implies $L^2<F(t)$, hence $nB\le L B<\sqrt{F(t)}B$. With $F(t)\ge1$ a computable integer upper bound, take
\[
               g(t)=\max\{C(t),\lceil\sqrt{F(t)}\rceil\}.
\]
The cost of reading and converting the accuracy is charged separately. More generally a fixed integer $r\ge1$ and a budget $L^{c+r}$ give a fallback coefficient $\lceil F(t)^{1/r}\rceil$. Making $r$ depend on $t$ would lose the required absolute exponent. The simulation requires neither calculating $F(t)$ nor waiting for the construction of the menus to finish. A fixed polynomial overhead for the simulation is harmless. This proves Theorem~\ref{main}. The cutoff is the reason for distinguishing fully polynomial running time from a polynomial additive coefficient, as in the convention in~\cite{dks}.

\subsection{Where the errors enter}
The following bounds refer to the normalized square in the successful flat trial. Multiply each by $h$ to recover height and area in the unit-width strip.
\begin{center}
\small
\begin{tabular}{@{}p{.46\linewidth}p{.22\linewidth}p{.23\linewidth}@{}}
\toprule
Step & Height ceiling & Area put aside\\
\midrule
Size and area cutoffs & $1$ & $3{\err}$\\
Shear, labels and horizontal motion & $1+50{\err}$ & Included below\\
Time blocks and vertical separation & $1+50{\err}+2\eta T$ & Included below\\
Slot recovery and finite line grid & $1+60{\err}$ & $20{\err}$ for wide items in all steps after the initial cutoffs\\
Gap comparison and assignment & $1+60{\err}$ & $150{\err}$ for small items after the initial cutoffs\\
\midrule
Combined & $1+60{\err}$ & $173{\err}$\\
\bottomrule
\end{tabular}
\end{center}
An item represented only fractionally during the proof never enters the output as a fragment. The prefix and matching bounds compare the fractional area with the area of whole items placed. Hence one top list of area $173{\err}h$ suffices. Using separate shelves for a large number of labels would introduce multiple additive costs. In numbers, $3+20+150=173$, and $60+2\cdot173=406$. Since $h\le(1+{\err})H$ and ${\err}\le10^{-5}$, the factor is at most $(1+406{\err})(1+{\err})\le 1+500{\err}$.

\para{Example of whole-item recovery}
For the prefix rule of Section~\ref{whole} take three positions. Their length limits are $1,0.8,0.6$. Measure thickness in units of $p/3$ and let the positions have capacities $6,6,3$ in these units. Every item has thickness at most three units. The right endpoints of the concatenated capacities are $6,12,15$. The computation for eight items is
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Item $i$ & 1&2&3&4&5&6&7&8\\
\midrule
Length $a_i$ &1&0.9&0.8&0.8&0.8&0.7&0.6&0.6\\
Thickness $b_i$ &3&2&2&3&1&2&2&1\\
Eligible capacity $U_i$ &6&6&12&12&12&12&15&15\\
Thickness served $Y_i-Y_{i-1}$ &3&2&2&3&1&1&2&1\\
Prefix $Y_i$ &3&5&7&10&11&12&14&15\\
\bottomrule
\end{tabular}
\end{center}
Item 3 is assigned $(5,7]$, so it uses parts of two positions. Item 6 is assigned $(11,12]$, only half its thickness. Set both aside. Their charges go to the distinct endpoints $6$ and $12$. The last item uses $(14,15]$ and fits in full. Ending at a position boundary on its own does not cause a rejection. The other six items stay at their indicated positions.

In the search one could recover different individual positions with the same aggregate capacities. In that case the prefix row would be identical. The locations of the cuts and the identities of the rejected items could change. The bound on their lost area uses the number of positions, which is why this number is included in the search records.

\para{How to use the cutoff without knowing the parameters}
One may run the time-limited construction successively for the integer precisions $1,2,\ldots,t$, retaining the lowest verified packing. This still has polynomial cost. A guarantee from any completed earlier run remains available even when the last run stops at its time limit. In particular an instance is never forced to take a worse solution when the requested accuracy is increased.

\para{Which parts control the running time}
The number of reduced slots alone would not justify enumerating their complete placement lists. The count $N_*$ can exceed any fixed power of $\log n$. The tree uses $O_{\err}(1+\log N_*)$ entries and pays an exponential in a polynomial in $\log N_*$. That distinction is what permits the bound \eqref{lowcost}. In contrast, the bounded real tests of the appendix may have very large dimension, but that dimension is independent of the number and encoding lengths of the input items.

\clearpage
\section{Long sides exceeding the width}\label{overwidth}
This section is optional for Theorem~\ref{main}. It uses the geometry proved above and, only for arbitrarily large length-to-width ratios, an additional argument given in Appendix~\ref{extension}. We now allow any long sides, assuming only $B\le W$. If this last condition fails, an inscribed disk proves infeasibility. Define
\[
 Z=\sqrt{\max\{0,D^2-W^2\}} .
\]
The long edge of length $D$ gives $Z\le H$ by its projections. Thus $Z$ is a lower bound before any other rectangles are considered.

We first prove the upper bound. Normalize $W=1$ again. Set $\eps=1/t$ and retain ${\err}=\eps/10^5$. We need an estimate which is uniform as $D$ tends to one from above. The $Z$ term will be used only once.

\subsection{One common tilt for a discarded list}
\begin{lemma}\label{tiltdiscard}
Suppose $D>1$. Every sublist of area $V$ can be placed in polynomial bit time in height at most
\begin{equation}\label{uppertilt}
                    Z+10 V+10 B .
\end{equation}
\end{lemma}
\begin{proof}
If $B\ge1/8$, the shelf estimate in the appendix gives $2V+D$, sufficient since $D-Z\le1$. Suppose henceforth that $B<1/8$.

\para{Lengths up to two}
For $1<D\le2$ use height at most $2V_0+B$ on the part of area $V_0$ with long side at most one. For the other items let $z_b$ be the sum of their short sides. Then $z_b\le V-V_0$. Use the construction in \eqref{tilt} with $\ell=D$, $q=B$, $z=z_b$.

To choose its angle, write $(c,r)$ for a unit vector in the first quadrant. The equation $Dc+Br=1$ has a solution
\[
 r_* = \frac{B+D\sqrt{D^2-1+B^2}}{D^2+B^2},
 \qquad c_*=(1-Br_*)/D .
\]
It satisfies $c_*\ge(1-B)/D$ and
\[
                  Dr_*\le B/D+\sqrt{Z^2+B^2}\le Z+2B.
\]
Choose a rational unit vector at a slightly larger angle, at Euclidean distance less than $B/(2D)$ from this vector. Then $Dc+Br\le1$, since the root is on the decreasing side of the projected width. Also $c\ge1/(2D)$ and $Dr\le Z+3B$. For an explicit construction bisect $u$ in $[0,1]$ in the rational parametrization $((1-u^2)/(1+u^2),2u/(1+u^2))$. At zero the width exceeds one, and at one it is less than one. Keep the feasible endpoint of an interval shorter than $B/(8D)$. The speed of this parametrization is at most two. This yields the required precision with polynomially many bits. The stack takes height at most $Z+3B+2D z_b$, proving the stronger bound $Z+4V+4B$ in this case.

\para{Lengths above two}
For $D>2$ the factor $D$ multiplying a sum of thicknesses could be expensive for items much shorter than $D$. First use a box of height $D/2$ for all lengths at most $D/2$. Apply the shelf argument transposed with the lengths along its height. Lengths above $D/4$ get their own columns and the others use next fit in nonincreasing order of short side. This uses a rational width
\[
                  w\le 4V/D+B .
\]
If $w\ge1/2$ then $V\ge3D/32>3/16$, so the ordinary bound $2V+D$ meets \eqref{uppertilt} for the whole sublist.

Otherwise use the remaining width $1-w$ for the items longer than $D/2$. Choose a rational direction with positive sine $r$ and cosine
\[
          (1-w-2B)/D\le c\le (1-w-B)/D .
\]
Bisection as before suffices. Then $Dc+Br\le1-w$ and $1/c\le4D$. Also
\[
        Dr-Z=\frac{1-(Dc)^2}{Dr+Z}\le w+2B,
\]
since $Dr\ge Z>1$. Their total thickness is at most $2V/D$. The tilted stack has height at most $Z+w+2B+8V\le Z+10V+3B$. It stands beside the first box and $D/2\le Z$. This proves \eqref{uppertilt} in all cases.
\end{proof}

\subsection{Three height ranges for bounded lengths}
For $1<D\le M=4/\eps$ the following construction has running time $F_+(t)L^{c_+}$ for a computable $F_+$ and an absolute $c_+$. Take $h_0<1/2$ and $q_{\err}$ as in Section~\ref{scales}, decreasing them for the constant changes below.
\begin{enumerate}
\item If $H\ge H_0=\max(1,MG(1/{\err})/{\err})$, Lemma~\ref{ordinary} gives height at most $(1+2{\err})H$.
\item Suppose $h_0/2\le H\le H_0$. In the proof of Proposition~\ref{shortbox} use the height trials starting at $\eta$ as in Section~\ref{scales}, with $\eta\le\min(h_0/4,{\err})$. The length bound used there holds by the diagonal of the box. Before the final shelf step we have height $(1+\eta)^3H$ and remaining area at most $2\eta H+4\eta^2/10\le3\eta H$. Lemma~\ref{tiltdiscard} gives total height at most $(1+40{\err})H+Z+10 B$.
\item Suppose $H<h_0/2$. Try geometric heights from $B$ through $nD$ rather than $nB$. This takes $O_{\err}(L+1)$ trials. Keep the flat trials with $h\le h_0$ and $D^2\le1+h^2$. There is one with $H\le h\le(1+{\err})H$. In particular $D<2$. If $B/h>q_{\err}$, use Lemma~\ref{tiltdiscard} on the full input to obtain height at most $Z+(10/q_{\err}+10)B$. Otherwise use the flat construction with the changes detailed below.
\end{enumerate}

\para{Checking the flat construction when a length can exceed one}
The gap rule begins at $s=1$, so every item longer than one is wide. Horizontal projections in the witness are still at most one. A remaining normalized thickness is at least ${\err}/n$, since the area cutoff is $2{\err}/n$ and lengths are at most two. Total wide thickness remains at most $1/s$. The full-band and slope estimates of Section~\ref{space} use only the lower bound $s$ on length and the trial height. In \eqref{fastlength} the expansion and its slack hold uniformly on $s\le\ell\le a\le2$. The upper comparison is with the actual old core, so no projection is forced past a wall. The move to an earlier length group always uses a length at most that of its predecessor. The time and placement arguments use bounds on these projections and on their slopes. None requires $a\le1$.

A unit of lost wide thickness now costs at most two units of normalized area. The prefix rounding loss per position with capacity in units of $p$ is at most $2p$. Thus the $20{\err}$ area bound becomes at most $40{\err}$. All small items still have length at most $u$, and the $150{\err}$ estimate is unchanged. The final discarded list has area at most $193{\err}h$. Apply \eqref{uppertilt} once. Here $193=3+40+150$ and $60+10\cdot193=1990$. Since $(1+1990{\err})(1+{\err})\le1+2100{\err}$, this gives
\[
           (1+60{\err})h+1930{\err}h+Z+10 B\le (1+2100{\err})H+Z+10 B .
\]
This proves the upper bound before the time cutoff whenever $D\le4/\eps$. In particular a length tending to one from above does not require the parameters to depend on $D-1$.

\subsection{Arbitrary lengths and the cutoff}
For $D>4/\eps$ use Theorem~\ref{one} of Appendix~\ref{extension} at precision $\eps/4$. Here $H\ge Z>1$ and
\[
                   D-Z=1/(D+Z)\le \eps/4 .
\]
The resulting height is at most $(1+\eps/2)H+Z$. This is the only use of that appendix for the upper bound.

For the cutoff, increase $F_+$ and $c_+$ so that all branches including Theorem~\ref{main} before its own cutoff take at most $F_+(t)L^{c_+}$ bit operations. As in Section~\ref{endaf}, stop after $L^{c_++2}$ steps. In case of timeout let $K=1+\lceil F_+(t)\rceil$, so $n\le L\le K$. The algorithm need not calculate $K$.
\begin{itemize}
\item For $D\le1$ stack horizontally. For $1<D\le4/\eps$ use Lemma~\ref{tiltdiscard} on the full input, where $V\le nDB$. The height is at most $Z+(40 K/\eps+10)B$.
\item For $D>4/\eps$ and $\sum b_i\le1$ place the items upright side by side, in height $D\le Z+\eps H/4$. Otherwise $B>1/n$. An upright stack of height at most $nD$ now costs at most $K^2 2^{2K}B$, since the normalized length $D$ is a ratio of two positive input rationals of total bit length at most $L$.
\end{itemize}
Use the maximum of these coefficients and the geometric coefficients, enlarging it by one if needed. This is a computable $g_+(t)$ and all fallback packings are rational and polynomial to construct. This proves Theorem~\ref{overwidththm}.

\clearpage
\section{Conclusions and open questions}\label{conclusion}
The scale $B$ measures the cost of the final shelf when every long side fits horizontally. The proof keeps this cost small by bringing the errors from the different geometric constructions into one list. Inside a flat box the main issue is preserving feasibility at exact width while reducing the number of placements. The comparison of gap prices handles changes of free space. Coupling the layers at adjacent overlaps allows a common vertical order. The entropy estimate makes that order searchable with an absolute polynomial degree.

If $D>W$, projecting the longest edge singles out a second scale $Z$. The construction pays $Z$ once for the discarded items in the bounded-length regime. The sharp uniform lower bound on the coefficient of $Z$ is given in Theorem 1 of~\cite{comp}.

\para{Possible uses}
The gap comparison applies when the value obtainable at a width is nondecreasing, superadditive under juxtaposition and bounded by area. An application would also need a finite assignment model and a way to control losses on rounding. The combination lemma applies to affine bands with a fixed positive minimum span in normalized coordinates. To use it for other shapes one would need a replacement for the end-clearance argument, so that a band can again be filled with intact objects.

\para{Questions left by the proof}
\begin{enumerate}
\item Can the coefficient $g(t)$ for $D\le W$ be reduced to a polynomial in $t$, retaining fully polynomial bit complexity? This requires controlling the height loss on inputs for which the parameter-dependent search cannot be completed quickly.
\item For a fixed ratio $D/W>1$ can the coefficient of $Z$ be decreased below one?
\item Can a choice of directions based on the input dimensions avoid the entropy argument? The fixed-list obstruction in Corollary 3 of~\cite{comp} leaves open adaptive choices.
\item Can the dependence on accuracy in the bounded-box construction be reduced to a fixed number of exponentiations? In particular, can the choice of several size gaps avoid the repeated dependence on earlier configuration counts?
\end{enumerate}

\clearpage

\appendix
\section{The configuration construction used in the proof}\label{app}
\runningtitle{Arbitrary rotations \enspace$\cdot$\enspace Configuration proofs}
The purpose of Appendices~\ref{app}--\ref{bounded} is to make the geometric subroutines independent of any previous approximation scheme. First we describe a bounded box after slight vertical expansion. We then divide a taller packing into slabs and obtain finitely many ways to represent one slab. Finally we solve a rational assignment problem over repetitions and recover whole rectangles. The main proof uses this construction both for large heights and for filling the gaps between wide items.

\para{Notation in the appendices}

All variables in this appendix are local. We allow arbitrary lengths here, since after normalizing a receiving box the former small items can be extremely long. As before, width is one, $H$ is the optimum height, $A$ the total area and $D$ the maximum long side. We write $\slab$ for the height of a slab and $\lph$ for the total LP height in Appendix~\ref{lpsec}. Throughout, $B$ denotes the largest short side and $Z$ the vertical lower bound given by the longest side. The approximation parameter for this appendix is $\eps$.
\begin{lemma}\label{ordinary}
For a computable function $G$, there is an algorithm of height $(1+\eps)H+G(1/\eps)D$ and bit cost $F(1/\eps)L^{O(1)}$ for a computable $F$. It returns rational placements.
\end{lemma}
The main theorem uses this bound for $D\le1$, and Section~\ref{overwidth} uses it for $D$ bounded as a function of accuracy. Section~\ref{rates} also uses the configuration and recovery statements for arbitrary lengths, with absolute end losses retained.
\section{Two elementary packing estimates}
Place the short side horizontally unless specified otherwise. Next fit decreasing height (NFDH) sorts by decreasing height and fills one horizontal shelf before opening the next. If all widths are at most $w<U$ in a strip of width $U$, every closed shelf uses width at least $U-w$. Its items are at least as tall as the next shelf. Thus a list of total area $V$ and maximum height $d$ needs height at most
\begin{equation}\label{shelf}
 d+V/(U-w).
\end{equation}
In a finite box of height $h$, if the next shelf fails to fit, area at least $(U-w)(h-d)$ has been packed. This follows by the same sum including the height of the failed shelf. In the full strip, stack widths above $1/2$ individually and apply \eqref{shelf} to the rest. The total height is at most $2V+D$.

\begin{lemma}[Filling free area]\label{grid}
In a rectangle of width at most one and height at most $T$, suppose at most $k$ disjoint rectangular objects of arbitrary angles have been placed. Given $\xi>0$, there is an effective $t>0$ depending only on $k,T,\xi$ such that items with both sides at most $t$ can be inserted until they run out or all but $\xi$ of the free area is used.
\end{lemma}
\begin{proof}
Use a square mesh of side $d\le1$ and keep whole squares in the free space. Every missed free point is within $2d$ of a boundary edge. The $2d$-neighborhood of an edge of length $l$ has area at most $4dl+16d^2$. There are at most $4(k+1)$ edges of length at most $T+1$. Choose $d$ so the sum is below $\xi/2$. Apply \eqref{shelf} separately in each kept square. If items remain, each square has used at least $(d-t)^2$. Choose $t<d$ with $2t(T+1)/d<\xi/2$. These choices also bound the number of grid tests.
\end{proof}

\section{Stretching a thick rectangle}\label{thicksec}
Let $\D(x,y)=(x,\lambda y)$ with $\lambda>1$. Call $a,b,a^2+b^2$ the three keys of a rectangle of sides $a,b$. Directions are taken modulo reversal. In calculations we may reflect the picture to take $u=(c,s)=(\cos\theta,\sin\theta)$ and $v=(-s,c)$, with $\theta\in[0,\pi/2]$. Here $u$ is the direction of side $a$. A rectangle is centrally symmetric, so reflecting the calculation back gives a legal rotation.

\begin{lemma}[One key per position]\label{fat}
Fix $0<p\le M$. For all sufficiently small $\lambda-1>0$ there is a uniform $\delta>0$ with the following property. For each rectangle $R$ with sides in $[p,M]$ in any orientation, one can select a key. Any replacement with both sides within $\delta$ of the old ones and the selected key no larger fits concentrically in $\D R$ after a suitable rotation.

The placements have two additional properties.
\begin{enumerate}[label=\textnormal{(\alph*)}]
\item Near an axis, name the more horizontal side $a$ for this statement. The key is $a$. There is uniform positive slack at the two constraints normal to the old $v$ in inverse coordinates.
\item On a closed range bounded away from the axes, the fitted rectangles have uniform positive distance from the old stretched boundary outside any fixed neighborhoods of its four vertices. In this statement one may further decrease $\delta$.
\end{enumerate}
All constants for rational input bounds may be chosen effectively.
\end{lemma}
\begin{proof}
Test containment by applying $\D^{-1}$ to the proposed new rectangle. Along $u$ and $v$ the two full projection lengths must be at most $a,b$.

\para{Near the horizontal axis}
Use the new direction $\D v/|\D v|$ for the more vertical side and its perpendicular for the other. Put $K=|\D v|=\sqrt{s^2+\lambda^2 c^2}$. The projection lengths of sides $a',b'$ after pulling back are
\[
 a'K/\lambda,\qquad
 \frac{b'+a'(\lambda^2-1)sc/\lambda}{K}.
\]
The first is at most $a$ if $a'\le a$. For unchanged dimensions the derivative at $\lambda=1$ of the second is $2asc-bc^2$, at most $-p/2$ for all sufficiently small $s$. Thus there is strict slack in the second constraint, uniform for fixed small positive $\lambda-1$. Exchanging the sides covers the other axis.

\para{Near a horizontal diagonal}
The condition is $as=bc$. Align the diagonal $a'u'-b'v'$ with $\D(au-bv)$ by an orientation-preserving rotation of the new frame. Its length is at most $|au-bv|$ by the diagonal key. Its two endpoints therefore lie on the stretched diagonal. For unchanged dimensions at $as=bc$, the rotation is zero. Pulling the other diagonal $au+bv$ back reduces its two old components by
\[
 (1-\lambda^{-1})(as+bc)s,\qquad
 (1-\lambda^{-1})(as+bc)c.
\]
Both reductions have strictly positive derivatives at one, uniformly on this compact critical set. The rotation rule is smooth near the set. Hence on a fixed neighborhood and for every sufficiently small positive stretch both other endpoints lie strictly inside, first for unchanged dimensions and then for sufficiently close replacements. Only the two old diagonal vertices can be boundary contacts.

\para{The remaining angles}
For unchanged dimensions rotate the frame by $\omega(\lambda-1)$. Differentiating the inverse projections from the right at one gives
\[
 -as^2+b|sc+\omega|,\qquad -bc^2+a|sc-\omega|.
\]
To make both negative choose $\omega$ in the intersection of the open intervals centered at $-sc$ and $sc$ with radii $as^2/b$ and $bc^2/a$. The radii are positive, and their sum exceeds $2sc$ since
\[
 as^2/b+bc^2/a-2sc=(as-bc)^2/(ab)>0.
\]
For each parameter point the same choice works on a neighborhood, with strict first-order margins. A finite subcover of the compact remainder gives a common small stretch range. For a fixed stretch in this range, strict inclusion persists for small changes of both sides. Either side key will do.

Take closed smaller patches covering the parameter domain inside the neighborhoods just used. Off the axes the first case also has strict first inequality since $K<\lambda$. In the second case the two strictly interior vertices exclude contact on open edges. Compactness on each closed patch proves (b). The rotation formulas here can be made algebraic by using an angle with tangent $\omega(\lambda-1)$ in the last case, which has the same derivative. Alternatively all the required uniform inclusion and separation inequalities are first-order real conditions. Testing successively smaller rational bounds by quantifier elimination finds valid constants. The argument works with any required upper bound on the stretch.
\end{proof}

\para{A contact to keep track of}
If a diagonal is horizontal, increasing its length can push the left and right vertices out of the stretched image even though both other vertices have slack. This explains the third ordering in the grouping algorithm. No global rounding up of both side lengths is used.

\begin{center}
\begin{tikzpicture}[scale=.84]
\filldraw[sea,fill=sea!10] (0,0)--(2.56,2.4)--(4,0)--(1.44,-2.4)--cycle;
\draw[ink,very thick] (0,0)--(2.56,1.92)--(4,0)--(1.44,-1.92)--cycle;
\draw[rust,thick,dashed] (0,0)--(4,0);
\foreach \x in {0,4}{\fill[rust] (\x,0) circle(2.1pt);}
\node[anchor=east] at (-.04,0) {$A$};
\node[anchor=west] at (4.04,0) {$B$};
\draw[sea,-{Stealth}] (5.45,1.42)--(2.59,2.39);
\node[anchor=west,sea] at (5.5,1.4) {Stretched image};
\draw[ink,-{Stealth}] (5.45,.42)--(2.56,1.90);
\node[anchor=west,ink] at (5.5,.4) {Fitted rectangle};
\draw[rust,-{Stealth}] (5.45,-.66)--(3.06,0);
\node[anchor=west,rust] at (5.5,-.7) {Fixed diagonal};
\end{tikzpicture}
\end{center}
\noindent In this example the two sides are $3.2$ and $2.4$. The horizontal diagonal $AB$ has length four and is unchanged by stretching. The other two corners move vertically outward. The old rectangle fits again with clearance everywhere except at $A$ and $B$.

\subsection{From algebraic to rational placements}\label{convert}
The local positions just constructed may use algebraic data. Rounding them directly can violate a tight horizontal contact. We first prove a conversion that also works for an already assembled packing of many rectangles.

\para{The real-algebraic tools}
We use quantifier elimination, sampling and sign determination for polynomial inequalities over the reals~\cite[Chapters 10--14]{bpr}\cite{ren}. The format bounds the numbers of variables and polynomials, their degrees and the logical structure. For format bounded by $k$ and coefficient bit length $L_0$, the following operations have bit cost $f(k)(1+L_0)^c$ for an absolute $c$ and an effective $f$.
\begin{itemize}
\item Decide a first-order sentence. For a nonempty semialgebraic set one can compute a sample with real algebraic coordinates. Degrees are bounded by a function of $k$ and description lengths by a function of $k$ times a fixed polynomial in $1+L_0$.
\item Eliminate to a single real variable and isolate the relevant roots. In particular a positive algebraic value with the preceding bounds has a positive rational lower bound of comparable bit length. After clearing denominators and removing powers of the variable, apply the usual upper root bound to the reversed polynomial and take reciprocals.
\end{itemize}
A bounded list of algebraic coefficients can be specified by their polynomials and isolating intervals using additional real variables. This keeps the format bounded when the degrees are bounded. The dependence on the format may be large. For example, in cylindrical algebraic decomposition the dimensions, degrees, and numbers of projection polynomials determine the sizes of the determinant calculations. They are bounded before accounting for coefficient bit lengths. The latter grow by a format-dependent factor, and univariate isolation and arithmetic have an absolute polynomial degree in those bit lengths. For the conversion below a test involves at most two rectangles at once.

\para{Conversion with given coordinates}
Suppose $n$ rational rectangles are packed in a rational box of height $Y>0$. Each center and unit direction is specified by algebraic numbers of degree at most $k$ and description length at most $L'$. Fix a rational $\eta>0$. We prove that height $(1+\eta)Y$ at exactly the old width suffices for rational output. Throughout the argument put
\[
  L_0=1+L+L'+\operatorname{bits}(\eta),
\]
where $L$ here includes the rational box dimensions. The number of bit operations will be at most $f(k)\operatorname{poly}(n,L_0)$.

\para{Step 1. Stretch and fit}
Apply $(x,y)\mapsto(x,\lambda y)$ to the old packing for a common $1<\lambda<1+\eta$, then center the stretched box vertically in the final box. The stretched images serve as regions for placing unchanged rectangles. Work in each reflected local frame from Lemma~\ref{fat}.

An axis-parallel item stays concentric and keeps its orientation. Its only possible contacts with its old stretched boundary lie strictly inside the two vertical edges of that boundary. For a tilted item with $as=bc$ keep the same orientation as well. The horizontal diagonal has its original endpoints and the other two vertices are strictly interior for sufficiently small stretch, by the calculation in Lemma~\ref{fat}.

For all other tilted items put $U_1=as^2/b$, $U_2=bc^2/a$ and
\[
 \omega=sc\,\frac{U_1-U_2}{U_1+U_2}.
\]
Here $U_1+U_2>2sc$. Hence $|sc+\omega|=2sc\,U_1/(U_1+U_2)<U_1$ and $|sc-\omega|<U_2$. Rotating by the angle with tangent $\omega(\lambda-1)$ near zero makes both derivatives in Lemma~\ref{fat} negative. For all sufficiently small positive $\lambda-1$ these items lie strictly inside their stretched images. All formulas are algebraic, using a positive cosine for the small rotation.

For each rectangle find a rational $\tau_i>0$ for which its stated containment and contact properties hold on $1<\lambda<1+\tau_i$. Eliminate to the stretch variable and use the first sign interval to the right of one. This uses a fixed number of coordinates per test. Take $\lambda=1+\min\{\eta,\tau_1,\ldots,\tau_n\}/2$. Taking a minimum of the rational bounds preserves the description-length estimate.

\para{Step 2. Identify every possible contact}
The stretched images have disjoint interiors. If two fitted items touch, the contact must lie on both old image boundaries. At a horizontal diagonal endpoint a sufficiently short horizontal segment going inward lies inside the stretched image. At a fitted axis-parallel corner this also holds for the old image, because the point is internal to its vertical edge. If the two inward directions were the same, the old interiors would overlap on such a segment. Thus the directions are opposite. The contact is at a horizontal extremum of each fitted rectangle, so a vertical line separates them. Wall contacts have the same extremum property. The extra space above and below gives positive vertical clearance.

\para{Step 3. Open tilted contacts}
Find a positive rational lower bound $\mu$ on all positive distances between disjoint fitted rectangles and on all positive wall, floor and ceiling clearances. Compute one bound per pair or item and take their minimum together with one. Each distance can be tested using points in the two rectangles and squared Euclidean distance, in bounded format. With $D=\max_i a_i$, choose a positive dyadic number
\[
       q<\min\left\{\frac{\mu}{8D},\ \min_i\frac{b_i}{4a_i}\right\}.
\]
Rotate each tilted item involved in contact at its center by $\phi=2\arctan q$. Its unit rotation has rational entries $(1-q^2)/(1+q^2)$ and $2q/(1+q^2)$. Its diagonal length is $d_i=\sqrt{a_i^2+b_i^2}$. The horizontal extrema remain on that diagonal, since $\phi< b_i/(2a_i)\le\arctan(b_i/a_i)$. Each extremum retreats by
\[
                 \frac{d_i}{2}(1-\cos\phi)=\frac{d_i q^2}{1+q^2}>0 .
\]
Every point moves by at most $d_i\sin(\phi/2)\le d_i q$. Consequently any previously positive pair separation loses at most $2\sqrt{2}Dq<\mu/2$, and the same bound suffices at the walls. Every previous contact involving a tilted item now has strict horizontal separation. The new clearance can be quadratic in $q$, so the old bound $\mu$ cannot be used for final rounding.

\para{Step 4. Round while preserving the weak inequalities}
Compute a fresh rational lower bound $\mu'>0$ on all strict separations and boundary clearances as in Step 3. Ignore the remaining contacts, which are horizontal orders between axis-parallel items or their vertical wall constraints. Confine every center coordinate to a rational interval of length below $\mu'/100$ containing its current value. For the horizontal coordinates of axis-parallel items keep the constraints
\[
            x_j-x_i\ge (w_i+w_j)/2,\qquad
            w_i/2\le x_i\le W-w_i/2
\]
for the corresponding orders and walls, where $w_i$ is horizontal size and $W$ the box width. They and the intervals form a feasible rational linear program, witnessed by the current coordinates. Its rational solution preserves all these contacts as weak separations. Keep the axis directions and choose the other center coordinates in their intervals.

For each tilted direction use the rational parametrization of the unit circle from Step 3 with a rational parameter approximating the target parameter in $[-1,1]$, reversing the long vector first if necessary. The speed is at most two, so parameter error below $\mu'/(200(1+D))$ suffices. Together with the center error each point moves less than $\mu'/10$. The strict separations survive, while the linear program has already protected the weak ones.

Every coordinate constructed before rounding uses a bounded number of algebraic operations on its local data and rational global parameters. The $O(n^2)$ distance tests each use only two such descriptions. The positive bounds, the dyadic choices and the rounding precisions thus have bit lengths bounded by $f(k)\operatorname{poly}(L_0)$. The final rational linear program has polynomial bit complexity in its description. This proves the claimed conversion without forming a number field for the entire packing.

\begin{lemma}[Rational output in a bounded box]\label{rational}
Given feasibility of a packing of $k$ rational rectangles in a rational box and rational $\eta>0$, one can construct a rational packing in the same width and $1+\eta$ times the height. The bit cost is $f(k)$ times a fixed polynomial in the coefficient bit length including $\eta$.
\end{lemma}
\begin{proof}
Use two center coordinates and a unit direction for each rectangle. Require containment of the four vertices. For each pair require separation of their projected intervals on a normal to a side of one of the two rectangles. This is equivalent to disjoint interiors by the separating-axis criterion. The finite choice of normals and of the orders on them gives a disjunction of polynomial inequalities, allowing equality. With $k$ rectangles this is a bounded-format system. Sample it once, then apply the conversion in Section~\ref{convert}. A prescribed axis-parallel orientation, if needed, can be imposed in the sampling and is preserved by the conversion.
\end{proof}

\section{A finite description inside a bounded box}\label{localsec}
Fix rational $M,T\ge1$, $0<s,p\le1$, an allowed stretch $\eta\in(0,1/10)$ and a local error $\rho\in(0,1)$. In this section $s$ denotes a length cutoff. The box has width $w\le1$ and height $T$. A \emph{thick} item has $p\le b\le a\le M$. A \emph{thin} item has $s\le a\le M$ and $0<b\le q$, where $q$ will be small. An item of thickness $b$ contributes $b$ units of demand for length $a$. At the description stage we may divide this demand, keeping length $a$ on every fraction.

A \emph{container} has a length limit $\ell$ and a thickness capacity $z$. It accepts any list with $a\le\ell$, $b\le q$ and $\sum b\le z$. We use two kinds.
\begin{itemize}
\item An ordinary rectangle of sides $\ell,z$ can be placed at any angle. Pack its items parallel, one after another across its thickness.
\item For $c^2+t^2=1$ and $c,t>0$, an axis-parallel box of dimensions
\begin{equation}\label{tilt}
 \ell c+qt \quad\text{by}\quad \ell t+z/c
\end{equation}
accepts the same list. With $B_j=\sum_{i<j}b_i$, start item $j$ at $(qt,B_j/c)$ with sides in directions $(c,t),(-t,c)$. Its orthogonal coordinate in direction $(-t,c)$ ranges from $-qt^2+B_j$ to $-qt^2+B_j+b_j$. These intervals have disjoint interiors. The extreme coordinates give exactly the stated containment bounds.
\end{itemize}

\begin{center}
\begin{tikzpicture}[scale=1.36]
\draw[ink] (0,0) rectangle (3.8736,2.245);
\foreach \i in {0,...,8}{
\filldraw[fill=sea!15,draw=sea,thin] (.0336,{.125*\i})--++(3.84,1.12)--++(-.0336,.1152)--++(-3.84,-1.12)--cycle;}
\draw[<->,rust] (0,-.17)--(3.8736,-.17) node[midway,below]{$\ell c+qt$};
\draw[<->,rust] (4.04,0)--(4.04,1.12) node[midway,right]{$\ell t$};
\draw[<->,ink] (4.04,1.12)--(4.04,2.245) node[midway,right]{$z/c$};
\end{tikzpicture}
\end{center}
\noindent Nine items of length $4$ and thickness $0.12$ at $(c,t)=(0.96,0.28)$ fit in width $3.8736$. The height $1.12+1.125$ includes the cost $1.12$ only once. The proof uses much smaller tilts.

\begin{lemma}[Local description]\label{local}
There exist effective $K,\delta>0$ and a finite rational menu of containers such that the following holds for all sufficiently small rational $q$. Given any packing of thick and thin items in the box, one can describe a packing in width $w$ and height $(1+\eta)T$ with
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item one position per thick item, with a key as in Lemma~\ref{fat}, valid simultaneously for arbitrary replacements within $\delta$ that do not increase that key,
\item at most $K$ containers and positions altogether, serving all but $\rho$ area of thin demand fractionally,
\item total container area at most the initial thin area plus $\rho$.
\end{enumerate}
The menu size and $K$ can be bounded before the final choice of $q$. Only the dimensions in \eqref{tilt} depend on that final choice. We may in particular require $KMq\le\rho$.
\end{lemma}

The proof occupies Sections~\ref{startlocal}--\ref{endlocal}. It is an existence argument for the finite descriptions. The algorithm will test descriptions directly. It never needs a drawing of an optimum.

\subsection{Stretch and angular separation}\label{startlocal}
Use a stretch $1<\lambda<1+\eta$ from Lemma~\ref{fat}. There are at most $T/p^2$ thick rectangles. Keep their entire stretched images as obstacles for the moment. The stretched images of thin items are parallelograms. Retain their original thickness weights $b$ for all accounting. Their total weight is at most $T/s$.

Choose a small error unit
\[
 {\epsilon_{\mathrm{loc}}}=\frac{\rho s}{10^4(M+1)(T+1)^2}.
\]
We will lose at most $100{\epsilon_{\mathrm{loc}}}(T+1)$ in thickness, and allow excess length of order ${\epsilon_{\mathrm{loc}}}$ per unit of thickness. These reserves leave room for final rounding.

For a thin item let $\sigma$ be the absolute vertical component of its original long unit vector. We use a gap
\[
 \sigma\ge \nu\quad\text{or}\quad \sigma\le \nu',\qquad 0<\nu'<\nu .
\]
To justify the order of choices, start at $\nu=1$. For this fixed $\nu$ do all the constructions below for the first class, then choose the band parameters for the second class and a sufficiently small $\nu'$. Repeat with $\nu'$ as the next upper endpoint. After more than $T/(s{\epsilon_{\mathrm{loc}}})$ disjoint open gaps some gap contains weight at most ${\epsilon_{\mathrm{loc}}}$. Delete this weight. Endpoints may be retained. Take the smallest permitted $q,\delta$ and the union of the finite menus over all choices. Thus $\nu'$ can be as small as needed after the first class has been processed.

\subsection{The lines of the first class}\label{lineclass}
Parameterize the stretched center segment upwards by $x=l(y)=u+vy$. We have $|v|\le1/\nu$ and $|u|\le1+2T/\nu$. Its $y$-span $Y$ and the horizontal chord length of the stretched object away from the short ends satisfy
\begin{equation}\label{chords}
 Y=\lambda a\sigma,\qquad
 Y\sqrt{1+v^2}=a\sqrt{1+(\lambda^2-1)\sigma^2}\ge a+S,\qquad
 \text{chord}=b/\sigma,
\end{equation}
where $S=s(\sqrt{1+(\lambda^2-1)\nu^2}-1)>0$. The chord formula follows by moving normally between long sides on an original horizontal line. A vertical stretch preserves that line's horizontal lengths. The chord is centered at $l(y)$ whenever $y$ is at least $\lambda b$ from the segment ends.

Trim $4{\Delta_{\mathrm{mesh}}}$ at each end of the $y$-span and round both resulting ends inward to a grid of mesh ${\Delta_{\mathrm{mesh}}}$. Here ${\Delta_{\mathrm{mesh}}}$ is chosen sufficiently small that
\[
 10{\Delta_{\mathrm{mesh}}}\sqrt{1+\nu^{-2}}< S/8,\qquad 10{\Delta_{\mathrm{mesh}}}/\nu<{\epsilon_{\mathrm{loc}}}/8,\qquad 20{\Delta_{\mathrm{mesh}}}<s\nu .
\]
Choose $q<{\Delta_{\mathrm{mesh}}}/4$. Denote the resulting closed interval by $I$. Throughout $I$ enlarged by $2{\Delta_{\mathrm{mesh}}}$ at both ends, full chords are available. Call $I$ the type. The number $m$ of possible types is bounded by $(2+\lceil 2T/{\Delta_{\mathrm{mesh}}}\rceil)^2$.

In the line parameter plane use distance $\|l-l'\|=\max(|u-u'|,|v-v'|)$. Restrict attention to $0\le y\le2T$. Choose $C>10$ large enough for both inequalities
\begin{align}
 |l(y)-l'(y)|&\le C\|l-l'\|,\label{up}\\
 |l(y)-l'(y)|&\ge \|l-l'\|/C
 \quad\text{if the two lines remain ordered in }[y-{\Delta_{\mathrm{mesh}}},y+{\Delta_{\mathrm{mesh}}}].\label{down}
\end{align}
In \eqref{down} the lines are assumed ordered throughout that interval. Indeed $|v-v'|\le |l(y)-l'(y)|/{\Delta_{\mathrm{mesh}}}$, and $|u-u'|$ is bounded by the value difference plus $2T|v-v'|$. One may take $C=10(1+2T)(1+1/{\Delta_{\mathrm{mesh}}})$. The estimate applies to center lines of actual thin rectangles with the same active type, and also to different types whose enlarged intervals cover the required neighborhood.

Choose a maximum coarse mesh $r_0$ small enough for the following conditions, valid whenever $r\le r_0$.
\begin{enumerate}
\item $10Cr<\min\{{\Delta_{\mathrm{mesh}}},s/4,S/8\}$. In addition $Cr<p{\Delta_{\mathrm{mesh}}}/(100(M+1))$.
\item With $v_0$ any slope in the same mesh cell as the line of an item,
\begin{equation}\label{fitlength}
 |I|\sqrt{1+v_0^2}\ge a+S/2,\qquad
 \sqrt{1+v_0^2}\le (1+\beta)/\sigma,\qquad
 \beta=\frac{{\epsilon_{\mathrm{loc}}}s}{10(T+1)} .
\end{equation}
\item Lengths of items of a single type in the same cell differ by less than ${\epsilon_{\mathrm{loc}}}$. 
\end{enumerate}
These choices follow from \eqref{chords}, the bound $|Y-|I||\le10{\Delta_{\mathrm{mesh}}}$, the Lipschitz bound one for $\sqrt{1+v^2}$, and $a=Y\sqrt{\lambda^{-2}+v^2}$. Decrease ${\Delta_{\mathrm{mesh}}}$ first if necessary. For the two line meshes below use dyadic steps at most one.

\subsection{Making every retained type visible at both extremes}\label{energy}
If each type were grouped on its own, lines of other types could run between its members. We next ensure that on a small scale the same list of types is represented throughout each group. This step uses thickness as a measure on the line parameter plane.

\begin{lemma}[Two meshes]\label{mesh}
Fix a collar fraction $0<\alpha<1/10$ with $4\alpha T/s\le {\epsilon_{\mathrm{loc}}}$. For any prescribed computable positive upper bound $f_*(r)<r$ on a fine mesh one can choose from finitely many pairs $r,f$ with $r\le r_0$, $f\le f_*(r)$ and discard weight at most $3{\epsilon_{\mathrm{loc}}}$ so that
\begin{enumerate}
\item retained points in different coarse cells have distance at least $2\alpha r$,
\item within each coarse cell every occupied fine cell contains every type retained in that coarse cell.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a common random translation of nested dyadic grids. The expected weight within $\alpha r$ of any coarse boundary is at most $4\alpha T/s$ at each level. To keep the collar a union of fine cells take $\alpha$ dyadic and $f$ dividing $\alpha r$.

For a cell $P$ let $\mu(P)$ be its original weight and $p_P$ the vector of its type proportions, ignoring empty cells. At a given mesh the energy $\sum_P\mu(P)\|p_P\|_2^2$ lies between zero and $T/s$. For a refinement its increase is
\begin{equation}\label{energyid}
 \sum_{P}\sum_{Q\subset P}\mu(Q)\|p_Q-p_P\|_2^2 .
\end{equation}
This is obtained by expanding the square and using the weighted mean identity. Choose $\kappa>0$ with $2m\kappa T/s\le {\epsilon_{\mathrm{loc}}}$. Use successive meshes, each next mesh fine enough for its predecessor. Average over $N$ consecutive pairs and the translation. By telescoping, the expected sum of collar weight and \eqref{energyid} divided by $\kappa^2$ is at most ${\epsilon_{\mathrm{loc}}}+T/(sN\kappa^2)\le2{\epsilon_{\mathrm{loc}}}$ for sufficiently large $N$. Fix one such pair and translation. Remove the collar and all fine cells with $\|p_Q-p_P\|_2>\kappa$. This costs at most $2{\epsilon_{\mathrm{loc}}}$. Remove the types with $p_P(j)\le2\kappa$ inside each coarse cell, at cost at most ${\epsilon_{\mathrm{loc}}}$. Every remaining type occurs in every surviving fine cell, since there its original proportion exceeds $\kappa$. No step splits a fine cell geometrically.
\end{proof}

\subsection{Disjoint regions for the first class}\label{channels}
We detail how fine the second mesh must be. All constants in this subsection are chosen before the averaging in Lemma~\ref{mesh}. For each occupied fine cell use one retained line as its representative. At every height in a retained type interval $I$ there is, in each such fine cell of the coarse cell, an actual line of that type within $Cf$ horizontally of the representative, also throughout the enlarged interval. We call such a line a witness for $I$. Its segment is actually present throughout the enlarged interval. A representative line may have to be extrapolated there.

Within one coarse cell split the union of its type intervals into connected components $J$, treating touching intervals as connected. Work separately on each $J$. Every representative is available for this purpose because of Lemma~\ref{mesh}. For any two representatives $l,l'$ and any $y\in J$, use witnesses of one type covering $y$. By \eqref{up}--\eqref{down},
\begin{equation}\label{repineq}
 |l(y)-l'(y)|\ge\|l-l'\|/C-4Cf .
\end{equation}
Consequently if two representatives coincide anywhere on $J$, they differ by at most $4C^3 f$ everywhere on $J$. This bound also applies to the amount by which their order can reverse. It is important here that $J$ is connected.

Fix $y_0\in J$ and sort the representatives by $l(y_0)$. Split the sorted list at every gap greater than $d r$, where $d=\alpha/(100C^4)$. Each resulting group has fixed first and last representatives, denoted by $L_0,R_0$ as functions of $y$. There are at most $1+C/d$ groups per component and coarse cell. Put $E=100 C^4$. Choose $f$ sufficiently small compared with $r$ that $100E f<d r/C^2$. The following three facts will be useful.
\begin{enumerate}
\item At each $y\in J$ all witnesses of the group and all its actual lines active there are in
$[L_0(y)-Ef,R_0(y)+Ef]$. This follows from the order reversal bound and \eqref{up}. In particular each of the two extremal representatives has a witness within $Cf$ for every type covering $y$.
\item Between consecutive representatives \emph{within} the group, the difference at $y$ is at most $C^2(dr+4Cf)$ by \eqref{repineq} at $y_0$ and \eqref{up} at $y$. Representatives across a split retain their order by \eqref{repineq}, since their distance in parameter space is greater than $dr/C$.
\item At a common height of groups from distinct coarse cells, any two representatives, one from each, differ by at least $\alpha r/C$. Indeed apply \eqref{down} to their actual witnesses there, using the collar, and subtract $2Cf$. Thus no representative of another coarse cell can lie between the two extremes of the group. Otherwise two consecutive members in the sorted list would straddle it at that height, violating the preceding bound. Applying this in both directions proves disjointness of the intervals between the extremes when both have positive width.
\end{enumerate}

Let $P=10Ef$. Within $J$ reserve only the part between the lines $L_0+P$ and $R_0-P$. Section~\ref{layers} discards groups for which this width becomes too small. The regions have disjoint interiors by the three facts, and are inside the box by the witnesses at both extremes.

\para{Exclusion of thick objects}
Fix $y\in J$ and a type covering it. The two extreme witnesses of this type are present throughout $[y-{\Delta_{\mathrm{mesh}}},y+{\Delta_{\mathrm{mesh}}}]$. If an interior point of a stretched thick object lies in the reserved interval, it lies strictly between the two witness lines. The thick object contains a disk of radius $p/2$ and has diameter at most $3M$. Contract this disk toward the point with factor ${\Delta_{\mathrm{mesh}}}/(10(M+1))$. By convexity the resulting disk lies in the object, and the convex hull of the point and this disk stays within $[y-{\Delta_{\mathrm{mesh}}},y+{\Delta_{\mathrm{mesh}}}]$. It cannot pass through either witness line, which is interior to its thin parallelogram there. The disk therefore fits between lines at horizontal distance at most $Cr$. Its diameter $p{\Delta_{\mathrm{mesh}}}/(10(M+1))$ contradicts the choice of $r_0$. This proof also rules out intrusion at a very sharp visible corner of an obstacle.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[sea!8] (.1,0)--(2.45,0)--(3.95,3.8)--(1.05,3.8)--cycle;
\foreach \x/\z in {0/1,.33/1.49,.77/2.05,1.44/2.75,1.92/3.31,2.55/4.0}
{\draw[sea!65,densely dashed] (\x,0)--(\z,3.8);}
\draw[ink,very thick] (0,0)--(1,3.8) (2.55,0)--(4,3.8);
\draw[rust,thick] (.13,0)--(1.13,3.8) (2.42,0)--(3.87,3.8);
\draw[<->,ink] (.64,1.9)--(3.14,1.9)node[midway,fill=white,inner sep=2pt]{$W(y)$};
\node at (2,-.37){\small Inset from the extreme lines};
\begin{scope}[xshift=7cm]
\draw[ink,thick] (0,0)--(0,3.8)--(3.5,3.8) (0,0)--(2,0)--(3.5,3.8);
\filldraw[sea!20,draw=sea] (0,.12) rectangle (1.1,2.4);
\filldraw[sea!12,draw=sea] (1.1,.9) rectangle (2.28,3.65);
\filldraw[rust!20,draw=rust] (0,2.55) rectangle (1.1,3.65);
\filldraw[rust!20,draw=rust] (2.28,2.55) rectangle (2.93,3.65);
\node at (.55,1.1){$I_1$};
\node at (1.69,1.9){$I_2$};
\node at (.55,3.1){$I_3$};
\node at (2.6,3.1){$I_3$};
\node at (1.65,-.37){\small Layers in $x-L_0(y)-P$};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent The right drawing is in sheared coordinates. The two pieces of the third interval are separate containers in the physical plane. Items themselves are never sheared.

\subsection{Filling the regions with parallel rectangles}\label{layers}
Write $W_0=R_0-L_0$, $W=W_0-2P$, and let $v_0$ be the slope of $L_0$. Put $B_0=\sqrt{1+v_0^2}$. For a type $I$ in the group let $b_I$ be its total weight. For $y\in J$ the disjoint full chords of the active items imply
\begin{equation}\label{weightbd}
 B_0\sum_{I\ni y} b_I \le (1+\beta)(W_0(y)+2Ef+2q/\nu).
\end{equation}
Indeed each chord has length $b/\sigma$ and the centers obey the first fact above. Require $q/\nu\le f$.

If $\min_J W_0\le 4P$, discard the group. At a minimizing point \eqref{repineq} implies that the extreme lines differ by at most $C^2(4P+4Cf)$ everywhere on $J$. By \eqref{weightbd} the total weight discarded is at most $m(1+\beta)(C^2(4P+4Cf)+2Ef+2f)$. Otherwise reduce each $b_I$ to
\[
 b'_I=\max\{0,b_I/(1+\beta)-4P\}.
\]
The remaining horizontal load $B_0\sum_{I\ni y}b'_I$ is at most $W(y)$. If positive, at least one summand has lost $4P$ after division, covering the padding and error in \eqref{weightbd}. Total loss by division is at most $\beta T/s<{\epsilon_{\mathrm{loc}}}$. All other losses in this paragraph are bounded by a constant times $f$ per group. Specifically take the larger of the displayed discard bound and $4Pm$. There are at most
\[
 N(r)=m(1+C/d)\big(3+2(1+2T/\nu)/r\big)^2
\]
groups. Choose $f_*(r)$ small enough that the product of $N(r)$ with that larger bound is at most ${\epsilon_{\mathrm{loc}}}$, in addition to the earlier requirements. This choice involves no unknown property of the packing.

\para{A layer allocation}
The capacity $W(y)$ is affine. Sweep $J$ in the direction in which it is nondecreasing. At the start of interval $I$ give it a union of free subintervals of $[0,W(y)]$ of total length $B_0 b'_I$, keeping these fixed until the end of $I$. At a tie process starts before ends. Inequality \eqref{weightbd} after reduction guarantees enough free space. A fixed subinterval remains available because capacity is nondecreasing. Choose consecutive free portions in order from zero. Each start adds at most one new interior division point to the existing endpoints and the capacity at that start. Thus at most $2m+2$ elementary portions per interval suffice. The allocation describes layers of the coordinate $x-L_0(y)-P$.

\para{Returning to Euclidean rectangles}
A portion of width $u$ gives perpendicular thickness $z=u/B_0$. Place a rectangle of this thickness parallel to $(v_0,1)$, centered at the middle height of $I$ and the middle layer coordinate. Use length $\ell$ equal to the maximum original length of that type in the group rounded up on a rational mesh of step at most $\min({\epsilon_{\mathrm{loc}}},S/8)$. Its layer projection is exactly $u$. Its vertical span is at most $(\ell+z|v_0|)/B_0$. Since $z|v_0|\le u\le Cr$, \eqref{fitlength} gives containment in $I$. Every assigned length is at least $\ell-2{\epsilon_{\mathrm{loc}}}$. We may pool the fractional weight of a type and split it over the portions. All first-class containers together have area at most their original items' area plus $2{\epsilon_{\mathrm{loc}}}T/s$.

\subsection{Nearly horizontal rectangles}\label{endlocal}
It remains to pack thin items with $\sigma\le \nu'$. Merely straightening them could turn a feasible row into an infeasible one. The following construction gives all the thin items of a stack a common small positive tilt. It pays the end cost of the tilt once for the stack.

\para{Choosing a band height}
All heights in this subsection are measured after stretching. Put
\[
 P_0=\lceil 2/s\rceil,\quad m_0=2+\lceil 2/(s{\epsilon_{\mathrm{loc}}})\rceil,\quad
 R=(m_0+1)^{P_0+1}.
\]
These bounds on the number of intervals in a row, length classes in a band, and distinct rows are independent of the band height. Choose a rational $\chi>0$ with
$10 P_0 R (M+1)\chi<{\epsilon_{\mathrm{loc}}}$. For a candidate height $0<h<1$ choose rational $(c,t)$ on the first-quadrant unit circle with $\chi h/2\le t\le\chi h$. Such points follow from the rational parametrization in Lemma~\ref{rational}. Set
\[
 d_h=st^2/100 .
\]
Our aim is to reserve for each surviving center segment its horizontal projection trimmed by $d_h$ on each end, across the entire band containing it.

The following conditions on $h$ ensure an entire column will be available even when only a sloping segment was originally present. Around each of the at most $4T/p^2$ stretched thick vertices exclude the bands meeting a vertical-coordinate neighborhood of radius $\zeta$. Also exclude the two partial bands at the boundaries of the box. Choose $\zeta$ first and require $h$ so small that
\begin{equation}\label{stripcost}
 [ (4T/p^2)(2\zeta+2h)+2h ]/s<{\epsilon_{\mathrm{loc}}} .
\end{equation}
This bounds lost weight of items wholly in excluded bands by area. Require also $h<{\Delta_{\mathrm{mesh}}}$ and $(1+1/\nu)h<P/10$, for each possible padding $P$ of the preceding construction. We check thick obstacles as follows.

Let $z$ denote the sine of the acute angle between a thick item's more horizontal side and the horizontal. For fixed $z_*>0$, Lemma~\ref{fat}(b) gives uniform separation $\Delta_*>0$ from the stretched boundary outside the $\zeta/2$-neighborhoods of vertices for $z\ge z_*$. Require $h<\min(\Delta_*/3,\zeta/3)$. For an item with very small $z$ use Lemma~\ref{fat}(a). In its inverse $u,v$ coordinates let the slack at each of the two faces normal to $v$ be at least $m_*>0$. Require $h<m_*/3$. Once $h$ is fixed, choose $0<z'_*<z_*$ in that near-axis range with $z'_* h<d_h/10$. For $z\le z'_*$ the displacement in the $u$ coordinate caused by changing $y$ anywhere within a band is at most $z'_* h$.

These conditions can be imposed in a finite list. Start with $z_*=1$, choose $h$ and then $z'_*$, and repeat starting at $z'_*$. After more than $T/p^2$ disjoint open gaps some gap contains no observed thick angle. Use its band height. This avoids any assumption of a lower bound on a nonzero angle. Take the smallest replacement tolerance over these finitely many choices.

\para{Cutting into bands}
Choose $\nu'$ and $q$ so small that for each candidate $h$,
\begin{equation}\label{bandcond}
 2(M\nu'+q)< {\epsilon_{\mathrm{loc}}}hs/(T+1),\qquad M(\nu')^2<d_h,\qquad
 q<d_h/4,\qquad \nu'<1/4 .
\end{equation}
With a uniformly shifted grid of horizontal lines at distance $h$, the expected weight of items whose stretched parallelograms cross a boundary is at most $(T/s)2(M\nu'+q)/h<{\epsilon_{\mathrm{loc}}}$. Remove these for a suitable shift, then use \eqref{stripcost}. For every remaining item, write $[x_1,x_2]$ for the horizontal projection of its center segment, and $Q_i=[x_1+d_h,x_2-d_h]$. Then
\begin{equation}\label{Q}
 |Q_i|\ge a_i-3d_h \ge s/2 .
\end{equation}
Throughout $Q_i$ the vertical chord of the stretched piece has length at least $b_i$. Indeed the normal displacement of an end corner in $x$ is at most $q/2$, and the full chord has length $\lambda b_i/\sqrt{1-\sigma^2}$.

\para{Why the entire column over $Q_i$ is available}
We check only the previously placed thick rectangles and first-class containers. Other nearly horizontal items will be assigned to different subrows.
\begin{enumerate}
\item Suppose a point of the column belongs to a fitted thick rectangle with $z\ge z_*$. At the same $x$ the almost horizontal center segment is outside the interior of the old stretched obstacle. A boundary point between the two is within $h$ of the fitted rectangle and away from the excluded vertices. This contradicts the separation $\Delta_*$.
\item In the near-axis case at the same $x$ the center segment is strictly inside the two old $v$ bounds, because the fitted point has slack $m_*$ and the height change is at most $h$. Moving on the center segment by horizontal distance up to $d_h$ in either direction keeps it within those bounds. Indeed the total change from the fitted point in the inverse $v$ coordinate is at most $h+d_h<2h<m_*$, since the segment stays in the band. If the center point violates one of the $u$ bounds, its excess is at most $z'_*h$. Moving along the center segment toward the interior changes $u$ by at least $d_h/2$ in the desired direction, since $|\cos\theta|d_h-z'_*h>d_h/2$ for the more horizontal side. Thus the original segment enters the old interior, a contradiction. This also covers equality at a bound.
\item Suppose the column meets a reserved region at height $y\in J$. Choose the two extreme witnesses of a type covering $y$. They extend across the band, because $h<{\Delta_{\mathrm{mesh}}}$. At the alleged intersection's $x$ coordinate the center segment lies strictly between those two lines. Indeed the padding $P$ exceeds the witness errors $Cf$ plus their drift $h/\nu$ across the band. The entire center segment must stay between the two lines, since it cannot cross an interior witness. Its horizontal projection then has length at most $Cr+2h/\nu<s/2$, a contradiction.
\end{enumerate}
This verifies the column claim for every simultaneous choice of thick replacements.

\para{Rows from a band}
At any $x$, the intervals $Q_i$ containing $x$ have total weight at most $h$ by the vertical chord bound. Color them with subsets of $[0,h]$ of measure $b_i$. Sweep from left to right, giving each new interval the first available free portions and releasing its colors at its right endpoint. Endpoints of colors give a finite partition into rows. In a row at most $P_0$ intervals are present by \eqref{Q}. Each row initially represents a fractional thickness equal to its measure for every interval present.

Within the band, sort all demand in nonincreasing order of $a_i$, and cut the list by weight into blocks of size ${\epsilon_{\mathrm{loc}}}h$ except for the last. There are at most $m_0$ blocks because the weight is at most $2h/s$ by integrating over $x$. Drop the first block of demand and place each subsequent block in the row positions of its predecessor, subdividing the rows as needed. For the new block use its largest length rounded up to a mesh of step at most $\min({\epsilon_{\mathrm{loc}}},d_h)$. This length $\ell$ is at most $a_i+d_h$ in an old position of length $a_i$. Its tilted stack fits there in width, since
\[
 \ell c+qt\le a_i+d_h-s t^2/2+q\le a_i-3d_h\le |Q_i|.
\]
For area accounting the sum of $\ell$ times the assigned weight is at most the old area plus ${\epsilon_{\mathrm{loc}}}$ times the old weight, by comparison with the predecessor positions.

Rows with the same ordered list of block labels may now be merged. Use the horizontal positions of any one such row throughout its merged height, by the column claim. This gives at most $R$ different rows. In a row of height $u$ give each label capacity $c\max(0,u-\ell t)$, omitting zero capacities. Formula~\eqref{tilt} fits the resulting stack exactly in height when the capacity is positive. The loss of thickness in this band, apart from the first block, is bounded by
\[
 P_0 h(1-c)+P_0R(M+1)t\le {\epsilon_{\mathrm{loc}}}h .
\]
Before capacity rounding each such box has area at most $(a_i+d_h)u$ for a representative predecessor. More precisely its width is at most $\ell$ because $qt\le\ell(1-c)$ by \eqref{bandcond}. Hence the bound using the predecessor positions continues to apply after merging.

\para{Finite menus and the error sum}
For each of finitely many angle and mesh choices, the first class uses at most $N(r)m(2m+2)$ containers and the second uses at most $(2T/h+2)RP_0$. Include the thick positions in $K$ and maximize over the choices. Round every capacity down on a rational mesh of step at most ${\epsilon_{\mathrm{loc}}}/(K+1)$, discarding zero capacities. This costs at most ${\epsilon_{\mathrm{loc}}}$ in weight and cannot increase area. The lengths and capacities are bounded, so the menus are finite. We may choose $q$ even smaller after these bounds are known.

The angular gap, the two meshes, the layer reductions, the shifted cuts, the excluded bands and the final rounding lose at most $(1+3+2+1+1+1){\epsilon_{\mathrm{loc}}}$ in weight. The first blocks and the row ends together cost at most $4T{\epsilon_{\mathrm{loc}}}$. Multiplying by $M$ gives less than $\rho$. The two classes together use area at most the old thin area plus $3{\epsilon_{\mathrm{loc}}}T/s<\rho$. This proves Lemma~\ref{local}.

\section{Finite patterns and assignment labels}\label{pattern}
We next explain how the continuous choices in an unknown optimum are replaced by a bounded menu for the algorithm. Here and below a bound called parameter-dependent is computable from the accuracy and previously fixed numerical bounds, independently of $n$ and the input bit sizes.

\para{Thickness and length labels}
Each pair $(\ell,z)$ or quadruple $(\ell,z,c,t)$ in the local menu describes an actual container with rational dimensions. Its capacity is measured in thickness units. A thin item is eligible whenever $a_i\le\ell$. Different labels can share an eligibility set.

\para{Thick labels}
Partition the size square $[p,M]^2$ into cells of diameter below $\delta$ from Lemma~\ref{local}. Refine the partition so the upper product of the two side bounds in a cell exceeds the area of any member by at most $\rho/(K+1)$. Use closed cells for feasibility tests and assign boundary items to just one cell by a deterministic convention. For each cell with $n_C>0$ items and each of the three keys order its items by decreasing key. Cut this list into groups of $\lceil n_C/J_0\rceil$ entries, for an integer $J_0$ specified below. A label consists of the cell, key choice, and minimum key in one group. It allows all side pairs in the cell with key at most that minimum. Its nominal area is the upper product in the cell.

In a witness packing label a position by the group of the \emph{old} item for its chosen key. All allowed replacements fit by Lemma~\ref{local}. The following observation handles the fact that the chosen keys are unknown to the algorithm.

\begin{lemma}[Ordering a sublist]\label{shift}
For any subset of positions in a cell using a fixed key, all but at most $\lceil n_C/J_0\rceil$ of their old items can be assigned to distinct allowed positions of the subset.
\end{lemma}
\begin{proof}
Sort the subset in the order of the full list and put its $j$th item at position $j-\lceil n_C/J_0\rceil$ whenever this is positive. The two full-list ranks differ by at least a group size. The item therefore belongs to a later group and its key does not exceed the recorded minimum. Repeated keys cause no problem.
\end{proof}
Summing over cells and keys costs area at most
\begin{equation}\label{groupcost}
 3M^2\big(H/(p^2J_0)+\#\text{cells}\big)
\end{equation}
because $p^2\sum_C n_C\le A$. For a target loss $\eta H$ in the leading term take $J_0\ge3M^2/(p^2\eta)$.

\para{Patterns and their widths}
A local pattern is a list of at most $K$ labels of the preceding two kinds. At width $w$ it is feasible if, \emph{for every} allowed choice of the side pairs at thick labels, there \emph{exists} a packing of these rectangles and the specified containers in $[0,w]\times[0,(1+\eta)T]$. Containers of the second kind remain axis-parallel in this test. The empty pattern is feasible at width zero. Ignore patterns infeasible at one. For each remaining pattern $\pi$ let $w_\pi$ be the minimum feasible width. It exists since for fixed sizes feasibility is compact under limits, and an intersection of closed sets is closed. The number of distinct thresholds is at most the number $\mathcal P$ of lists, bounded before we know the numerical key values. It includes all possible realizations of the discrete choices from Lemma~\ref{local}.

These are first-order real conditions. A rectangle is specified by its center, sides and a unit vector. Check its four vertices against the walls. For each pair require separation by a line normal to one of the four side directions of the two rectangles. This is equivalent to disjoint interiors by the separating-axis criterion, which also follows by applying the edge half-planes of the Minkowski difference to the origin. Comparisons use polynomial inequalities. The number and degrees of the polynomials and the number of real variables are bounded in terms of the parameters. We never need to substitute an approximate value for $w_\pi$.

\section{Global scales and configurations}\label{globalscales}
In the rest of the proof put $\eta=1/\lceil 10^4/\eps\rceil$. If $D\le\eta$, \eqref{shelf} gives height at most $D+H/(1-\eta)$, so assume $D>\eta$. We use $O_\eta(D)$ only for an explicitly bounded number of losses of size at most a parameter-dependent constant times $D$. In particular any absolute height depending only on the scales is of this form, since $D>\eta$.

\subsection{Order of choices}
We use the following elementary gap rule. For a finite measure of total mass at most $H$, among more than $1/\eta$ consecutive disjoint size intervals at least one has mass at most $\eta H$. For item sizes use area as mass. Test every candidate interval. To allow the lower endpoint to depend on the upper in a descending sequence, or conversely in an ascending sequence, finish all dependent choices before defining the next interval. Every sequence is finite, though the constants become large.

\begin{enumerate}
\item Choose an upper bound $M\ge1$ for short lengths, starting with $M=1$. Put ${\slab}=\lceil 10(M+1)/\eta\rceil$ and $T={\slab}+2$. A slab of original height ${\slab}$ will be represented with height
\[
 U=(1+\eta)^2 T\le(1+4\eta){\slab} .
\]
This includes a second stretch for rational output. Set $d=\eta^2$ for the width cutoff of long rectangles.
\item For the short items choose a gap $(t_0,s)$ in length, starting with $s=1$. The tiny items have $a_i\le t_0$. With $s$ fixed, choose a gap $(q,p)$ in short side for $s\le a_i\le M$, starting with $p=s$. The surviving items here have $b_i\ge p$ or $b_i\le q$.
\item For each $p$ put $\omega=\min(p,d)/4$, and
\[
 C_0=\lceil 4/\omega+4/d+10\rceil,\qquad
 \rho=\eta/(10C_0).
\]
Use Lemma~\ref{local} with these data and $M,T,s,p,\eta$. Choose $q<p/2$ small enough for all requirements, including $q\le d$ and $KMq\le\rho$. This determines the next possible $p$. Once the local bounds are known, choose $0<t_0<s/2$ small enough for Lemma~\ref{grid} with $C_0 K$ objects, height $U$ and error $\eta$, for all the $p$ choices. This determines the next possible $s$.
\item Construct the upper bounds on the label counts in Section~\ref{pattern}. Choose a long length threshold $N>2{\slab}+10$ so large, simultaneously for all the possibilities above, that
\begin{equation}\label{largeN}
 \frac{2{\slab}+3}{N}\le\eta,\qquad
 \frac{20 {\slab}(\mathcal P+1)}{dN}\le\eta,\qquad
 \Delta:=\frac{4{\slab}}{N}\le \min\left(\frac{\omega}{4},\frac{\eta d}{10C_0}\right).
\end{equation}
This determines the next possible $M=N$. Use the gap rule on the lengths in $(M,N)$, with long items defined by $a_i\ge N$.
\end{enumerate}
For some branch the three discarded size gaps together have area at most $3\eta H$. We refer to these items as set aside. They will be packed on top. The order of choices ensures that no bound used to choose $N$ depends on $N$. The angular and mesh lists of the local construction are internal to the choice of $q$.

\subsection{Two kinds of long items}
Long items with $b_i\ge d$ are called wide long items. All other long items will use a common narrow-item region. Label wide long items by sorting in decreasing $b_i$, with weight $a_i$. Divide the weighted list into $J_1=\lceil1/(\eta d)\rceil$ equal parts, allowing a split item. If the list is empty no labels are needed. A label specifies the minimum width of a part. It accepts vertical items no wider than this value, with demands measured in units of length. Give each old item the largest label width of any part it meets in positive weight. That width is at most $b_i$.

If a subset of the weighted list is available as lane positions, even arbitrary fractions of entries, one can reassign all its demand except weight at most
\[
 \frac{\sum_{\rm wide\ long}a_i}{J_1}\le\frac{H}{dJ_1}\le\eta H .
\]
Indeed compress the available sublist in its original order, and shift its demand one full part backwards as in Lemma~\ref{shift}. In full-list coordinates the shift is at least one part. The capacity at the destination is at least its own part minimum. Endpoints of parts have measure zero. Area loss is bounded by the same number since $b_i\le1$.

\subsection{The configuration test}
A configuration contains the following data.
\begin{itemize}
\item at most $1/d$ vertical lanes with wide long labels of widths $b^*$,
\item one reserve of width $v\in\{0,\eta,2\eta,\ldots,1\}$, for items of width $b_i\le d$ placed vertically,
\item at most $C_0$ local patterns $\pi$.
\end{itemize}
Test the single inequality
\begin{equation}\label{config}
 \sum b^*+v+\sum_\pi w_\pi\le1 .
\end{equation}
Equivalently quantify candidate widths existentially and test the universal pattern properties. This avoids any rounding of a tight sum. A configuration can be repeated in a block, with the lanes and reserve on the left and the local patterns together in the remaining rational width. Their relative order in the witness packing is immaterial.

Each copy supplies length ${\slab}$ per lane and area ${\slab}v$ in the reserve. It supplies one unit for each thick label and the stated thickness capacity for each thin container. Its \emph{nominal occupied area} $V_c$ is
\begin{equation}\label{nom}
 U(\sum b^*+v)+\sum_{\rm thick}\text{upper product}
                 +\sum_{\rm containers}\text{box area}.
\end{equation}
This overestimates the area removed from use by tiny items. It also dominates the area of any fractional assignment respecting these capacities. For tilted boxes this follows from $(\ell c+qt)(\ell t+z/c)\ge\ell z$. In fact $V_c\le U+C_0\rho\le2U$ because the lanes, reserve and feasible patterns together fit in the slab and the upper products overcount by at most $C_0\rho$. The number of configurations and capacity types is bounded in terms of $\eta$.

\section{Obtaining configurations from the optimum}\label{longsec}
This section proves the existence of a good solution for the LP without requiring the algorithm to find the optimal geometry.

\begin{lemma}[Slab accounting]\label{witness}
For a branch chosen by the gap rule there is a multiset of configurations with $m$ copies, $m{\slab}\ge A$, and a fractional assignment of non-tiny items of total area $P_{\rm in}$ such that, writing $A_0=A-A_{\rm tiny}$, we have
\begin{align}
 mU&\le(1+4\eta)H+O_\eta(D),\label{heightw}\\
 A_0-P_{\rm in}&\le 25\eta H+O_\eta(D),\label{missw}\\
 \sum_c m_c V_c&\le A_0+10\eta H+O_\eta(D).\label{wastew}
\end{align}
Here $m_c$ counts copies of configuration $c$. Set-aside items count in $A_0$ but receive no assignment.
\end{lemma}
\begin{proof}
Cut the optimum into slabs of height ${\slab}$ with a uniformly shifted grid. Complete the end slabs by padding. Then $H\le m{\slab}\le H+2{\slab}$, proving \eqref{heightw}. Every short item has vertical span at most $2M$. For some shift the area of short items crossing cuts is at most $2MH/{\slab}\le\eta H$. Set those aside. Tiny items need not be tracked individually.

\para{The middle part of a long item}
Orient its long side upwards and let $\sigma$ be its vertical unit component and $\gamma$ its signed horizontal component. Since $a|\gamma|\le1$, we have $\sigma\ge\sqrt{1-N^{-2}}$. Between the upper vertex of the lower short edge and the lower vertex of the upper short edge, both long sides are present. This interval has length $a\sigma-b|\gamma|$ and horizontal chords of width $b/\sigma$. Its bounding lines have slope $|\dd x/\dd y|\le2/N$. Use only slabs fully in this interval, calling the item through there. Credit ${\slab}$ units of length per through slab. The lost length per item is bounded by
\[
 2{\slab}+a(1-\sigma)+b|\gamma|\le2{\slab}+3 .
\]
Thus the lost area is at most $(2{\slab}+3)H/N\le\eta H$. This accounting uses the actual length $a$, even for items many times taller than a slab.

\para{Changes of width}
The middle intervals of the wide long items have at most $2n_w$ endpoints, with $n_w\le H/(dN)$. Mark the slabs containing these endpoints, including both neighbors in case of equality. Between endpoint events, the active wide long items have a fixed order because their chords are disjoint. The gaps between consecutive active wide items and the walls have affine widths. When a single interval starts or ends, at most two new gaps arise. For simultaneous events delete ending items first and insert starting ones in order. Consequently at most $1+4n_w$ affine gap pieces arise over the whole strip, counting an unchanged gap only once over its lifetime.

For each nonconstant gap piece mark both possible slabs meeting a solution of $w(y)=w_\pi$ for some pattern threshold. A constant gap needs no mark. At most $4n_w+2(1+4n_w)\mathcal P$ slabs have been marked in total. Their height is at most $\eta H+O_\eta(D)$ by \eqref{largeN}. Use empty configurations there. The lost credits and contained short items cost at most this much area, since the credited rectangles in a slab have area no greater than their actual portions.

\para{A gap may slope}
Consider an unmarked slab. Each wide through item supplies a lane with its rounded label. Its width is at most its chord width. For a gap between consecutive wide through items or walls let $w(y)$ be its width, and $\bar w$ its midpoint width. If a family of short rectangles lies wholly in the gap, it fits in a box of width $\max_y w(y)$ and height $T={\slab}+2$. To see this, rotate coordinates to make the left boundary vertical. If this line is $x=u+vy$, the new horizontal coordinate relative to it is
\[
 \frac{x-u-vy}{\sqrt{1+v^2}}\in [0,\max_y w(y)].
\]
The other coordinate varies by at most ${\slab}+1$ over the whole slab since the original $x$ range is at most one. This argument also applies to gaps between any two through items.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[sea!10] (.4,0)--(4.2,0)--(3.8,3.8)--(1.3,3.8)--cycle;
\draw[ink,very thick] (.4,0)--(1.3,3.8) (4.2,0)--(3.8,3.8);
\foreach \y in {0,1.9,3.8}{\draw[ink!60,dashed] (0,\y)--(4.7,\y);}
\draw[<->,sea,thick] (.85,1.9)--(4,1.9)node[midway,fill=white]{$\bar w$};
\draw[<->,rust] (.4,0)--(4.2,0)node[midway,below]{$\max w$};
\draw[->,ink] (5.8,0)--(10.2,0)node[right]{$w$};
\draw[->,ink] (5.8,0)--(5.8,4.1)node[above]{$y$};
\draw[sea,very thick] (9.5,0)--(7.5,3.8);
\draw[rust,dashed] (8.5,0)--(8.5,3.9)node[above]{$w_\pi$};
\fill[rust] (8.5,1.9) circle(2pt);
\draw[ink!40] (5.8,1.4)--(10,1.4) (5.8,2.4)--(10,2.4);
\node[anchor=west,font=\small] at (5.85,1.9){marked slab};
\end{tikzpicture}
\end{center}
\noindent Left, a sloping gap in a slab. Right, an affine width over several slabs crosses a particular threshold at most once.

\para{Light gaps}
Let $u$ be the sum of actual horizontal chord widths of all narrow long through items in this gap. It is constant across the slab. If $u<\eta d$, relinquish these narrow credits. There are at most $1+1/d$ gaps, so the loss is at most $2\eta {\slab}$ per slab. The remaining short non-tiny rectangles in the gap give one local pattern by the rotation argument and Lemma~\ref{local}, with labels chosen as in Section~\ref{pattern}. Its threshold is at most $\max_y w(y)$. Since no crossing was marked, it is at most $\bar w$. This is where exact equality at a critical width matters.

\para{Heavy gaps}
If $u\ge\eta d$, use the narrow through items as additional boundaries. Let $w_j(y)$ be the resulting subgap widths. All subgaps are affine and vary by at most $\Delta$ in the slab. Every short item retained in the gap lies entirely in one subgap by connectedness. A subgap with maximum width at least $\omega$ has midpoint width at least $\omega/2$. Over the entire slab at most $2/\omega$ subgaps qualify. For each of them use a local pattern of threshold at most $\max w_j$. For each smaller subgap, the inscribed-disk test gives $b_i<\omega$ for every short rectangle in it, since at the center height the disk has chord $b_i$. These non-tiny items are eligible for the reserve. Their area is at most ${\slab}\bar w_j$ by affinity. In particular none is thick.

Write $r$ for the sum of $b_i$ of the narrow through items here plus the area of those small-subgap non-tiny items divided by ${\slab}$. The required lane-equivalent width $r$ satisfies
\[
 \eta d/2\le u\sqrt{1-N^{-2}}\le r
 \le u+\sum_{\rm small}\bar w_j .
\]
The local patterns and a reserve of width $r-C_0\Delta$ together fit in $\bar w$, since the large subgaps have used at most $C_0\Delta$ extra. This reserve is nonnegative by \eqref{largeN}. Merge these reserves over heavy gaps and round down to a multiple of $\eta$. The lost area including the deductions is at most $[(1+1/d)C_0\Delta+\eta]{\slab}\le2\eta {\slab}$. Drop arbitrary fractions of the credited reserve demands to pay for this. All such demands use area units. The number of local patterns per slab is bounded by $C_0$, including light gaps.

\para{Summation}
The midpoint widths and wide chords partition width one, so \eqref{config} holds. Shift the surviving wide lane demands by one part, and the thick demands by one rank group per cell and key. The shifts lose at most $\eta H$ and $\eta H+O_\eta(D)$, respectively. The local thin losses total at most $C_0\rho m$. Together with the three size gaps, cuts, long ends, marked slabs, and light and heavy gap losses, the missed area is at most
\[
 (3+1+1+1+1+1)\eta H+4\eta m{\slab}+C_0\rho m+O_\eta(D),
\]
which implies \eqref{missw}. All surviving local positions are labeled using their original sizes before the shifts.

For \eqref{wastew}, charge lane widths times ${\slab}$ to the corresponding original long length credits, and ${\slab}v$ to the reserve demands before their reductions. No area is charged twice. Using $U$ in place of ${\slab}$ costs at most $4\eta {\slab}$ per slab. Each pattern overestimates old thick area by at most $\rho$ and thin area by at most $\rho$. These estimates include unfilled positions. Summing gives $\sum m_c V_c\le A_0+4\eta m{\slab}+2C_0\rho m$, as claimed.
\end{proof}

\section{Assignment, rounding and construction}\label{lpsec}
Let $j$ range over resources, namely the thick labels, the thin container labels, the wide lane labels and a single reserve label. Write $h_{cj}$ for the capacity of resource $j$ in configuration $c$, in its own units. Each non-tiny item $i$ has a variable $y_{ij}$ for each eligible resource. It also has a rejection fraction $r_i$. Set-aside items have only the rejection variable. For a thick position let $u_{ij}=1$, for a thin container $u_{ij}=b_i$, for a wide lane $u_{ij}=a_i$, and for the reserve $u_{ij}=a_i b_i$. A thin short item may also use the reserve if $b_i\le d$. Narrow long items may use only the reserve. Thick items use only their allowed thick labels, and wide long items use only eligible lanes.

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Resource & Item demand & Supply per occurrence & Whole-item placement\\
\midrule
Thick position & $1$ & $1$ & Key and cell test\\
Thin container & $b_i$ & $z$ & Parallel or tilted stack\\
Wide lane & $a_i$ & ${\slab}$ & Vertical stack\\
Reserve & $a_i b_i$ & ${\slab}v$ & Shelves in the block\\
\bottomrule
\end{tabular}
\end{center}
\noindent Tiny items use the geometric complement after the assignment. Their required area enters through the last constraint of the LP.

Use nonnegative configuration counts $x_c$ and the rational LP
\begin{align}
 \sum_j y_{ij}+r_i&=1 &&\text{for each non-tiny item},\nonumber\\
 \sum_i u_{ij}y_{ij}&\le \sum_c h_{cj}x_c &&\text{for each resource},\label{cap}\\
 {\slab}\sum_c x_c&\ge A,\qquad x_c,y_{ij},r_i\ge0 .\nonumber
\end{align}
Define
\[
 {\lph}=U\sum_c x_c,\qquad P=\sum_{i,j}a_i b_i y_{ij},\qquad
 R=A_0-P,\qquad S=\sum_c V_c x_c-P .
\]
Minimize ${\lph}+2R+2S$. Both penalties are nonnegative by the item constraints and \eqref{nom}. The first measures rejected area. The second pays for covered space that cannot be used for small items. The empty configuration always permits feasibility. By Lemma~\ref{witness} one branch has optimum
\begin{equation}\label{lpobj}
 {\lph}+2R+2S\le(1+124\eta)H+O_\eta(D),
\end{equation}
since $R\le25\eta H+O_\eta(D)$ and $S\le35\eta H+O_\eta(D)$ on its witness. In particular ${\lph}$ has this same upper bound.

\para{Whole assignment choices}
Take an optimal basic solution. There are $n_0$ item equalities for $n_0$ non-tiny items, $k$ resource inequalities and one area constraint. At most $n_0+k+1$ variables are positive, counting also positive slacks. Every item requires at least one positive variable. Hence at most $k+1$ items have split choices. Reject them, losing at most $(k+1)D$ area. Round all $x_c$ up. With $C$ configurations this gives a height ${\lph}'\le {\lph}+CU$ and increases the nominal sum by at most $2CU$. Both increments and the rejected split areas are $O_\eta(D)$.

\para{Stacking}
Place identical configurations in a consecutive block with lanes and reserve continued through its full height. Fill each thick label arbitrarily from its assigned list. For a pattern with unused thick positions choose rational side pairs allowed there and erase the extra rectangles after realization. For a group label use a member attaining its minimum key, and for an exact pair use that pair. Such pairs exist since each label came from a nonempty group. For the actual thick dimensions and the container rectangles, \eqref{config} guarantees a packing in the rational width left by the lanes and reserve. Use Lemma~\ref{rational} on this bounded list for each copy. A whole tilted-stack box can be rigidly rotated together with its internal construction. Composing two rational unit rotations still gives rational coordinates.

For thin containers of the same label, process the assigned list in order. If an item does not fit the remaining thickness, reject it and proceed to the next container. Each closed container and its rejected item have consumed at least its full capacity in the input list. Therefore no demand remains after the final such rejection. At most $C_0 K$ items per copy are lost, of total area at most $C_0KMq\le C_0\rho$. Ordinary containers use parallel stacking. For tilted stacks apply \eqref{tilt}.

Use the same rejection rule in length units for wide lanes with a common label. Here a container is the \emph{entire continuous lane in a block}, so at most $C/d$ items are rejected in all, costing $O_\eta(D)$. This is why the construction groups equal configurations.

For the reserves use one list of assigned items, restarting NFDH in each block. In a reserve of width $v>0$ and height $h$, if items remain, packed area is at least $(v-d)(h-D)$ by \eqref{shelf}. Thus the lost area relative to $vh$ is at most $dh+vD$, even if $h<D$. All reserve demand is at most the sum of reserve areas. The total unplaced reserve area is at most $d{\lph}'+CD$. In total, the extra unplaced area after solving the LP is bounded by
\begin{equation}\label{recovery}
 C_0\rho {\lph}'/U +d{\lph}'+O_\eta(D)\le2\eta {\lph}'+O_\eta(D).
\end{equation}

\para{Tiny items and final height}
Treat lanes, reserves and full container boxes as occupied. The remaining area is at least ${\lph}'-\sum_c\lceil x_c\rceil V_c$. By Lemma~\ref{grid}, tiny items left over have area bounded by
\begin{align*}
 \max\{0,A_{\rm tiny}-{\lph}'+\sum_c\lceil x_c\rceil V_c+\eta {\lph}'/U\}
 &\le S+\eta {\lph}'+O_\eta(D).
\end{align*}
Indeed ${\lph}'\ge A$, $P\le A_0$ and rounding counts adds at most $2CU$ to the nominal sum. The entire leftover list therefore has area at most $R+S+3\eta {\lph}'+O_\eta(D)$. Apply the full-width estimate $2V+D$ once. With \eqref{lpobj} the final height is bounded by
\[
 {\lph}+2R+2S+6\eta {\lph}'+O_\eta(D)
 \le(1+140\eta)H+O_\eta(D).
\]
Run all branches and take the lowest constructed height. This proves the geometric and assignment assertions of Lemma~\ref{ordinary}.

\para{Bit complexity}
All mesh and gap sequences are finite and effective. A list bound may be used instead of the actual number of realizable patterns when computing $N$. The only instance-dependent entries in the pattern descriptions beyond the global parameters are rational key bounds with polynomial bit length. In a bounded real formula the number of projection polynomials, their degrees and the dimensions of algebraic sampling depend only on the format of the formula. Coefficient bit lengths grow by at most a format-dependent factor times the input bit length plus a format-dependent constant. For example, each fixed-format projection uses bounded-size determinants of bounded-degree polynomials. Root isolation, comparison and sign determination at bounded algebraic degree use a fixed polynomial in coefficient bit size with degree-dependent factors~\cite{ren,bpr}. This yields $f(\eta)L^{O(1)}$ bit cost, also for the quantified configuration test. One must keep $n$ out of these real formulas. It occurs in sorting the labels, in the rational LP and in the number of realizations.

Rational linear programming and extraction of an optimal basic solution take polynomial bit time in the LP size. The counts need special care. Even a branch with poor guesses may use all rejections and the empty configuration with ${\slab}\sum x_c=A$. Its objective is at most $6A$ since $U/{\slab}<2$. The ratio $A/{\slab}$ may be exponentially large in the input bit length. For this reason one must avoid materializing empty copies when input lengths are unbounded. The following implementation gives the required bound without any restriction on $A/{\slab}$.

\para{Blocks of binary height}
For each rounded count $m_c$ create a single block of height $m_cU$. Lane and reserve packing runs once on this block. Assign the thick items to positions ordered by copy index. For thin labels skip empty positions and stop opening containers when their assigned lists are exhausted. A used local copy either gets an item or rejects one. Hence at most $2n$ local copies need explicit realization across the construction. All remaining copies in each block have the full local width free. Combine them into one empty rectangle. Apply Lemma~\ref{grid} copy by copy only until the tiny list ends. In a run of empty copies, if no item fits by the mesh rule in one copy, skip the rest of that run, since the free grid then has no retained square. Otherwise each visited copy takes at least one item. The loss bound still applies separately per copy. Write offsets as binary products of counts and $U$, and use rational arithmetic. The LP bit lengths and this construction give the bound in Lemma~\ref{ordinary}.

\section{A smaller additive term for bounded sides}\label{bounded}
The argument also gives an improvement independent of the number of labels for the usual input convention $a_i\le1$. We spell it out to distinguish a geometric improvement from the running-time cutoff.

\begin{prop}\label{shortbox}
For every fixed $H_0\ge1$ and $\eta>0$, instances with $H\le H_0$ admit height at most $(1+40\eta)H+D$ in $f(H_0,\eta)L^{O(1)}$ time.
\end{prop}
\begin{proof}
If all $b_i\le\eta$, use \eqref{shelf}. Otherwise $H\ge\max b_i>\eta$ by the inscribed-disk bound. Try the finite grid of heights $\eta(1+\eta)^j$ through the first height at least $H_0$, and choose a trial $T'$ in $[H,(1+\eta)H]$. Here $M=H_0+2$ suffices by the box diameter. The local argument for $T'<1$ uses the upper bound $T=1$ in all constants and the actual $T'$ for the two boundaries. This only shortens the grid lists.

Use the two descending size gaps of Section~\ref{globalscales} for length and thickness, without a long class. Put $\rho=\eta^2/10$. Apply Lemma~\ref{local} to the single box, making $q$ small enough for $KMq\le\rho$ and choosing $t_0$ by Lemma~\ref{grid} with error $\rho$ and height $(1+\eta)^2 T'$. In a feasible trial all thick rectangles together number at most $T'/p^2$. If this bound fails, skip the branch. Use all their actual dimensions, with no grouping. Enumerate the finite container lists, checking feasibility in the stretched box and constructing rational outputs with the second stretch. Check thin assignments by a fractional LP as in \eqref{cap}, maximizing assigned area for the fixed list. Equivalently, assign thick items as given and let the thin LP choose only containers. For a fixed list use one capacity constraint per \emph{individual} container, so that a basic solution splits at most $K$ items. Removing them loses at most $KMq\le\rho$. All integral choices then fit immediately.

The witness list misses thin area at most $\rho$ before rounding and reserves at most the original thin area plus $\rho$. The two size gaps cost at most $2\eta H$. At most $2\rho$ tiny area remains, since the full box has area at least $A$ and the grid error is $\rho$. Total top area is at most $2\eta H+4\rho$. The height after shelf packing is at most
\[
 (1+\eta)^3H+4\eta H+8\rho+D\le (1+40\eta)H+D.
\]
Use the best feasible branch and include a direct shelf solution as a fallback.
\end{proof}

All additive charges in Lemma~\ref{ordinary} have computable bounds. For example, with $C,k,U,{\slab},M$ and the cell count taken at a branch, one may bound the constant coefficient in the final $O_\eta(D)$ by taking the maximum over branches of
\[
 G_0=10^4(1+C+k+\mathcal P+\#\text{cells})(1+U+{\slab}+M^2)/(\eta d).
\]
Indeed the two end slabs cost at most $2{\slab}$, the constant marked-slab term at most $2{\slab}\mathcal P$, the rank ceilings at most $3M^2\#\text{cells}$, and the LP and reconstruction ceilings at most $(k+1+C/d+C)D+3CU$ before the objective and final shelf multipliers. Convert absolute heights using $1<D/\eta$. Use upper bounds for the counts obtained just from the parameter menus. If $D\le1$ and $H\ge G_0/\eta$, the additive $G_0D$ is at most $\eta H$. Otherwise Proposition~\ref{shortbox} applies with $H_0=1+G_0/\eta$. Running both and taking the better result gives the additive $D$ in the bounded-side case. The same proof works with any fixed upper bound on $D$, increasing $H_0$ accordingly.

\section{Retaining the longest rectangles}\label{extension}
\runningtitle{Arbitrary rotations \enspace$\cdot$\enspace Long rectangles}

The construction of Lemma~\ref{ordinary} has a limitation when $D$ is unbounded. Reassembling the lanes may lose an item of length $D$ in each of a parameter-dependent number of blocks. This section gives a second construction that keeps those items in a bounded geometric description. We include the details separately so the earlier scheme can be read independently.

\begin{theorem}\label{one}
For arbitrary $a_i$, with only $b_i\le1$, one can attain
\[
 (1+\eps)H+D
\]
in $f(1/\eps)L^{O(1)}$ bit operations.
\end{theorem}

In the proof use $\eta=1/\lceil 10^4/\eps\rceil$. We first prove two auxiliary facts. The first is about assigning many short items to a bounded list of boxes of unknown widths. The second extends the rational output argument to a packing assembled from many algebraic pieces.

\subsection{Several receiving boxes with unknown widths}\label{service}
Let $X\ge1$ be a trial height. In this subsection $A\le X$. Let a pool of items have maximum side $D_s$ (zero for an empty pool). Fix $J\ge1$ and a small $\eta>0$. We are given at most $J$ ordinary receiving boxes of common reference height $h+1\le X$ and widths $0<w_j\le1$, and at most $J$ additional boxes of rational widths $0<v_j\le1$ and reference height $h$. The additional boxes will take items with $b_i\le b_*$. Think of the ordinary boxes as the spaces between large objects, and of the additional boxes as unused parts of narrow channels. Assume $h\ge1$ and $J b_*\le\eta$. The widths $w_j$ are allowed to be variables in a bounded real feasibility test for the outer geometry. We will only require lower bounds on them. The output boxes for both lists have height
\[
 h^+=(1+6\eta)(h+1).
\]

\begin{lemma}[Joint assignment]\label{multi}
There is a computable $F_*=F_*(J,\eta)$ with the following property, for $h\ge F_*$. Suppose a choice of widths compatible with the outer geometry admits the following witness.
\begin{itemize}
\item Some of the pool items fit in the ordinary boxes of height $h+1$.
\item A disjoint set with $b_i\le b_*$ has total area at most $h\sum v_j$.
\item The remaining pool items have area at most $E_0$.
\end{itemize}
A finite enumeration of compatibility tests and rational LPs produces a packing into compatible output boxes missing area at most
\[
 E_0+10\eta X+F_*(1+D_s).
\]
The computation takes a parameter-dependent factor times a fixed polynomial in the input bit length, including the format parameters of the outer test in the factor. Neither the partition of the pool nor $E_0$ is needed. The bound assumes $\sum_j w_j(h+1)\le 2X$ in the witness.
\end{lemma}
\begin{proof}
Use the scales of Section~\ref{globalscales} at precision $\mu=1/\lceil 1000(J+1)/\eta\rceil$ in place of $\eta$. Use the \emph{whole pool} for the three area gaps, the thick ranks and the wide long weighted lists. The small parameter in the hypotheses of this lemma does not constrain those inner size cutoffs. The width on the right in \eqref{config} is now $w_j$. The bounds on all pattern and configuration counts are still uniform since $w_j\le1$. For each ordinary box guess
\begin{enumerate}
\item a multiple $\underline w_j$ of $\mu$ between zero and one as a lower bound,
\item a subset of the bounded list of configurations, including the empty configuration.
\end{enumerate}
Test the outer conditions together with $w_j\ge\underline w_j$ and feasibility of every guessed configuration at $w_j$. For the witness use $\mu\lfloor w_j/\mu\rfloor$ and all feasible configurations. The tested choice can subsequently deliver any of these configurations. At no point does the LP contain a product of an unknown width and a count.

For each ordinary box put $m=\lceil(h+1)/{\slab}\rceil+2$. Use separate configuration variables $x_{jc}$ totaling $m$ in each box. The supplies in \eqref{cap} are sums over boxes of the relevant capacities. Pooling is valid since the item eligibility of a label is independent of the receiving box. Include an additional area resource with supply $h\sum v_j$, accessible to every pool item with $b_i\le b_*$, even if set aside by an inner gap. Add one resource for tiny items in the ordinary boxes, with constraints
\begin{equation}\label{multitiny}
 \sum_{i\text{ tiny}} a_i b_i\, y_{i,\mathrm{tiny}}
       +\sum_{j,c} V_c x_{jc}
 \le m U\sum_j \underline w_j + l,\qquad l\ge0 .
\end{equation}
Only items classified tiny in the inner construction can use this resource. Each item may be rejected. Minimize total rejected area plus $l$.

\para{The witness for the LP}
Apply the slab argument separately in each ordinary box to its witness subset. Pad by empty copies up to $m$. The proof of Lemma~\ref{witness} uses width at most one, the upper bound on area and the numerical length of the vertical interval. It does not divide by the available width. In particular a very narrow gap can simply lose its credits under the light-gap rule. To make the estimates explicit, for each box the cut loss is at most $\mu X$, the long-end loss at most $\mu X$, and the marked loss at most $\mu X+2{\slab}\mathcal P$. The light and heavy gap charges together are at most $4\mu m{\slab}$. The local loss is at most $C_0\rho m$ in the inner notation. The rank shifts cost at most $2\mu X+3M^2\#\text{cells}$ per box by the sublist bounds, since the total area of the full pool is at most $X$. The three size gaps lose at most $3\mu X$ in total. These estimates give rejected area at most
\[
 E_0+25(J+1)\mu X+O_{J,\eta}(1).
\]
The nominal sum in a box exceeds its witness non-tiny area by at most $4\mu m{\slab}+2C_0\rho m$. The assigned tiny area plus that witness non-tiny area is at most $(h+1)w_j$. The rounding of $w_j$ costs at most $\mu(h+1)$ more. Thus $l\le 10J\mu X+O_{J,\eta}(1)$ suffices. This argument uses no assumption $D_s>\mu$ because absolute constants are retained.

\para{Recovery}
Take an optimal basic solution. There are only a bounded number of constraints besides the item rows, so split items cost $O_{J,\eta}(D_s)$. Round counts up in each box. If the number of possible configurations is $C$, the used height is at most
\[
 (m+C)U\le (1+4\mu)(h+1+(3+C){\slab})\le h^+
\]
when $h$ exceeds a computable bound. Leave any extra space empty. Apply the block construction of Section~\ref{lpsec}. Thin overflow and reserve loss in the ordinary boxes together cost at most $2\mu J h^++O_{J,\eta}(D_s)$. The grid loss for assigned tiny items, including \eqref{multitiny}, is at most $l+\mu J h^++O_{J,\eta}(1)$. Counts rounded up increase nominal areas by at most $2JCU$. Use the actual widths obtained from the outer test, so the floor estimates are valid. Local realizations can use exact algebraic coordinates before final rationalization.

For the additional boxes pack one list by \eqref{shelf}. Skip widths at most $b_*$. The loss relative to their total reference area is at most $Jb_* h+JD_s$, including the skipped boxes. Summing all bounds, using $h^+\le2X$ and the definition of $\mu$, proves the assertion. Take $F_*$ larger than all the displayed lower bounds on $h$ and the coefficients of $1+D_s$ from these finite counts. If there are no ordinary boxes the same argument just uses the additional area resource.
\end{proof}

\begin{lemma}[Many algebraic pieces]\label{manyalg}
Suppose $n$ rational rectangles are already packed in a rational box. The center coordinates and unit directions are algebraic with degree at most $k$ and description length at most $L'$. For rational $\eta>0$ one can produce a rational packing of the same width and $1+\eta$ times the height in $f(k)\operatorname{poly}(n,L',L,\operatorname{bits}(\eta))$ bit operations, where $L$ includes the rational input data.
\end{lemma}
\begin{proof}
Use Steps 1--4 of Section~\ref{convert} directly on the supplied data. In particular the simultaneous real sampling in Lemma~\ref{rational} is unnecessary. The only system involving all $n$ items in the conversion is the rational linear program.
\end{proof}

\subsection{The large height picture}
Take a trial $H\le X\le(1+\eta)H$. We will specify a parameter-dependent lower bound $X_0$ on $X$. For smaller optima Proposition~\ref{shortbox} suffices. For the structural argument use coordinates $(x,y)$ with \emph{normalized} ordinate $y=Y/X$, where $Y$ is the physical height. The picture lies in the unit square. No input rectangle will be placed by a nonuniform scaling. All placements below are verified in physical coordinates in the output strip of height $\Lambda X$, where
\[
 \Lambda=1+12\eta .
\]

Choose a length gap $(\delta X,\gamma X)$ by area, with $\gamma$ fixed first and $\delta$ chosen last. Start at $\gamma=1$. Call $a_i\ge\gamma X$ giant and $a_i\le\delta X$ short for this section only. The pool in Lemma~\ref{multi} consists of the latter items after another gap specified below. For giants choose a width gap $(q,p)$, starting with $p=1$. Those with $b_i\ge p$ are individually identified. There are at most $1/(\gamma p)$ of them by area. Those with $b_i\le q$ will be grouped. For short items choose a width gap $(b_*,p_s)$, starting with $p_s=1$. All three discarded gaps together cost at most $3\eta X$. The order of these choices is verified at the end.

For $X$ sufficiently large in terms of $\gamma$, each giant's long side has vertical component $\sigma\ge\sqrt{1-(\gamma X)^{-2}}$. Its center line in normalized coordinates is $x=l(y)=u+vy$ with $|v|\le 2/\gamma$. The entire normalized center segment has span $a_i\sigma/X$ in $y$. Round to a type interval $I$ as in Section~\ref{lineclass}, trimming $4{\Delta_{\mathrm{mesh}}}$ and snapping inward at mesh ${\Delta_{\mathrm{mesh}}}=1/m_{\Delta_{\mathrm{mesh}}}$, where $0<{\Delta_{\mathrm{mesh}}}<\eta\gamma/100$. Choose $X_0$ large enough that full horizontal chords of width $b_i/\sigma$ are present on $I$ enlarged by $2{\Delta_{\mathrm{mesh}}}$ and
\begin{equation}\label{giantlength}
 a_i/X\le (1+\eta)|I|,\qquad |I|\ge\gamma/2 .
\end{equation}
Indeed $a_i/X\le1/\sigma$, the loss by snapping is at most $10{\Delta_{\mathrm{mesh}}}$, and $\sigma$ tends uniformly to one.

The grid intervals $[j{\Delta_{\mathrm{mesh}}},(j+1){\Delta_{\mathrm{mesh}}}]$ will be called time slots. An active giant in a slot is one whose type contains the slot. The individually identified giants keep their full chord regions on their type intervals. These regions suffice after stretching. In the output, align the long side with $(v/(\Lambda X),1)$ and put the center at the middle of the region. The width needed in $x-l(y)$ is
$b_i\sqrt{1+(v/(\Lambda X))^2}\le b_i/\sigma$. The physical vertical span is at most $a_i+1\le\Lambda X|I|$ by \eqref{giantlength} and large $X$. Thus each such item fits without a loss at its ends.

\subsection{Channels for the thin giants}\label{giantchannels}
We give the modifications to the line construction in detail. They ensure that the new containers leave usable room for short items inside the same channels. The total giant thickness is at most $1/\gamma$. Use the argument of Sections~\ref{energy}--\ref{layers} with line slope bound $2/\gamma$, $y\in[0,1]$, and thickness error unit $e_1=\eta/100$. In the two-mesh proof replace $T/s$ by $1/\gamma$. Choose $C$ for \eqref{up}--\eqref{down} on the unit height interval. The constants $m,\alpha,d,E$ for type count, collar, splitting and error are as there, now using this $C$, $e_1$ and the new type list. Choose $r_0$ with
\[
 10Cr_0<\min(p,p_s).
\]
Choose $q$ small enough that $q\le f$ for all mesh choices, with $2q$ smaller than the separation bounds between different groups. We may choose $q$ after the mesh construction since it does not determine the line types or the weight bound. We also take $X$ so large that $\sigma\ge1/2$.

For each group on a connected interval $J'$ of its type union, use $L_0,R_0,P=10Ef$ as in Section~\ref{channels}. In each time slot in $J'$ take the horizontal convex hull of all its \emph{active} chords. This hull has two affine bounding lines throughout the slot, since the actual chords are disjoint and present throughout it. Call it the outer channel for this slot. There are witnesses of both extremes active over this full slot, by the grid endpoints of the types and Lemma~\ref{mesh}. Consequently its width $W_{\rm out}(y)$ satisfies
\begin{equation}\label{outerbound}
 W_0(y)-2Cf\le W_{\rm out}(y)\le W_0(y)+2Ef+2q,\qquad W_0=R_0-L_0 .
\end{equation}
The same order proof as in Section~\ref{channels} separates these outer channels. More explicitly, adjacent groups in a coarse cell have representative separation at least $dr/C^2-4Cf$ on their common interval. Across coarse cells the extreme-to-extreme separation is at least $\alpha r/C$. The possible extensions on each side are at most $Ef+q$. A chord of an individually identified giant cannot lie between the two extremes, since it has width at least $p$ and each outer channel has width less than $\min(p,p_s)$. It cannot intersect an extreme chord either. Thus the active individual regions and outer channels have disjoint interiors. If an entire group is discarded in the next step, omit its channel too.

\para{Parallel layers}
For a group discard it if $\min W_0\le4P$, with the same weight bound as in Section~\ref{layers}, using $1/\sigma\le2$. Otherwise use the inset interval $[L_0+P,R_0-P]$ inside the outer channel. For every type let $b_I$ be its total thickness in the group. Inside each open slot the active sum of $b_I$ is at most $W_{\rm out}(y)$ by disjoint chords. At a shared grid endpoint the two neighboring slots may have different active sets. For the sweep count both ending and starting types there. All their original full chords are present simultaneously by the $2{\Delta_{\mathrm{mesh}}}$ extension. By the extremal representative bound from Section~\ref{channels}, every chord center is in $[L_0(y)-Ef,R_0(y)+Ef]$, and each half-chord is at most $q$. Thus even at ties
\[
 \sum_{I\ni y}b_I\le W_0(y)+2Ef+2q .
\]
This pointwise inequality is independent of which neighboring slot is considered. Give type $I$ horizontal load
\[
 u_I=\max(0,b_I-4P).
\]
Whenever any load is positive the active sum of the $u_I$ is at most $W_0-2P$, since $4P\ge 2P+2Ef+2q$. Allocate these loads by the monotone sweep of Section~\ref{layers}, using horizontal layers relative to $L_0+P$. The number of portions is bounded by the same count. Crucially, on each time slot the sum of widths \emph{reserved} for the layers is at most the sum of the old active thicknesses. We use this inequality even after individual capacities are rounded down.

For a portion of width $u$ use a rectangular container of length $(1+\eta)X|I|$, thickness $u/(1+\beta)$ rounded down on a fixed rational mesh, with $\beta=e_1\gamma/2$. Center it in the portion and align it with $(v_0/(\Lambda X),1)$ for the slope $v_0$ of $L_0$. For large $X$ its layer width is at most $u$ since $\sqrt{1+(v_0/(\Lambda X))^2}\le1+\beta$. Its height is at most $(1+\eta)X|I|+1\le\Lambda X|I|$. All original items of the type meet the length bound. The rounding mesh may be chosen so the sum of rounding losses is at most $e_1$.

All constants are finite. In choosing $f_*(r)$ require the losses from small groups and the $4P$ deductions together to be at most $e_1$ by the explicit count $N(r)$ of Section~\ref{layers}. Also require
\begin{equation}\label{outererror}
 N(r)(2Ef+2f+2P)<\eta .
\end{equation}
In this use of $N(r)$ take $1+2/\gamma$ for the intercept and slope bounds in the count. The two meshes lose at most $3e_1$. Division by $1+\beta$ loses at most $\beta/\gamma$. Including rounding, total fractional thickness missed is at most $6e_1$. Giant lengths are at most $2X$. The resulting fractional containers can be filled integrally by an assignment LP with one constraint per container, as in Proposition~\ref{shortbox}. Maximize covered area, drop split items and keep the resulting choices. For $K_{\Delta_{\mathrm{mesh}}}$ a bound on the number of portions, require $K_{\Delta_{\mathrm{mesh}}} q\le e_1$. This costs at most $2K_{\Delta_{\mathrm{mesh}}}q X$ additional area. Thus the area of thin giants missed, apart from initial gaps, is at most $\eta X$.

\subsection{Space for the short items}\label{spaceoutside}
In a time slot the complement of the individual regions and the outer channels is a list of gaps with affine boundaries. Inside the outer channels, the inset layer allocations also have affine boundaries, and a constant list of active portions on each open slot. Fix a bound $Q$ on the number, per time slot, of exterior gaps plus outer channels plus free intervals between or beside allocated layers in the insets. One can use $10(1+1/(\gamma p)+\max_r N(r)+K_{\Delta_{\mathrm{mesh}}})$ rounded up. Write $V=2/\gamma$ for the common slope bound in normalized coordinates.

Subdivide each slot into $k_0$ equal subintervals, where $k_0$ is an integer with
\[
  10Q(1+V)/k_0\le\eta .
\]
Write $\tau={\Delta_{\mathrm{mesh}}}/k_0$, $h=\tau X$. Set aside short items whose interiors meet a subdivision cut, including slot boundaries. They lie within physical distance $2\delta X$ vertically of some cut, so their total area is at most $4\delta X/\tau$. We will require $4\delta/\tau\le\eta$. In each open subinterval, every remaining short rectangle is either in an exterior gap or inside an outer channel. Indeed the bounding lines of the active regions are the outer edges of actual, continuously present chords of the old packing. A positive-area rectangle cannot cross any of those edges from the exterior to the interior without overlap. Event lines at the ends are irrelevant since the item is contained in the closed subinterval. Short rectangles inside a channel have $b_i<p_s$ by the inscribed-disk test and hence $b_i\le b_*$ after the short width gap.

\para{The exterior gaps}
For a gap with affine horizontal width $w(y)$ and left slope $v$, order its $k_0$ subintervals by nondecreasing width, reversing time if necessary. Let $S$ be any but the last in this order and let $S^+$ be the next one. Its short items fit in an ordinary reference box of height $h+1$ and width
\[
 w_S=\frac{\max_{y\in S}w(y)}{\sqrt{1+(v/X)^2}}
\]
by rotating the left boundary to the vertical. Omit zero-width boxes. After stretching, a box of this same width and height $h^+$ fits in the gap on $S^+$. Align its long axis with $(v/(\Lambda X),1)$. Its horizontal span in the coordinate relative to the left line is
\[
 w_S\sqrt{1+(v/(\Lambda X))^2}\le\max_{S}w\le\min_{S^+}w.
\]
Place its middle height at the middle of $S^+$ and its middle relative coordinate at half the latter minimum. The vertical span is at most $h^++1\le\Lambda h$ for sufficiently large $h$. This uses the perpendicular width of the reference box. Keeping only an approximate horizontal width could fail in a parallel gap. Each exterior gap loses at most one subinterval of area at most $h$ per slot, a total of at most $QX/k_0\le\eta X$. The reference boxes have total area at most $2X$ because their widths are at most the widths of disjoint destination gaps pointwise and $(h+1)/h\le2$.

\begin{center}
\begin{tikzpicture}[x=1.2cm,y=1cm]
\draw[ink,very thick] (0,0)--(0,4) (1.3,0)--(3.3,4);
\foreach \j in {0,1,2,3}{\draw[ink!40] (0,\j)--({1.3+.5*\j},\j);}
\foreach \j in {0,1,2}{
\fill[sea!13] (.03,{\j+.02})--({1.28+.5*\j},{\j+.02})--({1.78+.5*\j},{\j+.98})--(.03,{\j+.98})--cycle;
\node at ({.9+.25*\j},{\j+.5}){$S_{\j}$};}
\node[rust] at (1.5,3.5){set aside};
\begin{scope}[xshift=6cm]
\draw[ink,very thick] (0,0)--(0,4) (1.3,0)--(3.3,4);
\foreach \j in {0,1,2}{
\draw[sea,fill=sea!15] (0,{\j+1}) rectangle ({1.8+.5*\j},{\j+2});
\node at ({.9+.25*\j},{\j+1.5}){$S_{\j}$};}
\end{scope}
\foreach \j in {0,1,2}{\draw[->,rust,thick] ({1.8+.5*\j},{\j+.6})--(4.85,{\j+1.45});}
\end{tikzpicture}
\end{center}
\noindent The drawing uses the same normalized ordinate before and after the move. Each receiving width covers the maximum width of the preceding subinterval. The extra physical height pays for the rotation and the local packing scheme.

\para{Inside an outer channel}
For each subinterval retain the free parts of the inset outside the active allocated layers. Their bounding lines have slopes at most $V$ in absolute value. At height $y$ the sum of their widths is at least
\[
 W_{\rm out}(y)-\sum_{I\text{ active}} b_I -(2Ef+2q+2P)
\]
by \eqref{outerbound} and $u_I\le b_I$. The old active chords occupy at least $\sum b_I$ of the outer channel. Thus the original short area there is bounded above by the integral of the free widths plus the stated error, multiplied by $X$. By \eqref{outererror} the integrated error over all channels costs at most $\eta X$.

For each such free interval take its intersection over the entire subinterval of normalized length $\tau$. The interval between the maximum left endpoint and the minimum right endpoint has width at most $2V\tau$ smaller than the width at any time, using zero if it is empty. Round this width down on a rational mesh of step $\eta/(2Q)$. The positive widths give the $v_j$ in Lemma~\ref{multi}. These additional rectangles with physical height $h^+$ fit after stretching because $h^+\le\Lambda h$. The two reductions cost at most $Q(2V\tau+\eta/(2Q)) X\le\eta X$ in area. Consequently the eligible short items inside the channels have area at most $h\sum v_j+2\eta X$. If necessary delete whole items until the sum is at most $h\sum v_j$. This loses at most $2\eta X+D_s$, since each area is at most $D_s$.

\para{The order of constants}
To see explicitly why the construction terminates, use the following nested finite lists.
\begin{enumerate}
\item Fix $\gamma$, then a candidate giant width $p$, then a candidate short width $p_s$.
\item With these three constants choose ${\Delta_{\mathrm{mesh}}}$, the line meshes, $K_{\Delta_{\mathrm{mesh}}}$, $Q$ and $k_0$. These use only the upper bound $2/\gamma$ on the normalized slopes, the thickness bound $1/\gamma$, and the prescribed errors. Put $J=\lceil 2Q/\tau\rceil$. It bounds both lists of receiving boxes.
\item Take $b_*<p_s/2$ with $Jb_*\le\eta$. Continue the short width gap list with this value as the next $p_s$. For this list the gap rule can use \emph{all} input area as its measure, so it need not know $\delta$.
\item Take $q<p/2$ satisfying the thin giant bounds for all these descendants. Use it as the next candidate $p$. Test more than $1/\eta$ consecutive gaps per list.
\item For this $\gamma$ choose $\delta<\gamma/2$ so that for all descendants
\[
 4\delta/\tau\le\eta,\qquad (1+F_*)\delta\le\eta .
\]
Use $\delta$ as the next $\gamma$ for the length gap. The inner bound $F_*$ uses only the box list bound and $\eta$, independently of $\delta$ and $X$.
\item Finally take $X_0$ sufficiently large for every branch to satisfy all the geometric inequalities above, $h\ge F_*$, $h+1\le X$ and $F_*/X\le\eta$. The finitely many bounds have positive margins as $X$ increases. For example $h^++1\le\Lambda h$ follows from $6\eta h\ge2+6\eta$.
\end{enumerate}
The gap rule gives one branch with the asserted losses for each trial containing an optimum. There is no assumption on the number of different input scales.

\subsection{Algorithm and additive term}\label{finishone}
The channel geometry above is needed only for existence. The algorithm enumerates a much simpler list of objects for the outer test.
\begin{itemize}
\item All individually identified giants with their exact input dimensions.
\item At most $K_{\Delta_{\mathrm{mesh}}}$ thin giant containers with length $(1+\eta)X|I|$ and thickness on the chosen finite mesh. Keep only positive capacities. The individually identified giants and these containers have arbitrary rotations.
\item At most $J$ ordinary receiving boxes of height $h^+$ with width variables in $(0,1]$, and at most $J$ additional boxes of height $h^+$ with the indicated rational mesh widths. They too may rotate.
\end{itemize}
Ask whether these objects fit together in width one and height $\Lambda X$, including the compatibility tests in Lemma~\ref{multi}. A guess with more than $1/(\gamma p)$ individually identified giants can be skipped. All real systems have bounded format. Given a feasible algebraic sample, run the assignment for thin giants, the joint assignment for the short items, and the geometric realizations in the sampled boxes. The two assignments use disjoint lists. Internal coordinates are composed with the rigid motions of their boxes. Test all guesses and keep the best packing, including the cost of the items put on top.

For clarity on arithmetic, an ordinary receiving box has a width from a bounded algebraic sample. Each local realization for a used copy solves a bounded system over that width and the actual rational dimensions. Each output rectangle uses the outer sample and at most one such local sample, followed by rational offsets or the grid construction. Offsets in a lane or shelf are sums of rational input dimensions. Box-pattern offsets may instead be obtained by solving the combined local test within the remaining receiving width in one step. The number of algebraic extensions per item is bounded independently of $n$. Signs for shelf and grid tests can therefore be decided with the same bit bounds as in Section~\ref{lpsec}. Long empty runs are treated by the binary block rule there. Apply Lemma~\ref{manyalg} to the resulting packing to obtain rational coordinates at height $(1+\eta)\Lambda X$.

In the witness branch the three initial gaps cost at most $3\eta X$ and the thin giant recovery at most $\eta X$. The short pool has a witness for Lemma~\ref{multi} with
\[
 E_0\le\eta X+\eta X+2\eta X+D_s
\]
from the cuts, the last exterior subintervals and the inner free intervals. Since $D_s\le\delta X$, the total area still unpacked after both assignments is at most
\[
 4\eta X+4\eta X+D_s+10\eta X+F_*(1+D_s)\le 20\eta X .
\]
Cover it in one final use of the shelf estimate at height at most $40\eta X+D$. Thus the result has height at most
\[
 \big((1+\eta)(1+12\eta)+40\eta\big) X+D
 \le (1+60\eta)H+D
\]
for a trial $X\le(1+\eta)H$.

Run Proposition~\ref{shortbox} with $H_0=X_0$ and, for larger optima, try $X=X_0(1+\eta)^j$ up to the first value at least $nD$. This takes a parameter-dependent multiple of $O(L+1)$ trials. A shelf packing is always a feasible fallback. The count bounds are independent of $X$ and of the ratios of input side lengths. This completes the proof of Theorem~\ref{one}.

\section{Bounding the additive functions}\label{quantitative}
\runningtitle{Arbitrary rotations \enspace$\cdot$\enspace Quantitative bounds}
Here we use the main notation $B=\max_i b_i$ and $Z=\sqrt{\max(0,D^2-W^2)}$ in the conclusions. When discussing the slab construction we retain its local notation.
One can bound the growth of the additive coefficients by changing the order of the parameter choices. This section is separate from the proof that some computable coefficients suffice. In particular it is unnecessary to implement any of the following estimates to run the cutoff.

Let $E_0(x)=x$ and $E_{j+1}(x)=2^{E_j(x)}$. We count how the number of successive exponentiations grows with the requested accuracy.

\begin{prop}\label{growth}
A variant of the algorithms of Theorems~\ref{main} and~\ref{overwidththm} has
\[
                  g(t),\ g_+(t)\le E_{\lceil C t\rceil}(t+2)
\]
for an absolute effectively specifiable constant $C$. The same form of bound holds for the time factors before the cutoff.
\end{prop}

\subsection{Choosing several gaps at once}
The following observation avoids nested loops in which a later loop might be repeated once for every value of a previously constructed numerical parameter. Fix a comparison packing of area at most $X$. Associate at most $d_0$ nonnegative numbers to every item, where $d_0$ is an absolute constant. Start at $r_1=1/2$. For each $r=r_j$ we will choose $r'=r_{j+1}<r/20$ after all bounds which only need $r$ have been computed. Mark an item if any of its numbers belongs to $(r',r)$. Over all trials the total marked area, with repetitions, is at most $d_0 X$. Thus $1+\lceil d_0/\eta\rceil$ trials suffice for one to cost at most $\eta X$. The numbers used in this argument must refer to the same comparison packing in all trials. In particular, we will always measure angles \emph{before} the trial-dependent rotations.

\para{Ordinary slabs}
Use $X=H$ and the four numbers
\[
                  a_i,\quad 1/a_i,\quad b_i,\quad \sigma_i ,
\]
where $\sigma_i$ is the absolute vertical component of the original long direction. Use the same rule with the actual comparison height in the repetition argument of Section~\ref{rates}. At the successful step take
\begin{equation}\label{jointscales}
 M=1/r,\quad N=1/r',\quad s=p=r,\quad t_0=q=r',\quad
 \nu=r/2,\quad \nu'=4r' .
\end{equation}
The first three numbers separate the three size ranges used in the slab proof. Each rotation of a gap into a reference box in Section~\ref{longsec} changes a unit direction by at most $2/N$. Thus for every remaining thin item the angular alternatives of Section~\ref{startlocal} hold after this rotation. In the local proof use this prescribed pair of angular cutoffs. The averaging over angles is no longer needed. The algorithm never has to guess which items were lost to the angular gap. Their positions can be omitted from the witness and they can be rejected by the assignment LP. In the service proof the comparison packing is the fixed dilated finite pattern repeated in the time direction. The angular gap refers to these dilated copies before any rotations of gaps.

For fixed $r$ the local proof for the first class uses $\nu$, with no dependence on $\nu'$ or $q$. Its output determines the mesh and band conditions for the second class. The tilted boxes use $q$ in their dimensions but have bounded count independent of $q$. In particular the pattern count, the right side requirements in \eqref{largeN} and the thresholds on tiny dimensions can all be bounded before choosing $r'$. Decrease $r'$ to meet these simultaneous inequalities. Labels are allowed to depend on the input as in Section~\ref{pattern}. The bound on their number uses only $r$ and the earlier choices. For the common rounding used in Section~\ref{rates} count levels by the ratio of upper to lower bounds in the eligible range, allowing two endpoint levels. This bound is independent of the smallest grid point used across all branches.

The joint deletion costs at most $\eta X$ in place of the three size gaps and the local angular deletions. The local area and position bounds continue to hold for what remains. This change only decreases the error estimates of the slab proof. In particular it applies when the comparison height tends to infinity through repetitions and the number of copies of each item is unknown.

\para{A single box}
There is a second issue with iterating cutoffs. A lower bound $h_0/2$ on the height can be extremely small, and a loop of length $1/h_0$ with successively smaller gap endpoints would spoil the desired estimate. In the single-box branch of Sections~\ref{scales} and~\ref{overwidth} take the height guesses from $h_0/2$ with ratio $1+{\err}$. Use stretch parameter ${\err}$ and absolute error $\rho={\err} h_0/100$ for the local lemma, the thin rounding and the tiny grid. Use the common intervals above just on $a_i,b_i,\sigma_i$ with $\eta={\err}$ and the original upper length bound $H_0+2$. The angular term needs one precaution. Unlike the LP in the many-slab proof, the single-box algorithm always enumerates all thick items outside the known size gaps. Mark angular losses only for thin items, using the same four-number bound on the sum of the relevant losses. This retains all required thick items. The counting argument still applies since each such loss is a subset of the original marks.

With $KMq\le\rho$ the proof of Proposition~\ref{shortbox} now leaves area at most ${\err}H+4\rho\le 2{\err}H$ and uses core height at most $(1+{\err})^3H$. This suffices in both applications. If the single-box argument is used in Theorem~\ref{one} instead, use its original lower bound $\eta$ and its original error $\eta^2/10$, with common gaps at that precision $\eta$ for the relative loss. All the trial heights use the same local bounds computed with the largest box height. The height trials themselves do not repeat the construction of successively smaller cutoffs.

\para{The additional construction for unbounded lengths}
For completeness we explain how to avoid a dependence of the tower height on $J$ in Lemma~\ref{multi}. For the outer packing of height at most $X$, choose common gaps on
\[
       a_i/X,\quad b_i,\quad a_i,\quad 1/a_i,\quad \sigma_i .
\]
Here $\sigma_i$ again refers to the original packing. For the giant construction put
\[
       \gamma=p=p_s=r,\qquad \delta=q=b_*=r' .
\]
For the ordinary boxes of the short pool use \eqref{jointscales} with inner precision $\mu$ as in Lemma~\ref{multi}. Use the common gap for the angle only on thin items of that inner proof. The first rotation, into an exterior reference box, changes their direction by at most $2/(rX)$. Take $X_0$ large enough to make this at most $r'$ for every branch. The second rotation changes direction by at most $2r'$. Their sum at most $3r'$ leaves the alternatives in \eqref{jointscales}. Only the thin items used in ordinary boxes need this condition. The additional boxes use shelves.

The bound on area lost to the five common gaps is $\eta X$ for the entire instance, including the inner size and angular losses. Charge this once to the initial gaps of the outer proof, which allowed $3\eta X$. In the comparison for the joint LP include any of the short-pool items so lost as additional rejections in $E_0$, debiting the same outer allowance. They do not have to meet an inner $\mu X$ bound. All \emph{other} errors in Lemma~\ref{multi} still use $\mu$. The witness and recovery proofs there therefore apply with no increase in the total loss. The algorithm uses just the branch prescribed by the common endpoints in the inner test.

For fixed $r$, the outer channel and box counts, $J$ and then $\mu$ are available before $r'$ is chosen. The bound $F_*$ in Lemma~\ref{multi} can also be fixed before $r'$. Indeed the lower bound on $h$ uses ${\slab},U$ and configuration counts in the notation of that lemma. The end errors use the same counts, $M$, the cell counts, the count of pattern thresholds and the count of lanes. None uses the long cutoff $N$ except through inequalities requiring it to be large. The real feasibility tests use the eventual numerical dimensions but do not enter the end errors. Thus the last conditions on $\delta$ in Appendix~\ref{extension} can be met by decreasing $r'$ along with the other small thresholds. This avoids an inner sequence of $1/\mu$ gap steps.

\para{Why the choices of thresholds do not cycle}
For the branch with upper endpoint $r$, first list the bounds that use only $r$ and the accuracies. The giants have vertical span bounded below after normalization, so the grid, channel and subdivision counts can be chosen from these data. They determine $J$ and $\mu$. In the inner construction $M=1/r$ and $p=s=r$ now determine the bounds on the number of labels. A large value of $N$ changes the possible \emph{lengths} of long items but does not add lane labels, since those labels record widths. Similarly the number of rounded capacities is bounded before substituting $q$ into the physical dimensions of a stack. Thus one may first compute a common upper bound for $F_*$ and only then decrease $r'$ to meet the long cutoff, the angular, mesh and area inequalities, and
\[
           4r'/\tau\le\eta,\qquad (1+F_*)r'\le\eta .
\]
After all branches are fixed, choose $X_0$ for all of them. In particular $X_0\ge2/(rr')$ at every step suffices for the first angular change. The comparison for an individual trial $X$ always starts from the same packing before any branch-dependent deletions or rotations.

\subsection{The cost of one gap step}
For this count bound the magnitudes of all current parameter integers and all numerators and denominators of rational bounds by $P\ge t+2$. Instance-dependent coefficients, such as the side lengths of actual thick items, are accounted for separately in the bit complexity. Say a calculation has elementary growth if both its time and the next magnitudes are bounded by $E_c(P^c)$ for a fixed integer $c$. Any fixed number of such calculations adds a constant to the tower height after increasing this constant. We give details of the two loops inside a local proof since an unrestricted iteration of elementary calculations need not have elementary growth.

\begin{enumerate}
\item The uniform margins for thick rectangles in Lemma~\ref{fat} use a fixed number of variables and fixed-degree polynomial inequalities. One can ask for positive slack in the stated cases and for positive distance from the prescribed parts of the old boundary. Use the rational tangent version of the strict case. Nonzero univariate root bounds after fixed-format elimination give positive dyadic choices with reciprocal $P^{O(1)}$ whenever such margins exist. Indeed the output degrees are bounded and the coefficient bit sizes are $O(1+\log P)$. The same reasoning applies to the choice of a small band height for a specified thick angle cutoff in Section~\ref{endlocal}, including all previously chosen parameters in the magnitude bound. A fixed number of successive such selections has the same power bound.
\item In the line construction the number of types, the reciprocal collar fraction and the number of mesh refinements in Lemma~\ref{mesh} are polynomial in the bounds at the start of this calculation. For mesh $r_0'$ the group count is at most a polynomial in these bounds times $(r_0')^{-2}$, by $N(r)$ in Section~\ref{layers}. Every fine mesh condition, including \eqref{outererror} when applicable, can be met with reciprocal at most $(P/r_0')^{c_1}$ for an absolute $c_1$, enlarging $P$ at the start to include all fixed coefficients. Iterating $x\mapsto(Px)^{c_1}$ at most $P^{c_2}$ times has elementary growth. On taking logarithms this is a linear recurrence with fixed multiplier.
\item The number $R$ of possible lists in a nearly horizontal row is at most singly exponential in a polynomial in its current bounds. Once the meshes and this list bound are included, the successive thick-angle choices use a fixed power increase per step by the first point and the rational circle parametrization. The number of steps is at most $2+\lceil T/p^2\rceil$, fixed before the loop. The same logarithmic recurrence applies. The conditions \eqref{bandcond} then need only elementary growth. All small parameters may be taken as the first sufficiently small powers of two.
\item Counts of labels, lists of at most $K$ entries and combinations of lists, and the large cutoff inequalities use a fixed number of elementary operations. The same holds for the giant geometry. After these choices the next reciprocal $1/r'$ can be chosen with elementary growth. Real feasibility tests of parameter-dependent format cost an elementary function of the format times an absolute polynomial in the input coefficient bit sizes, for example by cylindrical algebraic decomposition~\cite{bpr}. The rational assignments and matching computations have polynomial bit cost in their descriptions.
\end{enumerate}

Thus each of the constructions above has a chain of $O(t)$ gap steps of elementary growth. A fixed number of successive constructions still uses $O(t)$ steps. Constants hidden in this notation include the fixed precision factors in the manuscript. The elementary choices use computable inequalities, not compactness with an unknown modulus.

\subsection{The flat search and the cutoff}
The filling lists depend on ${\err}$ alone and are bounded by the preceding count. With those lists already fixed the column and slope conditions for each successive cutoff $s$ use only powers, products and reciprocals of the preceding bounds. For instance in Lemma~\ref{marked} the greedy covering on one column uses enlargement by three, and the regular contact multiplicity follows by packing disjoint intervals of radius at least $3L_0 R_*/2$ into an interval of length at most $(4C_0+4+6L_0)R_*$. These estimates give polynomial choices for the variation cutoff $A$, $k$ and $1/\wcol$ in the current bounds. The choice of $1/u$ adds at most elementary growth. There are $O(t)$ successive $s$ choices. In the flat angular gap one can take $\nu'={\err}\min(\nu,1)/200$ and use $O(t)$ trials. For the uniform expansion in \eqref{fastlength} use the Taylor remainder bounded by $h^4m^4$ when $h^2m^2\le1/2$. The resulting tolerances, $h_0$ and $q_{\err}$ need at most elementary growth in these bounds. This count precedes the single-box construction, whose number of successive gaps was arranged independently of $h_0$.

For the lists depending on $n$, keep the coefficients and exponents of powers of $P_n$ separate. At index $j$ the cardinality of $P_j$ is at most $(A_{\err} P_n)^{J+2}$ for a fixed bound $A_{\err}$. The reciprocal movement factor $x_j=1/\delta_j$ in Section~\ref{fastx} can be chosen to satisfy
\[
                  x_j\le (A'_{\err} P_n)^{J+6}(1+x_{j-1})^2 .
\]
Indeed the number of extra grid anchors is at most a fixed multiple of $|P_j|(1+\log(1/\tau))/c_j$, and the movement rule needs a further factor $1/c_j$. Increase $A'_{\err}$ to cover the clock weights and the fixed shrink factor. Iterating through $J$ indices increases the power and the logarithm of its coefficient by at most a factor exponential in $J$ times a polynomial in the initial bounds. The sums of at most $1/a_0+2$ lengths and the constants in Lemma~\ref{combine} need at most elementary growth. Thus the coefficients in \eqref{subsize} and \eqref{lowcost} obey the same tower count.

Finally the absorption into an absolute polynomial degree uses only elementary growth in the coefficient $C_{\err}$. Indeed with $x=1+\ln(2+\ln(2n))$, the fourth power in \eqref{lowcost} is bounded by an absolute multiple of $x^4$. The fifth term of the exponential series bounds this by $\ln(2n)$ after multiplication by $C_{\err}$ once $x$ exceeds a sufficiently large absolute multiple of $1+C_{\err}$. Below that threshold substitute it directly in the fourth power. Adding the fallback coefficients, including the exponential in the last case of Section~\ref{overwidth}, costs a bounded number of additional exponentials. This proves Proposition~\ref{growth}. \hfill$\square$

\subsection{One algorithm independent of the requested accuracy}
\begin{cor}\label{simultaneous}
A single algorithm with polynomial running time in $L$ returns a packing satisfying, simultaneously for every positive integer $t$,
\[
  \operatorname{height}\le (1+1/t)H+Z+E_{\lceil Ct\rceil}(t+2)B
\]
with some absolute $C$. Here $Z=0$ when $D\le W$. Consequently, as $x=H/B$ tends to infinity, it attains
\[
              H+Z+O\!\left(\frac{H}{\log^* x}\right).
\]
The iterated logarithm counts binary logarithms until the argument is at most one.
\end{cor}
\begin{proof}
Run the time-limited algorithm of Proposition~\ref{growth} at every integer accuracy from $1$ to $L$ and take the best verified packing, including the trivial upright stack. This takes polynomial time and proves the simultaneous statement for $t\le L$. For $t>L$, use the fact that the ratio $D/B$ of two positive input rationals is at most $2^{2L}$. Thus the stack has height at most $nD\le L 2^{2L}B$, absorbed in the displayed bound by increasing $C$.

For the second assertion put $m=\log^* x$. Choose $t=\lfloor m/(4C)\rfloor$ for sufficiently large $m$. The iterated logarithm of the tower is at most $\lceil Ct\rceil+\log^*(t+2)\le m-2$. Therefore the tower is at most $E_{m-2}(1)$, whereas $x>E_{m-1}(1)$. For large $m$ the former is smaller than $\sqrt{x}$. The two error terms are then $O(H/m)$ and at most $H/\sqrt{x}$. The algorithm need not know $H/B$.
\end{proof}

\clearpage
\runningtitle{Strip packing with arbitrary rotations}
\phantomsection

\end{document}